%% file: paper.tex
\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{1e97aa22eb80199d37bbeb5dc669d068f3f7b4d8b77f72f5fadab38f83654bb7}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\nset}[1]{[#1]}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}[1]{\mathbf 1[#1]}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\diag}{diag}

\newcommand{\Fun}[2]{\nset{#2}^{\nset{#1}}}
\newcommand{\Inj}[2]{\nset{#1}\hookrightarrow\nset{#2}}
\newcommand{\Sub}[2]{\tbinom{\nset{#2}}{#1}}
\newcommand{\Perm}[1]{S_{#1}}
\newcommand{\sw}[2]{(#1\,#2)}

\newcommand{\Gen}[1]{L_{#1}}
\newcommand{\Ht}[2]{P^{#1}_{#2}}
\newcommand{\Unif}[1]{U_{#1}}
\newcommand{\tv}[2]{\nrm{#1-#2}_{\mathrm{TV}}}
\newcommand{\wcd}[1]{d_{#1}}
\newcommand{\mix}[1]{T_{#1}}

\newcommand{\qW}[2]{q^{\mathrm W}_{#1,#2}}
\newcommand{\qI}[2]{q^{\mathrm I}_{#1,#2}}
\newcommand{\qE}[2]{q^{\mathrm E}_{#1,#2}}
\newcommand{\dW}[1]{d_{\mathrm W,#1}}
\newcommand{\dI}[1]{d_{\mathrm I,#1}}
\newcommand{\dE}[1]{d_{\mathrm E,#1}}
\newcommand{\TW}[1]{T_{\mathrm W,#1}}
\newcommand{\TI}[1]{T_{\mathrm I,#1}}
\newcommand{\TE}[1]{T_{\mathrm E,#1}}
\newcommand{\done}{d_{1}}
\newcommand{\Tone}{T_{1}}
\newcommand{\gap}[1]{\gamma(#1)}

\newcommand{\Spt}[1]{G^{+}_{#1}}
\newcommand{\unit}[1]{\mathbf u_{#1}}
\newcommand{\Cyc}{\mathcal C_4}
\newcommand{\Kc}[1]{K_{#1}}
\newcommand{\Pth}{\mathcal P_3}
\newcommand{\Prism}{\Kc3\mathbin{\square}\Kc2}
\newcommand{\Cn}[1]{C_{#1}}

\newcommand{\Pc}{P}
\newcommand{\Qc}[1]{Q_{#1}}

\newcommand{\Bv}[1]{B_{#1}}
\newcommand{\Le}[1]{\mathcal L_{#1}}
\newcommand{\Ri}[1]{\mathcal R_{#1}}
\newcommand{\Ktr}[2]{K^{(#1)}_{#2}}

\newcommand{\Tab}[1]{\mathcal T_{#1}}
\newcommand{\SSh}[1]{\mathcal P_{#1}}
\newcommand{\pre}[2]{p_{#1}(#2)}
\newcommand{\shp}[1]{\lambda(#1)}

\newcommand{\aff}[2]{A(#1,#2)}

\newcommand{\Cexc}{53290}
\newcommand{\Ccmp}{146^2}

\title{The cost of labels in exclusion and interchange, and reversals of comparison with
independent walks}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{The cost of labels in exclusion and interchange}

\hypersetup{
  pdftitle={The cost of labels in exclusion and interchange, and reversals of comparison with independent walks},
  pdfauthor={Yifeng Li},
  pdfsubject={For n >= 2 vertices, symmetric nonnegative edge rates with zero diagonal, connected support and single-walk spectral gap gamma, 1 <= k <= n and 0 < epsilon <= 1/4, the total-variation epsilon-mixing time of the interchange process with k labels is at most the epsilon/2-mixing time of the exclusion process with k particles plus 53290 gamma\textasciicircum(-1) log(k/epsilon); if the exclusion bound with constant 34 stated by Zhu holds for every number m >= 2 of vertices, all such rates, all 1 <= k < m and all 0 < eta < 1, the interchange mixing time is at most 106648 times the single-walk mixing time at error epsilon/k and at most 533240 times that of k independent walks; the comparison with independent walks with constant one fails on the four-cycle and on the triangular prism with unit rates, four is the least order of a connected simple unit-rate example, and on the four-cycle the comparison at error 1/4 goes in opposite directions for three and four labels},
  pdfkeywords={interchange process, exclusion process, independent random walks, mixing time, total variation distance, spectral gap, random transpositions, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $n\ge2$, let the edge rates on $n$ vertices be symmetric and nonnegative with zero diagonal,
connected support and single-walk spectral gap $\gamma$, let $1\le k\le n$ and $0<\varepsilon\le1/4$. We prove that
the total-variation $\varepsilon$-mixing time of the interchange process with $k$ labels is at most
the $\varepsilon/2$-mixing time of the exclusion process with $k$ particles plus
$\Cexc\,\gamma^{-1}\log(k/\varepsilon)$. If the bound of the exclusion mixing time at error $\eta$
by $34$ times the single-walk mixing time at error $\eta/\min(k,m-k)$, stated by Zhu, holds for
every $m\ge2$, all such rates on $m$ vertices, all $1\le k<m$ and all $0<\eta<1$, then the
interchange mixing time at error
$\varepsilon$ is at most $106648$ times the single-walk mixing time at error $\varepsilon/k$ and at
most $533240$ times the mixing time of $k$ independent walks at error $\varepsilon$. The comparison
with independent walks with constant one fails. On the four-cycle with unit rates we compute the
late-time distances exactly and show that the interchange process with four labels mixes more
slowly than four independent walks at all sufficiently small errors. Four is the least number of
vertices of a connected simple graph with unit rates on which the interchange process with all
labels is farther from equilibrium than independent walks at some time $t\ge0$, or mixes more
slowly at some error in $(0,1)$. The reversal persists on the triangular prism with unit rates, with five and
with six labels. On the four-cycle the comparison at error $1/4$ goes in opposite directions for
three and for four labels. The results are formalised in Lean~4.
\end{abstract}


\section{Introduction}\label{sec:intro}

\input{sections/intro}

\section{The additive comparison and its consequences for independent walks}\label{sec:additive}

\subsection{Notation and finite chains}\label{sec:defs}

\input{sections/defs}

\subsection{The single walk and the two projections}\label{sec:projections}

\input{sections/projections}

\subsection{Moving labels and the cost of labels}\label{sec:labels}

\input{sections/labels}

\subsection{The trace estimate}\label{sec:trace}

\input{sections/trace}

\subsection{A conditional comparison with independent walks}\label{sec:walks}

\input{sections/walks}

\section{Spectral coefficients of the late-time distances}\label{sec:chains}

\input{sections/chains}

\section{The four-cycle and minimality}\label{sec:cycle}

\input{sections/cycle}

\section{The triangular prism}\label{sec:prism}

\input{sections/prism}

\section{Open questions}\label{sec:open}

\begin{enumerate}[label=(\arabic*)]
\item Is $\TI n(1/4)\le\TW n(1/4)$ for every $n\ge1$ and every connected simple graph on $\nset n$
with unit rates?
\item For which connected simple graphs $G$ on $\nset n$ with unit rates is
$\dW n(t)<\dI n(t)$ for all sufficiently large $t$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. Names listed with a file \texttt{B0155/\dots} or \texttt{B0118/\dots} are
declarations of batch \texttt{B0155} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}}. Those with a file \texttt{B0118/\dots}, among them the declaration
\path{interchange_comparison} and the definitions \path{Statements.InterchangeComparison},
\path{IsWeight}, \path{laplacian} and \path{interchangeOperator} in the row of
\cref{lem:comparison}, belong to the copy of batch \texttt{B0118} that batch \texttt{B0155}
ships. Names listed with a file \texttt{P0049/\dots} are declarations of the Lake project
\texttt{papers/P0049/lean} of \cite{li2026math}, and names listed with a file
\texttt{Mathlib/\dots} are declarations of Mathlib.

A path such as \texttt{B0155/Statements/Main.lean} denotes the file
\path{batches/B0155/B0155/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the
tag \texttt{B0155}, and the names in it are relative to the namespace \texttt{B0155}. A path such as
\texttt{B0118/Comparison/InterchangeComparison.lean} denotes the file
\path{batches/B0155/B0118/Comparison/InterchangeComparison.lean} of \cite{clarelab2026math} at the
same commit, and the names in it are relative to the namespace \texttt{B0118}; the directory
\path{batches/B0155/B0118} contains unchanged copies of those files of batch \texttt{B0118} that
the files of \path{batches/B0155/B0155} import, directly or indirectly, and the copied files are not
listed separately. A path such as \texttt{P0049/Theorems.lean} denotes the file
\path{papers/P0049/lean/P0049/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0049}. A path such as
\path{Mathlib/Combinatorics/SimpleGraph/CycleGraph.lean} denotes that file of Mathlib at the commit
\texttt{fc4f59e5} recorded in \path{batches/B0155/lake-manifest.json}, and the names in it are
relative to the root namespace.

\input{leanmap}

\end{document}

%% file: sections/intro.tex

Let $w$ be a symmetric matrix of nonnegative edge rates on the vertex set $\nset n$. Three
continuous-time Markov chains move $k$ particles with these rates. In $k$ \emph{independent
walks} each particle jumps from $a$ to $b$ at rate $w(a,b)$, and particles may share a vertex. In
the \emph{interchange process} with $k$ labels the particles carry distinct labels and occupy
distinct vertices, and at rate $w(a,b)$ the contents of $a$ and $b$ are exchanged. The
\emph{exclusion process} with $k$ particles is the same dynamics with the labels forgotten. We
write $\dW k$, $\dI k$ and $\dE k$ for their worst-case total-variation distances to equilibrium
and $\TW k$, $\TI k$, $\TE k$ for their mixing times, and $\done$, $\Tone$ for the single walk;
\cref{sec:defs} gives the precise definitions, and $\gap w$ is the spectral gap of the single walk.
Forgetting labels maps the interchange process onto the exclusion process, so that
$\dE k\le\dI k$ (\cref{lem:projections}). The subject of this paper is the comparison of the
labelled process with the unlabelled process on one side and with independent walks on the other;
the second comparison was asked about by Oliveira (\cref{sec:intro-earlier}).

\subsection{An additive comparison with exclusion}\label{sec:intro-additive}

Our positive result compares the labelled process with the unlabelled one, with coefficient one in
front of the exclusion time.

\begin{theorem}\label{thm:exclusion}
Let $n\ge2$, let $w$ be a matrix of edge rates on $\nset n$ with connected support, let $k\in\N$
with $1\le k\le n$, and let $\varepsilon\in\R$ with $0<\varepsilon\le1/4$. Then
\[
\TE k(\varepsilon)\le\TI k(\varepsilon)\le\TE k(\varepsilon/2)+\frac{\Cexc}{\gap w}\log(k/\varepsilon).
\]
\end{theorem}

For $k=1$ the additive term is not needed.

\begin{corollary}\label{cor:one-label}
For every $n\in\N$, every real matrix $w$ on $\nset n$ and every $t\in\R$, $\dI1(t)=\dE1(t)$;
hence $\TI1(\varepsilon)=\TE1(\varepsilon)$ for every $\varepsilon\in\R$, and under the
hypotheses of \cref{thm:exclusion} $\TI1(\varepsilon)=\TE1(\varepsilon)\le\TE1(\varepsilon/2)$.
\end{corollary}

The additional time in the upper bound of \cref{thm:exclusion} is at most $\Cexc\,\gap w^{-1}\log(k/\varepsilon)$. Its
dependence on the graph is through the single-particle spectral gap, and it depends on the number
$k$ of labels and not on the number $n$ of vertices. The distance form behind \cref{thm:exclusion}
allows an arbitrary split of the time between the two costs (\cref{thm:time-split}).

With the exclusion time bounded by a single walk, \cref{thm:exclusion} becomes a comparison with
independent walks for every number of labels. \Cref{thm:walks} shows that if the inequality (E)
$\TE k(\eta)\le34\,\TW1(\eta/\min(k,n-k))$ holds for all $n\ge2$, all edge rates with connected
support, all $1\le k<n$ and all $0<\eta<1$, then $\TI k(\varepsilon)\le106648\,\TW1(\varepsilon/k)$
and $\TI k(\varepsilon)\le533240\,\TW k(\varepsilon)$ for all such rates, all $1\le k\le n$ and all
$0<\varepsilon\le1/4$. The hypothesis (E) is the inequality stated by Zhu
\cite[Theorem~1.1, (1.1), p.~1]{ZhuEX}, and \cref{thm:walks} is an implication. \Cref{rem:local}
gives, for every real $B\ge0$, the same conclusion with the constant $106580+2B$ in the first
inequality and $5(106580+2B)$ in the second, if $k=n$ or
$\TE k(\varepsilon/2)\le B\,\TW1(\varepsilon/(2k))$ for the given rates, number of labels and error.

\subsection{Two small graphs on which interchange is slower}\label{sec:intro-examples}

The full-occupancy inequality $\TI n(\varepsilon)\le\TW n(\varepsilon)$, with constant one, fails
for a range of positive errors, even on regular simple graphs. For a simple graph $G$ on $\nset n$ the unit rates $\unit G$ are the matrix
with $\unit G(i,j)=1$ if $i$ and $j$ are adjacent and $0$ otherwise (\cref{sec:defs}). The
four-cycle $\Cyc$ is the simple graph on $\nset4$ in which $a$ and $b$ are adjacent if and only if
$a-b\equiv\pm1\pmod4$. The triangular prism $\Prism$ is the simple graph on $\nset6$ in which the
vertex $v=2c+r$ with $c\in\nset3$ and $r\in\nset2$ has column $c$ and layer $r$, and two vertices
are adjacent if and only if they lie in the same layer and in different columns, or in the same
column and in different layers. For $u\in\R$ put
\[
\Pc(u)=\frac76u-\frac{u^2}4-\frac{u^3}6-\frac{u^4}{24},\qquad
\Qc3(u)=\frac{60u+30u^2-40u^3-30u^4+12u^5+10u^6}{64},
\]
\[
\Qc4(u)=\frac{280u+140u^2-280u^3-210u^4+168u^5+140u^6-40u^7-35u^8}{256}.
\]

\begin{theorem}\label{thm:cycle}
The following two assertions hold.
\begin{enumerate}[label=(\alph*)]
\item Let $w=\unit{\Cyc}$, and for $t\in\R$ put $u=e^{-2t}$.
\begin{enumerate}[label=(\arabic*)]
\item For every $t\ge(\log3)/2$, $\dI4(t)=\Pc(u)$ and $\dW4(t)=\Qc4(u)$.
\item For every $t\ge(\log10)/2$, $\dW4(t)<\dI4(t)$.
\item For every $\varepsilon$ with $0<\varepsilon<27359/240000$, $\TW4(\varepsilon)<\TI4(\varepsilon)$.
\item For every $t\ge(\log3)/2$, $\dI3(t)=\dI4(t)$, $\dW3(t)=\Qc3(u)$ and $\dW3(t)<\dI3(t)$.
\item For every $\varepsilon$ with $0<\varepsilon<689/1944$, $\TW3(\varepsilon)<\TI3(\varepsilon)$.
\end{enumerate}
\item Let $n\in\N$ with $2\le n\le3$, let $G$ be a connected simple graph on $\nset n$ and let
$w=\unit G$. Then $\dI n(t)<\dW n(t)$ for every $t\ge0$, and
$\TI n(\varepsilon)\le\TW n(\varepsilon)$ for every $\varepsilon$ with $0<\varepsilon<1$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:prism}
Let $w=\unit{\Prism}$ and put $b=\frac{99}{100}e^{-7}$.
\begin{enumerate}[label=(\arabic*)]
\item For every $t\ge7/2$, $\dW6(t)<\dI6(t)$.
\item For every $\varepsilon$ with $0<\varepsilon\le b$, $\TW6(\varepsilon)<\TI6(\varepsilon)$.
\item For every $t\ge0$,
\[
\Bigl|\dW6(t)-\frac{15}{16}e^{-2t}\Bigr|\le108e^{-3t},\qquad
e^{-2t}-\frac12e^{-(7-\sqrt{13})t}\le\dI6(t)\le e^{-2t}+14e^{-5t/2}.
\]
\item For every $t\ge0$, $\dI5(t)=\dI6(t)$ and $\bigl|\dW5(t)-\frac{15}{16}e^{-2t}\bigr|\le108e^{-3t}$.
\item For every $t\ge7/2$, $\dW5(t)<\dI5(t)$.
\item For every $\varepsilon$ with $0<\varepsilon\le b$, $\TW5(\varepsilon)<\TI5(\varepsilon)$.
\end{enumerate}
\end{theorem}

The full-label assertions are \cref{thm:cycle}(a)(3) for $n=4$ and \cref{thm:prism}(2) for
$n=6$. No connected simple graph with fewer than four vertices carries such a reversal of distances
or of mixing times (\cref{lem:minimal}). The reversal extends to every common injective start and
to the clocks $1/d$ of \cite{HPprofile} (\cref{cor:common-start,cor:common-start-prism}), and at the
error $1/4$ the four-cycle separates two and three labels from four
(\cref{cor:quarter,cor:quarter-two}).

\subsection{Why the comparison reverses}\label{sec:intro-reversal}

On both graphs the distances of the two processes decay at the rate $2$, the spectral gap of the single walk
(\cref{cor:spectral-gap}), and the comparison is decided by the coefficient of $e^{-2t}$ (\cref{thm:tails})
together with control of the faster components. On the four-cycle the row of the interchange
process at the identity has the density $1+\sum_{j=1}^4c_ju^j$ with $u=e^{-2t}$, where $c_j$ is an
integer eigenfunction with eigenvalue $2j$. The $24$ injections fall into six classes on which
$c=(c_1,\dots,c_4)$ is constant, and for $u\le1/3$ the sign of $\sum_jc_ju^j$ is constant on each
class; summing the six polynomials with their signs gives $\dI4=\Pc(u)$, whose coefficient of $u$
is $\frac1{48}\sum_x\abs{c_1(x)}=7/6$. The walk densities are products of the one-coordinate
densities $(1+u)^2$, $1-u^2$, $(1-u)^2$, $1-u^2$, so that a row density of $k$ walks is
$(1+u)^j(1-u)^{2k-j}$ for some $j$. For $k\in\{3,4\}$ and $0<u\le1/3$, this density exceeds one
precisely when $j>k$, which gives $\Qc4$ and $\Qc3$ with leading coefficients $35/32$ and $15/16$
(\cref{prop:cycle}). On the prism the slow mode of the walk is the sign of the layer; for $k$ walks
the coefficient of $e^{-2t}$ in the density is a sum $S$ of $k$ independent uniform signs, and
$\frac12\mathbb E\abs S=15/16$ for $k\in\{5,6\}$ (\cref{lem:prism-walks}). For the interchange
process with all labels the slow mode is the sum $G_1$ of the layer signs of the three labels that
start in layer $0$. The test function $H$ that records the sign of the majority layer of these
labels has $\abs H=1$, and its expansion into $G_1$ and a two-dimensional invariant space with
eigenvalues $7\mp\sqrt{13}$ gives the lower bound with leading coefficient $1$
(\cref{lem:prism-lower}). The centred density of the identity point mass is $\frac53G_1+r$, where
$r$ is constant on the $84$ classes and orthogonal to $1,G_1$. On the subspace of class-constant
functions orthogonal to $1,G_1$, the Dirichlet form is at least $5/2$ times the squared norm
(\cref{prop:certificate}), so that $r$ decays at rate $5/2$ and the upper bound has leading
coefficient $1$ as well (\cref{prop:prism-upper}).

\subsection{The cost of labels}\label{sec:intro-labels}

Mixing inside the fibres of the occupied set cannot repair a wrong law of the occupied set itself,
so the proof of \cref{thm:exclusion} corrects that law first. Run the interchange process for a
time $s$ with $\dE k(s)\le\varepsilon/2$, let $\mu$ be its row and $\nu$ the law of the occupied set,
which is a row of the exclusion process (\cref{lem:projections}). Keep the conditional law of the
labels given each occupied set and replace $\nu$ by the uniform law; on a fibre of zero mass take
the conditional distribution to be uniform. The new distribution $\mu'$ is at total-variation
distance at most $\varepsilon/2$ from $\mu$ and gives every fibre the same mass (\cref{prop:cost}).
The second step mixes $\mu'$ through the labels. The interchange generator $L$ commutes with the
generator $R$ of uniform transpositions of the $k$ labels among the occupied vertices, and two
applications of the comparison of \cite{Li}, once for vertex swaps against the complete graph and
once for label swaps, give $aR\preceq L$ with $a=\gap w/(\Ccmp k)$ (\cref{lem:comparison}).
Commutation carries this order to the heat kernels in quadratic form, and since $\mu'$ has the
prescribed mass on every orbit of the labels, the diagonal of the label kernel controls the density
of $\mu'$ after a further time $t$ through the trace $\tr\Ktr ku$ of the random-transposition kernel
at time $u=2ta$ (\cref{lem:density}); the cost does not depend on the number of fibres. The estimate
\eqref{eq:trace} bounds this trace by $\exp(k^2e^{-uk/2})$ for every $u\ge0$ (\cref{thm:trace}): the
trace is a sum of $e^{-u\theta}$ over pairs of standard tableaux of equal shape, and grouping the
pairs by the number $j$ of boxes outside the first row gives $\theta\ge kj/2$ and at most
$\binom kj^2j!$ pairs. Neither bound involves $n$. At $t=\Cexc\,\gap w^{-1}\log(k/\varepsilon)$ the
second cost is at most $\varepsilon/2$.

\subsection{Relation to earlier work}\label{sec:intro-earlier}

Oliveira \cite[\S11, pp.~57--58]{Oliveira} asks, in the third item of his list of problems, whether
$\TE k(\varepsilon)\le C_1\Tone(\varepsilon/k)$ with a universal constant $C_1$, and in the fourth
item, for the interchange process with all $n$ labels, whether $\TI n(\varepsilon)=C_1\Tone(\varepsilon/n)$
and whether even $\TI n(\varepsilon)\le\TW n(\varepsilon)$; the error $\varepsilon$ is not fixed
there, and Zhu \cite[(1.4), p.~2]{ZhuIP} records the first relation of the fourth item as an upper
bound. \Cref{thm:cycle}(a)(3) and \cref{thm:prism}(2) show that the second relation fails for $n=4$
on the four-cycle at every $0<\varepsilon<27359/240000$ and for $n=6$ on the prism at every
$0<\varepsilon\le\frac{99}{100}e^{-7}$, in both cases with unit rates. Hermon and Pymar
\cite[\S1.5, (15), p.~8]{HPprofile} consider a connected $d$-regular graph with rates $1/d$ and
propose the stronger relation that for every injective start $x$ and every $t\ge0$ the distance of
the interchange process with $k$ labels started at $x$ is at most that of $k$ independent walks
started at the same $x$. Question~1.12 of \cite[p.~8]{HPprofile} asks for an absolute constant $C$
and a profile $f$ satisfying three comparisons at once: of the interchange process with $k$ labels
and of the exclusion process with $k\le n/2$ particles with $k$ independent walks run $C$ times as
long, from every start, and of the full interchange mixing time with the exclusion mixing times.
Shmalo \cite[Theorem~1.1, p.~2]{Shmalo} answers the specific-start labelled comparison, the first of
the three requirements, and states that the others remain open. On two vertices with one edge
of rate $c>0$ he computes, from the start $(0,1)$ and with $r=e^{-2ct}$, the interchange distance
$r/2$ and the walk distance $r/2+r^2/4$ \cite[\S5, (21), p.~6]{Shmalo}; at $c=1$ these are the two
worst-case distances on $\Kc2$ in \cref{lem:minimal}. Shmalo's numerical profiles and accompanying
computations already exhibit violations of the proposed common-start ordering
(\cite[Figures~1 and~3, pp.~3 and~8]{Shmalo}; \cite[\texttt{audit.json}, lines 365--375, with the
graph of \texttt{audit.py}, line~70]{ShmaloData}). \Cref{thm:cycle,thm:prism} give violations of the
worst-case comparison with all labels.

On the positive side, Hermon and Pymar \cite[Theorem~1.1, p.~4]{HPfew} prove, for connected
vertex-transitive graphs of fixed degree $d$ with unit rates, $n\ge n_0(a,d)$ and $3\le k\le n^a$
with $0<a<1$, that $c(a,d)\,\TI k(\varepsilon)\le\Tone(\varepsilon)$ for
$0<\varepsilon\le\min(1/k,1/4)$ and $c'(a,d)\,\TI k(\varepsilon)\le\TW k(\varepsilon)$ for
$0<\varepsilon\le1/4$. Hermon and Salez \cite[Conjecture~1, p.~4]{HS} state, for unit rates and the
error $1/e$, the conjecture, attributed there to Oliveira, that the interchange process with all
labels mixes in time at most a universal multiple of $\gap w^{-1}\log n$; Alon
\cite[Conjecture~1.6, p.~3]{Alon} states it for weighted graphs at the error $1/4$, as the existence
of an absolute $A$ with $\TI n(1/4)\le A\log(n)/\gap w$. For full occupancy Zhu
\cite[Theorem~1.1, p.~3]{ZhuRW} compares the interchange operator in every unitary representation of
$\Perm n$ with that of the complete graph, with the factor $\gap w/(89n)$, and deduces
\cite[Corollary~1.4 and the display after it, p.~4]{ZhuRW} that the mixing time of the interchange process with $n$ labels in
the uniform distance at the error $\varepsilon$ is at most
$89\,\gap w^{-1}(2\log n+\log(2/\varepsilon))$ for $0<\varepsilon\le1$. For $k\le(1-\alpha)n$ with
fixed $0<\alpha\le1$ he states a bound in the uniform distance of the form
$(2\log n+\log(2/\varepsilon))/(c_\alpha\gap w)$ \cite[Corollary~4.3, p.~19]{ZhuIP}, and for
$2\le k\le n-1$ the comparison $\TI k(1/4)\le C(\log n/\log k)\,\TW k(1/4)$ with a universal $C$
\cite[Corollary~6.3, p.~25]{ZhuIP}. \Cref{thm:exclusion} is of a different form: it holds for every
number of labels, its additive term involves $\log(k/\varepsilon)$ and not $n$, it is stated in
total variation, and the exclusion time enters with coefficient one at the error $\varepsilon/2$.
The proof of the additive bound uses the operator comparison of Li \cite[Theorem~1.1, p.~3]{Li}: for
symmetric nonnegative weights $v,w$ with zero diagonal whose Laplacians satisfy $L_w-L_v\succeq0$
and for every finite set $I$ and every unitary representation $\rho$ of $\Perm n$ on
$\C^I$, the interchange operators satisfy
$146H_\rho(w)-H_\rho(v)\succeq0$. The random-transposition estimates it needs are proved here
(\cref{thm:trace}); their counting and eigenvalue bounds and their summation are those of Zhu
\cite{ZhuIP,ZhuRW}, with the places given in \cref{sec:trace}, and the spectrum of random
transpositions goes back to Diaconis and Shahshahani \cite{DS81}.

Belotserkovskiy and Chen \cite[Theorem~2.4 and Corollary~2.5, p.~8]{BC} prove that on a connected
graph with $n\ge3$ vertices and positive edge weights the smallest eigenvalue of the interchange
operator on every irreducible module other than the trivial and the standard one exceeds that on
the standard module, except on the uniformly weighted four-cycle, where the module of shape $(2,2)$
attains the same value and the second eigenvalue of the full process has multiplicity $8$.
\Cref{thm:prism} gives a reversal on a graph other than this exceptional one. The proof of
\cref{thm:cycle} computes the rows directly, the proof of \cref{thm:prism} computes the walk rows
and bounds the interchange row using an explicit eigenfunction and a finite certificate, and
neither uses these spectral statements.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0155}{\texttt{B0155}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:cycle} is the proposition
\path{Statements.CycleFourCounterexample}, proved as the result \texttt{R0377}, \cref{thm:prism}
consists of the conjuncts of the proposition \path{Statements.PrismCounterexample} after its first
two, proved as the result \texttt{R0378}, and the upper bound of
\cref{thm:exclusion} is the proposition \path{Statements.InterchangeVersusExclusion}, proved as the
result \texttt{R0379}; and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0049/lean}{\texttt{papers/P0049/lean}} of
\cite{li2026math}, where \cref{thm:exclusion} is the theorem \path{cor_two_sided}. \Cref{app:lean} lists the declarations of every numbered statement.

%% file: sections/defs.tex
This subsection fixes the notation in which \cref{thm:cycle,thm:prism,thm:exclusion} are stated
and records the facts about finite continuous-time chains used throughout.

\paragraph{Conventions.}
The natural numbers $\N$ contain $0$, $\nset m=\{0,1,\dots,m-1\}$ for $m\in\N$, and the vertex
set of a graph or of a rate matrix on $n$ vertices is $\nset n$. Logarithms are natural. For
$A\subseteq\R$, $\sup A$ is the least upper bound if $A$ is nonempty and bounded above and $0$
otherwise, and $\inf A$ is the greatest lower bound if $A$ is nonempty and bounded below and $0$
otherwise; we establish nonemptiness before using that an infimum is approached by elements of the
set. A supremum over a finite set $S$ is a maximum if $S\ne\emptyset$ and $0$ if $S=\emptyset$. Real
division by zero is assigned the value zero. A real matrix on a finite set $S$ is a function
$M\colon S\times S\to\R$; functions $f\colon S\to\R$ are column vectors and distributions are row
vectors, $(Mf)(s)=\sum_{s'}M(s,s')f(s')$ and $(\mu M)(s')=\sum_s\mu(s)M(s,s')$. Inner products and
norms use counting measure, $\ip fg=\sum_sf(s)g(s)$ and $\nrm f_2^2=\ip ff$, and
$e^M=\sum_{m\in\N}M^m/m!$. We write $\Perm m$ for the group of permutations of $\nset m$,
composed as maps, $(\pi\sigma)(i)=\pi(\sigma(i))$. For $a,b\in\nset n$, $\sw ab$ is the permutation exchanging $a$ and $b$
($\sw aa$ is the identity). A map $x\colon\nset k\to\nset n$ is a $k$-tuple of vertices, $x(i)$
being the position of the label or walker $i$; for a permutation $\pi$ of $\nset n$, $\pi\circ x$
moves the vertices, and $\pi(A)$ is the image of $A\subseteq\nset n$. We write $\Fun kn$ for the
set of maps $\nset k\to\nset n$, $\Inj kn$ for the set of injective ones (injections), and
$\Sub kn$ for the set of $k$-element subsets of $\nset n$. For $x\in\Fun kn$, $\nu\in\nset k$ and
$z\in\nset n$, $x[\nu\mapsto z]$ agrees with $x$ off $\nu$ and takes the value $z$ at $\nu$. A
density on a finite state space is relative to the uniform probability on it.

\paragraph{Rates and chains.}
A real matrix $w$ on $\nset n$ is a matrix of \emph{edge rates} if it is symmetric, $w(i,i)=0$ and
$w(i,j)\ge0$ for all $i,j$. Its \emph{support graph} $\Spt w$ is the simple graph on $\nset n$ in
which $i$ and $j$ are adjacent if and only if $i\ne j$ and $\bigl(w(i,j)>0$ or $w(j,i)>0\bigr)$,
and $w$ has \emph{connected support} if $\Spt w$ is connected, that is, $\nset n\ne\emptyset$ and
any two vertices are joined by a walk in $\Spt w$. For a simple graph $G$ on $\nset n$ the
\emph{unit rates} $\unit G$ are $\unit G(i,j)=1$ if $i$ and $j$ are adjacent in $G$ and $0$
otherwise, and $i\sim j$ denotes adjacency in the simple graph fixed by the context. For $c\in\R$,
$cw$ is the matrix with entries $c\,w(i,j)$. A function $q\colon S\times S\to\R$ on a finite set
$S$ is \emph{symmetric} if $q(s,s')=q(s',s)$ and \emph{nonnegative} if $q(s,s')\ge0$ for all
$s,s'$. Its \emph{generator} is the matrix $\Gen q$ with $\Gen q(s,s)=\sum_{r\ne s}q(s,r)$ and
$\Gen q(s,s')=-q(s,s')$ for $s'\ne s$, and the \emph{heat kernel} of a real matrix $L$ on $S$ is
$\Ht Lt=e^{-tL}$, $t\in\R$.

The \emph{total-variation distance} of $\mu,\nu\colon S\to\R$ is
$\tv\mu\nu=\frac12\sum_s\abs{\mu(s)-\nu(s)}$, and $\Unif S(s)=1/\card S$. On the empty state space
$\Unif S$ denotes the unique empty function; assertions that it is a probability distribution
require $S\ne\emptyset$. For a real matrix $L$ on $S$, $t\in\R$, $x\in S$ and $\varepsilon\in\R$,
\[
\wcd L(t,x)=\tv{\Ht Lt(x,\cdot)}{\Unif S},\qquad
\wcd L(t)=\sup_{x\in S}\wcd L(t,x),\qquad
\mix L(\varepsilon)=\inf\{t\in\R:t\ge0,\ \wcd L(t)\le\varepsilon\}
\]
are the distance of the row at $x$, the \emph{worst-case distance} and the \emph{mixing time}.

Let $w$ be a real matrix on $\nset n$. The rates of $k$ \emph{independent walks}, of the
\emph{interchange process} with $k$ labels and of the \emph{exclusion process} with $k$ particles
are the functions on $\Fun kn$, $\Inj kn$ and $\Sub kn$ given by
\begin{gather*}
\qW kw(x,y)=\sum_{\nu\in\nset k}\ind{x(\mu)=y(\mu)\text{ for all }\mu\ne\nu}\,w(x(\nu),y(\nu)),\\
\qI kw(x,y)=\sum_{a,b\in\nset n}\ind{a<b,\ y=\sw ab\circ x,\ y\ne x}\,w(a,b),
\end{gather*}
and $\qE kw(A,B)=\sum_{a,b}\ind{a<b,\ B=\sw ab(A),\ B\ne A}\,w(a,b)$. We write $\dW k$, $\dI k$,
$\dE k$ for the worst-case distances and $\TW k$, $\TI k$, $\TE k$ for the mixing times of their
generators, $\dW k(t,x)$ and $\dI k(t,x)$ for the row distances, and $\done=\wcd{\Gen w}$,
$\Tone=\mix{\Gen w}$ for the single walk; $w$ is fixed by the context. Thus $\dW k$ is a supremum
over all $k$-tuples of starts, coincidences included, and compares with the product of the uniform
distributions; an injection is also a start of the walks. A graph contributes one rate $w(a,b)$
for each unordered pair, and no rate is divided by a degree. The \emph{spectral gap} of $w$ is
$\gap w=\inf\{\mu>0:\Gen wf=\mu f\text{ for some }f\colon\nset n\to\R,\ f\ne0\}$.

\paragraph{Finite chains.}
The first two lemmas below are standard properties of the matrix exponential and of total variation.

\begin{lemma}[Heat kernels]\label{lem:heat}
Let $L$ and $A$ be real matrices on a finite set $S$ and let $q\colon S\times S\to\R$.
\begin{enumerate}[label=(\alph*)]
\item The series $\sum_mA^m(i,j)/m!$ converges to $e^A(i,j)$; $\Ht L0=1$, $\Ht L{s+t}=\Ht Ls\Ht Lt$
and $\Ht L{s+t}(x,\cdot)=\Ht Ls(x,\cdot)\,\Ht Lt$ for all $s,t\in\R$ and $x\in S$, and
$t\mapsto\Ht Lt(x,y)$ is continuous.
\item If $Af=cf$, then $e^Af=e^cf$, and if $fA=cf$, then $fe^A=e^cf$; hence $Lf=\mu f$ implies
$\Ht Ltf=e^{-\mu t}f$ and $fL=\mu f$ implies $f\Ht Lt=e^{-\mu t}f$ for every $t\in\R$.
\item $(\Gen qf)(s)=\sum_rq(s,r)(f(s)-f(r))$ for all $f$ and $s$; in particular
$\Gen q\mathbf 1=0$, $\Ht{\Gen q}t\mathbf 1=\mathbf 1$ and every row of $\Ht{\Gen q}t$ sums to $1$.
\item If $L$ is symmetric, so is $\Ht Lt$. If $q$ is symmetric, then $\Gen q$ is symmetric, every
column of $\Ht{\Gen q}t$ sums to $1$, and every constant row $\mu$ satisfies $\mu\Ht{\Gen q}t=\mu$.
\item If $A(i,j)\ge0$ for all $i,j$, then $e^A(i,j)\ge0$. If $q(s,s')\ge0$ for all $s\ne s'$, then
$\Ht{\Gen q}t(s,s')\ge0$ for all $t\ge0$ and $s,s'$.
\end{enumerate}
\end{lemma}

\begin{lemma}[Passage to mixing times]\label{lem:mixing}
Let $L$ be a real matrix on a finite set $S$.
\begin{enumerate}[label=(\alph*)]
\item $\tv\mu\nu\ge0$, and $\tv{\mu K}{\nu K}\le\tv\mu\nu$ for every matrix $K$ with nonnegative
entries and row sums $1$.
\item The map $t\mapsto\tv{\Ht Lt(x,\cdot)}\nu$ is continuous. For all $t$ and $x$,
$0\le\wcd L(t)$ and $\wcd L(t,x)\le\wcd L(t)$; if $\varepsilon\ge0$ and $\wcd L(t,x)\le\varepsilon$ for
every $x$, then $\wcd L(t)\le\varepsilon$; if all rows have the distance of the row at some
$x_0\in S$, then $\wcd L(t)=\wcd L(t,x_0)$.
\item $\mix L(\varepsilon)\ge0$, and $\mix L(\varepsilon)\le T$ whenever $T\ge0$ and
$\wcd L(T)\le\varepsilon$.
\item Let $q\colon S\times S\to\R$ be symmetric and nonnegative. Then
$\wcd{\Gen q}(t)\le\wcd{\Gen q}(s)$ for all real $s\le t$, and if $\varepsilon\ge0$ and some $t\ge0$
has $\wcd{\Gen q}(t)\le\varepsilon$, then $\wcd{\Gen q}(\mix{\Gen q}(\varepsilon))\le\varepsilon$.
\item Let $q$ be as in (d), let $r\colon S'\times S'\to\R$ on a finite set $S'$ and let
$\varepsilon\ge0$. If $\wcd{\Gen r}(t)\le\wcd{\Gen q}(t)$ for all $t\ge0$ and some $t\ge0$ has
$\wcd{\Gen q}(t)\le\varepsilon$, then $\mix{\Gen r}(\varepsilon)\le\mix{\Gen q}(\varepsilon)$.
\item Let $q$ and $r$ be as in (e), $T_0\ge0$ and $\varepsilon>0$. If
$\wcd{\Gen r}(t)<\wcd{\Gen q}(t)$ for all $t\ge T_0$, $\varepsilon<\wcd{\Gen q}(T_0)$ and some $t\ge0$
has $\wcd{\Gen q}(t)\le\varepsilon$, then $\mix{\Gen r}(\varepsilon)<\mix{\Gen q}(\varepsilon)$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of (d)--(f)]
(d) For $s\le t$, \cref{lem:heat}(a),(d) give $\Ht{\Gen q}t(x,\cdot)=\Ht{\Gen q}s(x,\cdot)K$ and
$\Unif S=\Unif SK$ with $K=\Ht{\Gen q}{t-s}$, which has nonnegative entries and row sums $1$ by
\cref{lem:heat}(c),(e); so (a) and (b) give the monotonicity. Put $T=\mix{\Gen q}(\varepsilon)\ge0$.
The admissible set is nonempty, so every $t>T$ exceeds an admissible time and has
$\wcd{\Gen q}(t)\le\varepsilon$ by monotonicity; by continuity each row distance is at most
$\varepsilon$ at $T$, and (b) gives $\wcd{\Gen q}(T)\le\varepsilon$. (e) At $T=\mix{\Gen q}(\varepsilon)$,
(d) gives $\wcd{\Gen r}(T)\le\wcd{\Gen q}(T)\le\varepsilon$; apply (c). (f) Let $T=\mix{\Gen q}(\varepsilon)$.
By (d), $\wcd{\Gen q}(T)\le\varepsilon<\wcd{\Gen q}(T_0)$, so $T>T_0$ by monotonicity, and
$\wcd{\Gen r}(T,x)\le\wcd{\Gen r}(T)<\wcd{\Gen q}(T)\le\varepsilon$ for every $x\in S'$. By continuity
and finiteness of $S'$ all row distances of $\Gen r$ stay below $\varepsilon$ at some $t$ with
$T_0<t<T$, and (b), (c) give $\mix{\Gen r}(\varepsilon)\le t<T$.
\end{proof}

In \cref{lem:symmetry}(f) and in \cref{sec:cycle}, addition of vertices of $\nset n$ is modulo $n$,
and on $\Fun kn$ it is coordinatewise.

\begin{lemma}[Symmetries]\label{lem:symmetry}
Let $k,n\in\N$ and let $w$ be a real matrix on $\nset n$.
\begin{enumerate}[label=(\alph*)]
\item $\qI kw$ is symmetric, nonnegative if $w\ge0$ entrywise, and
$(\Gen{\qI kw}f)(x)=\sum_{a<b}w(a,b)\bigl(f(x)-f(\sw ab\circ x)\bigr)$. If $w$ is symmetric, so is
$\qW kw$; if $w\ge0$, then $\qW kw\ge0$; and
$(\Gen{\qW kw}f)(x)=\sum_{\nu\in\nset k}\sum_{z\in\nset n}w(x(\nu),z)\bigl(f(x)-f(x[\nu\mapsto z])\bigr)$.
For every simple graph $G$ on $\nset n$, $\unit G$, $\qI k{\unit G}$ and $\qW k{\unit G}$ are
symmetric and nonnegative.
\item Let $q\colon S\times S\to\R$, $q'\colon S'\times S'\to\R$ and let $e\colon S\to S'$ be a
bijection with $q'(e(x),e(y))=q(x,y)$ for all $x,y$. Then for all $t,\varepsilon\in\R$ and
$x,y\in S$, $\Ht{\Gen{q'}}t(e(x),e(y))=\Ht{\Gen q}t(x,y)$,
$\wcd{\Gen{q'}}(t,e(x))=\wcd{\Gen q}(t,x)$, $\wcd{\Gen{q'}}(t)=\wcd{\Gen q}(t)$ and
$\mix{\Gen{q'}}(\varepsilon)=\mix{\Gen q}(\varepsilon)$. If $x_0\in S$ and every $x\in S$ is $e(x_0)$
for a bijection $e$ of $S$ preserving $q$, then $\wcd{\Gen q}(t)=\wcd{\Gen q}(t,x_0)$ for every $t$.
\item For every $t\in\R$ and every $x\in\Inj nn$, $\dI n(t)=\dI n(t,x)$; in particular
$\dI n(t)=\dI n(t,\mathrm{id})$.
\item If $m\in\N$ and $n=m+1$, then $\wcd{\Gen{\qI mw}}(t)=\wcd{\Gen{\qI{m+1}w}}(t)$ and
$\mix{\Gen{\qI mw}}(\varepsilon)=\mix{\Gen{\qI{m+1}w}}(\varepsilon)$ for all $t,\varepsilon\in\R$.
\item Let $\sigma$ be a permutation of $\nset n$ and $G,G'$ simple graphs on $\nset n$ such that
$\sigma(i)$ and $\sigma(j)$ are adjacent in $G'$ if and only if $i$ and $j$ are adjacent in $G$.
Then for all $t,\varepsilon$ the interchange and walk distances with $k$ labels, and their mixing
times, are the same for $\unit{G'}$ as for $\unit G$.
\item Let $n\ge1$ and let $G$ be a simple graph on $\nset n$ in which $i+c$ and $j+c$ are adjacent
if and only if $i$ and $j$ are, for all $i,j,c$. Then
$\wcd{\Gen{\qW k{\unit G}}}(t)=\wcd{\Gen{\qW k{\unit G}}}(t,0)$ for every $t$, where $0$ is the
constant map.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) follows from \cref{lem:heat}(c), since for fixed $a<b$ only $y=\sw ab\circ x$ contributes and
the maps that agree with $x$ off $\nu$ are the $x[\nu\mapsto z]$. In (b) the bijection $e$ carries
$\Gen q$ to $\Gen{q'}$, hence every power and the exponential series, and reindexing by $e$ carries
rows, suprema and admissible sets; the last claim then follows from \cref{lem:mixing}(b). In (e) the
map $x\mapsto\sigma\circ x$ preserves the rates: for symmetric $w$, $2\qI kw(x,y)$ is the same sum
over all $a\ne b$, and $\sw{\sigma(a)}{\sigma(b)}\circ\sigma=\sigma\circ\sw ab$, while $\sigma$
preserves agreement off $\nu$; in (f) the translation $y\mapsto y+c$ of $\Fun kn$
preserves $\qW k{\unit G}$ and maps $0$ to $c$; apply (b).

(c) For a permutation $\rho$ of $\nset n$ the map $y\mapsto y\circ\rho$ is a bijection of $\Inj nn$
that preserves $\qI nw$, because $z\circ\rho=\sw ab\circ y\circ\rho$ if and only if $z=\sw ab\circ y$.
Every $x\in\Inj nn$ is a bijection of $\nset n$, and $\rho=x$ maps $\mathrm{id}$ to $x$. By (b),
$\dI n(t,x)=\dI n(t,\mathrm{id})$ for every $x$, and the last claim of (b) gives $\dI n(t)=\dI n(t,\mathrm{id})$.

(d) Let $\pi\colon\Inj{m+1}{m+1}\to\Inj m{m+1}$ restrict an injection to the labels $\nset m$. If
$\pi(x)=\pi(y)$ and $x(m)\ne y(m)$, then $y(m)=x(j)=y(j)$ for some $j\in\nset m$, since $x$ is a
bijection, which contradicts injectivity of $y$; so $\pi$ is injective, and since both sets have
$(m+1)!$ elements it is a bijection. As $\pi(\sw ab\circ x)=\sw ab\circ\pi(x)$, injectivity of $\pi$
shows that $\pi(y)=\sw ab\circ\pi(x)$ if and only if $y=\sw ab\circ x$, and $\pi(y)\ne\pi(x)$ if and
only if $y\ne x$; so $\pi$ preserves the rates, and (b) applies.
\end{proof}

%% file: sections/projections.tex

The proof of \cref{thm:exclusion} uses, besides the trace estimate \eqref{eq:trace}, two inputs.
\Cref{lem:gap} describes the single walk through an orthonormal eigenbasis of its generator, and
\cref{lem:projections} compares chains through maps of their state spaces that intertwine the
generators: exclusion with $k$ particles is the image of the interchange process with $k$ labels
under $x\mapsto\im x$, and the interchange process with $k$ labels is the image of the one with $n$
labels under restriction to the first $k$ labels.

Let $n\in\N$ and let $w$ be a matrix of edge rates on $\nset n$. By \cref{lem:heat}(d) the
generator $\Gen w$ is a real symmetric matrix, so by the spectral theorem there is a basis
$(v_j)_{j\in\nset n}$ of $\R^{\nset n}$, orthonormal for $\ip\cdot\cdot$, with $\Gen wv_j=\lambda_jv_j$
for $\lambda_j\in\R$. We fix one such family; the matrix with rows $v_j$ is orthogonal, so
\[
\sum_{j\in\nset n}v_j(a)v_j(b)=\ind{a=b},\qquad \sum_{a\in\nset n}v_j(a)v_{j'}(a)=\ind{j=j'}
\qquad(a,b,j,j'\in\nset n).
\]

The following facts are standard consequences of the spectral theorem and of \cref{lem:heat}(c).

\begin{lemma}[The single walk]\label{lem:gap}
Let $n\in\N$, let $w$ be a matrix of edge rates on $\nset n$, and let $(v_j,\lambda_j)_{j\in\nset n}$
be the eigenbasis of $\Gen w$ fixed above.
\begin{enumerate}[label=(\alph*)]
\item For every $f\colon\nset n\to\R$,
\[
\ip f{\Gen wf}=\frac12\sum_{a\in\nset n}\sum_{b\in\nset n}w(a,b)\bigl(f(a)-f(b)\bigr)^2 .
\]
For every $j\in\nset n$ we have $\sum_av_j(a)^2=1$, $\abs{v_j(a)}\le1$ for every $a$,
$\lambda_j=\frac12\sum_{a,b}w(a,b)(v_j(a)-v_j(b))^2$ and $\lambda_j\ge0$.
\item For all $t\in\R$ and $a,b\in\nset n$,
$\Ht{\Gen w}t(a,b)=\sum_{j\in\nset n}e^{-\lambda_jt}v_j(a)v_j(b)$, and for all $k\in\N$, $t\in\R$
and $x,y\in\Fun kn$,
\[
\Ht{\Gen{\qW kw}}t(x,y)=\prod_{\nu\in\nset k}\Ht{\Gen w}t\bigl(x(\nu),y(\nu)\bigr).
\]
\item If $j\in\nset n$ and $\lambda_j\ne0$, then $\gap w\le\lambda_j$.
\item If $w$ has connected support, then for all $t\in\R$ and $a,b\in\nset n$,
\[
\Bigl|\Ht{\Gen w}t(a,b)-\frac1n\Bigr|\le\sum_{j\in\nset n,\ \lambda_j\ne0}e^{-\lambda_jt}.
\]
\item If $n\ge2$ and $w$ has connected support, then $\gap w>0$, there is $f\colon\nset n\to\R$
with $f\ne0$ and $\Gen wf=\gap w\,f$, and for every $f\colon\nset n\to\R$,
\[
\gap w\Bigl(\sum_{a\in\nset n}f(a)^2-\frac1n\Bigl(\sum_{a\in\nset n}f(a)\Bigr)^2\Bigr)\le
\ip f{\Gen wf}.
\]
\end{enumerate}
\end{lemma}

For a map $\phi\colon S'\to S$ between finite sets and $y\in S$ we call
$\phi^{-1}(y)=\{z\in S':\phi(z)=y\}$ the fibre of $y$. For $k\le n$ let
$\iota_k\colon\nset k\to\nset n$ be the inclusion $i\mapsto i$; an injection
$\nset n\hookrightarrow\nset n$ is a permutation of $\nset n$, and $x\mapsto x\circ\iota_k$ restricts
it to the first $k$ labels.

\begin{lemma}[Projections]\label{lem:projections}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $S,S'$ be finite sets, $A$ a real matrix on $S$, $B$ a real matrix on $S'$ and
$\phi\colon S'\to S$ a map with $B(g\circ\phi)=(Ag)\circ\phi$ for every $g\colon S\to\R$. Then
$\Ht Bt(g\circ\phi)=(\Ht Atg)\circ\phi$ for all $t\in\R$ and $g\colon S\to\R$, and
\[
\sum_{z\in\phi^{-1}(y)}\Ht Bt(s',z)=\Ht At\bigl(\phi(s'),y\bigr)\qquad(t\in\R,\ s'\in S',\ y\in S).
\]
If moreover $\phi$ is surjective and there is $c\in\N$ with $\card{\phi^{-1}(y)}=c$ for every
$y\in S$, then $\wcd A(t)\le\wcd B(t)$ for every $t\in\R$.
\item Let $n,k\in\N$. Every $A\in\Sub kn$ is $\im y$ for some $y\in\Inj kn$. For every
$y\in\Inj kn$ the fibre of $\im y$ under $\im\colon\Inj kn\to\Sub kn$ is
$\{y\circ\pi:\pi\in\Perm k\}$, the map $\pi\mapsto y\circ\pi$ is injective on $\Perm k$, and so
every fibre has $k!$ elements, $\card{\Inj kn}=k!\,\card{\Sub kn}$, and
$\sum_{\pi\in\Perm k}h(y\circ\pi)=\sum_{z\in\Inj kn,\ \im z=\im y}h(z)$ for every
$h\colon\Inj kn\to\R$.
\item Let $n,k\in\N$ and let $w$ be a real matrix on $\nset n$. For every $t\in\R$,
$\dE k(t)\le\dI k(t)$, and if $k\le n$, also $\dI k(t)\le\dI n(t)$. For $t\in\R$, $x\in\Inj kn$
and $A\in\Sub kn$,
\[
\sum_{z\in\Inj kn,\ \im z=A}\Ht{\Gen{\qI kw}}t(x,z)=\Ht{\Gen{\qE kw}}t(\im x,A).
\]
If $k\le n$, then every $y\in\Inj kn$ is $\sigma\circ\iota_k$ for some permutation $\sigma$ of
$\nset n$, and the number of permutations $\sigma$ with $\sigma\circ\iota_k=y$ is the same for all
$y\in\Inj kn$.
\item Let $n\in\N$ and let $w$ be a real matrix on $\nset n$. Then $\dE n(t)=0$ for every
$t\in\R$, and $\TE n(\delta)=0$ for every $\delta\ge0$.
\item Let $n,k\in\N$ and let $w$ be a real matrix on $\nset n$. Then $\qE kw(A,B)=\qE kw(B,A)$
for all $A,B\in\Sub kn$, and if $w(i,j)\ge0$ for all $i,j$, then $\qE kw(A,B)\ge0$ for all $A,B$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The intertwining relation passes from $B$ and $A$ to their powers, by induction, and hence to
$\Ht Bt$ and $\Ht At$; for $g$ the indicator of $y$ it gives the displayed identity. Now let $\phi$
be surjective with fibres of size $c$. Since $\wcd B(t)\ge0$, by \cref{lem:mixing}(b) it suffices
to bound the row of $\Ht At$ at every $y\in S$ by $\wcd B(t)$. Such a $y$ is some $\phi(s')$; then
$c>0$, since the fibre of $y$ contains $s'$, and $\card{S'}=c\,\card S$, so the uniform distribution
on $S$ is the image of the one on $S'$. The row of $\Ht At$ at $\phi(s')$ is the image of the row of
$\Ht Bt$ at $s'$, and taking images does not increase the total-variation distance, by the triangle
inequality on each fibre; so the row at $y$ is at most $\wcd B(t)$.

(b) The increasing enumeration of $A$ has image $A$. If $\im z=\im y$, then $\pi=y^{-1}\circ z$,
with $y^{-1}$ the inverse of $y$ on its image, is a permutation of $\nset k$ with $z=y\circ\pi$;
conversely $\im(y\circ\pi)=\im y$. Injectivity of $\pi\mapsto y\circ\pi$ follows from that of $y$,
and the rest is counting by fibres and a change of variables.

(c) By \cref{lem:symmetry}(a), $(\Gen{\qI kw}f)(x)=\sum_{a<b}w(a,b)(f(x)-f(\sw ab\circ x))$, and in
the same way, by \cref{lem:heat}(c) and the definition of the exclusion rates (\cref{sec:defs}),
$(\Gen{\qE kw}g)(A)=\sum_{a<b}w(a,b)(g(A)-g(\sw ab(A)))$. Since $\im(\sw ab\circ x)=\sw ab(\im x)$,
the map $\im$ intertwines the two generators, and (a), (b) give $\dE k\le\dI k$ and the identity.
For $k\le n$ the map $x\mapsto x\circ\iota_k$ from $\Inj nn$ to $\Inj kn$ intertwines
$\Gen{\qI nw}$ and $\Gen{\qI kw}$, since $(\sw ab\circ x)\circ\iota_k=\sw ab\circ(x\circ\iota_k)$. It is
onto, since a bijection between the $k$-sets $\iota_k(\nset k)$ and $\im y$ extends to $\nset n$ by
matching the complements, and if $\sigma_y\circ\iota_k=y$, left multiplication by $\sigma_y$ maps the
fibre of $\iota_k$ bijectively onto the fibre of $y$. Then (a) gives $\dI k\le\dI n$.

(d) $\Sub nn$ has the single element $\nset n$, so every row is the uniform distribution on it, and
$\dE n(0)=0\le\delta$ gives $\TE n(\delta)=0$ by \cref{lem:mixing}(c).

(e) Since $\sw ab$ is an involution, $B=\sw ab(A)$ if and only if $A=\sw ab(B)$, so the sums
defining $\qE kw(A,B)$ and $\qE kw(B,A)$ agree term by term; each term is $0$ or some $w(a,b)$.
\end{proof}

%% file: sections/labels.tex

This subsection reduces \cref{thm:exclusion} to the trace estimate \eqref{eq:trace} below, which is
proved in \cref{thm:trace}. The interchange process moves labels by swapping the contents of
vertices; by \cref{lem:comparison}(f) its Dirichlet form dominates, up to the factor
$\gap w/(\Ccmp k)$, the Dirichlet form of the chain that permutes the $k$ labels among the occupied
vertices by uniformly chosen transpositions. The two generators commute, so the interchange kernel
at time $2t$ is dominated in quadratic form by the label kernel at time $2ta$, whose diagonal is
controlled by the trace of the random-transposition kernel (\cref{lem:density}). In
\cref{prop:cost} a row of the interchange process is first corrected, at the cost of the exclusion
distance, to a distribution whose mass on every set of occupied vertices is uniform, and then mixed
inside the fibres at the cost of the label term.

Let $n\in\N$, let $u$ be a real matrix on $\nset n$, let $Y$ be a
finite set and let $\alpha\colon\Perm n\to\mathrm{Perm}(Y)$ be a group homomorphism into the
permutations of $Y$. The \emph{pair energy} of $F\colon Y\to\R$ is
\[
\Bv u^\alpha(F)=\sum_{i\in\nset n}\sum_{j\in\nset n}\ind{i<j}\,u(i,j)\sum_{y\in Y}F(y)\Bigl(F(y)-F\bigl(\alpha(\sw ij)^{-1}(y)\bigr)\Bigr).
\]
The left and right multiplications are the homomorphisms
$\alpha_{\mathrm L},\alpha_{\mathrm R}\colon\Perm n\to\mathrm{Perm}(\Perm n)$ with
$\alpha_{\mathrm L}(\pi)(\sigma)=\pi\sigma$ and $\alpha_{\mathrm R}(\pi)(\sigma)=\sigma\pi^{-1}$, and the
\emph{left} and \emph{right energies} of $G\colon\Perm n\to\R$ are
\begin{gather*}
\Le u(G)=\sum_{i,j\in\nset n}u(i,j)\sum_{\sigma\in\Perm n}G(\sigma)\bigl(G(\sigma)-G(\sw ij\sigma)\bigr),\\
\Ri u(G)=\sum_{a,b\in\nset n}u(a,b)\sum_{\sigma\in\Perm n}G(\sigma)\bigl(G(\sigma)-G(\sigma\sw ab)\bigr).
\end{gather*}
The \emph{complete rates} $\Cn n$ are the matrix on $\nset n$ with $\Cn n(i,i)=0$ and
$\Cn n(i,j)=1$ for $i\ne j$. A complex matrix $M$ on a finite set $I$ is positive semidefinite if
it is Hermitian and $\sum_{s,s'\in I}\overline{\xi(s)}M(s,s')\xi(s')$ is a nonnegative real number
for every $\xi\colon I\to\C$; a real matrix is positive semidefinite if it is symmetric and
$\ip x{Mx}\ge0$ for every real $x$. A unitary representation of $\Perm n$ on $\C^I$ is a group
homomorphism $\rho$ from $\Perm n$ to the unitary complex matrices on $I$.

For $n,k\in\N$ the \emph{label rates} are the function $\ell_{n,k}$ on $(\Inj kn)\times(\Inj kn)$ with
$\ell_{n,k}(x,y)=\sum_{a,b\in\nset k}\ind{a<b,\ y=x\circ\sw ab}$, and $R=\Gen{\ell_{n,k}}$. Thus $R$
exchanges the positions of two labels $a<b$ at rate one, wherever they are, while the interchange
generator exchanges the contents of two vertices $a<b$ at rate $w(a,b)$. By \cref{lem:heat}(c), and
since for $a<b$ the only $y$ with $y=x\circ\sw ab$ is $x\circ\sw ab$,
\[
(Rf)(x)=\sum_{a\in\nset k}\sum_{b\in\nset k}\ind{a<b}\bigl(f(x)-f(x\circ\sw ab)\bigr)\qquad
(f\colon\Inj kn\to\R,\ x\in\Inj kn).
\]
The \emph{restricted complete rates} are the matrix $C_{n,k}$ on $\nset n$ with $C_{n,k}(a,b)=n/k$
if $a\ne b$, $a<k$ and $b<k$, and $C_{n,k}(a,b)=0$ otherwise. If $k\le n$, the \emph{restriction} is
the map $\rho_k\colon\Perm n\to\Inj kn$, $\rho_k(\sigma)=\sigma\circ\iota_k$.

\begin{lemma}[Comparison of forms]\label{lem:comparison}
Let $n\in\N$.
\begin{enumerate}[label=(\alph*)]
\item Let $v,w$ be matrices of edge rates on $\nset n$ such that $\Gen w-\Gen v$ is positive
semidefinite, let $I$ be a finite set and let $\rho$ be a unitary representation of $\Perm n$
on $\C^I$. Put $H_\rho(u)=\sum_{i<j}u(i,j)\bigl(1-\rho(\sw ij)\bigr)$ for a real matrix $u$ on
$\nset n$. Then $146\,H_\rho(w)-H_\rho(v)$ is positive semidefinite.
\item Let $v,w$ be matrices of edge rates on $\nset n$. If $\ip x{\Gen vx}\le\ip x{\Gen wx}$ for
every $x\colon\nset n\to\R$, then $\Gen w-\Gen v$ is positive semidefinite. If $\Gen w-\Gen v$ is
positive semidefinite, then $\Bv v^\alpha(F)\le146\,\Bv w^\alpha(F)$ for every finite set $Y$,
every homomorphism $\alpha\colon\Perm n\to\mathrm{Perm}(Y)$ and every $F\colon Y\to\R$.
\item Let $u$ be a symmetric real matrix on $\nset n$. For every $G\colon\Perm n\to\R$,
$\Bv u^{\alpha_{\mathrm L}}(G)=\Le u(G)/2$ and $\Bv u^{\alpha_{\mathrm R}}(G)=\Ri u(G)/2$. Moreover
$\Le{\Cn n}(G)=\Ri{\Cn n}(G)$ for every $G$, and $\ip x{\Gen{\Cn n}x}=n\sum_ax(a)^2-(\sum_ax(a))^2$ for
every $x\colon\nset n\to\R$.
\item If $n\ge2$ and $w$ is a matrix of edge rates on $\nset n$ with connected support, then for
every $G\colon\Perm n\to\R$,
\[
\frac{\gap w}n\,\Ri{\Cn n}(G)\le146\,\Le w(G).
\]
\item Let $k\in\N$. Then $C_{n,k}$ is a matrix of edge rates, and if $1\le k\le n$, then for every
$x\colon\nset n\to\R$,
\[
\ip x{\Gen{C_{n,k}}x}\le\ip x{\Gen{\Cn n}x}.
\]
\item Let $n\ge2$, let $w$ be a matrix of edge rates on $\nset n$ with connected support, and let
$1\le k\le n$. Then for every $f\colon\Inj kn\to\R$,
\[
\frac{\gap w}{\Ccmp k}\,\ip f{Rf}\le\ip f{\Gen{\qI kw}f}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) This is \cite[Theorem~1.1, p.~3]{Li}, in the form \path{interchange_comparison} of batch
\texttt{B0118}, where the Laplacian of $u$ is the matrix $\diag(\sum_ju(i,j))_i-u$. Its entry at $(i,i)$ is
$\sum_{j\ne i}u(i,j)$ and its entry at $(i,j)$, $j\ne i$, is $-u(i,j)$, so it equals $\Gen u$
(\cref{sec:defs}).

(b) If the forms are ordered, then $\Gen w-\Gen v$ is symmetric by \cref{lem:heat}(d) and has a
nonnegative form. For the second assertion, for a permutation $g$ of $\nset n$ let $M_g$ be the
complex matrix on $Y$ with $(M_g\xi)(y)=\xi(\alpha(g)^{-1}(y))$. Then $M_{gh}=M_gM_h$, since
$\alpha(gh)^{-1}=\alpha(h)^{-1}\alpha(g)^{-1}$, and $M_g$ is a permutation matrix, hence unitary, so
$\rho(g)=M_g$ is a unitary representation of $\Perm n$ on $\C^Y$. For a real matrix $u$ and
$\xi=F$, the quadratic form of $H_\rho(u)$ is
$\sum_{i<j}u(i,j)\sum_yF(y)(F(y)-(M_{\sw ij}F)(y))=\Bv u^\alpha(F)$, and by (a) the form of
$146H_\rho(w)-H_\rho(v)$ at $F$, which is $146\Bv w^\alpha(F)-\Bv v^\alpha(F)$, is nonnegative.

(c) If $M$ is a real matrix on $\nset n$ with $M(i,j)=M(j,i)$ and $M(i,i)=0$ for all $i,j$, then
$\sum_{i,j}\ind{i<j}M(i,j)=\frac12\sum_{i,j}M(i,j)$, by the three cases $i<j$, $i=j$, $j<i$. Since
$\sw ij^{-1}=\sw ij$, we have $\alpha_{\mathrm L}(\sw ij)^{-1}(\sigma)=\sw ij\sigma$ and
$\alpha_{\mathrm R}(\sw ij)^{-1}(\sigma)=\sigma\sw ij$; the identity applied to
$M(i,j)=u(i,j)\sum_\sigma G(\sigma)(G(\sigma)-G(\sw ij\sigma))$, and to its analogue with
$\sigma\sw ij$, gives the first two assertions. For the complete rates, $\sw ij\sigma=\sigma\sw{\sigma^{-1}(i)}{\sigma^{-1}(j)}$
and $(i,j)\mapsto(\sigma^{-1}(i),\sigma^{-1}(j))$ is a bijection of $\nset n\times\nset n$, so the two
energies agree. Finally $(\Gen{\Cn n}x)(a)=\sum_b(x(a)-x(b))=nx(a)-\sum_bx(b)$ by \cref{lem:heat}(c).

(d) By \cref{lem:gap}(e), $\gap w>0$, and $v=(\gap w/n)\Cn n$ is a matrix of edge rates. By (c) and
\cref{lem:gap}(e), for every $x$,
\[
\ip x{\Gen vx}=\gap w\Bigl(\sum_ax(a)^2-\frac1n\Bigl(\sum_ax(a)\Bigr)^2\Bigr)\le\ip x{\Gen wx}.
\]
By (b) and (c), $\Le v(G)\le146\,\Le w(G)$. Since $\Le v(G)=(\gap w/n)\Le{\Cn n}(G)$ and
$\Le{\Cn n}(G)=\Ri{\Cn n}(G)$ by (c), the assertion follows.

(e) The matrix $C_{n,k}$ is symmetric, vanishes on the diagonal and is nonnegative. Let
$1\le k\le n$, let $J$ be the set of $a\in\nset n$ with $a<k$, and let $m=n-k$. By \cref{lem:heat}(c),
\[
\ip x{\Gen{C_{n,k}}x}=n\sum_{a\in J}x(a)^2-\frac nk\Bigl(\sum_{a\in J}x(a)\Bigr)^2 ,
\]
and by (c), $\ip x{\Gen{\Cn n}x}=n\sum_ax(a)^2-(\sum_ax(a))^2$. Put $p=\sum_{a\in J}x(a)$,
$p'=\sum_{a\notin J}x(a)$ and $s=\sum_{a\notin J}x(a)^2$. It suffices to show
$(p+p')^2\le ns+\frac nkp^2$. If $m=0$, then $p'=0$ and this is clear. If $m>0$, then
$p'^2\le ms$ by the Cauchy--Schwarz inequality, and
\[
km\Bigl(ns+\frac nkp^2-(p+p')^2\Bigr)\ge nkp'^2+nmp^2-km(p+p')^2
=(mp-kp')^2\ge0,
\]
using $n=k+m$.

(f) Put $J=\iota_k(\nset k)$. Let $c$ be the number of $\sigma\in\Perm n$ with $\rho_k(\sigma)=\rho_k(1)$;
then $c>0$, since $\sigma=1$ is counted. For $\pi,\sigma\in\Perm n$ and $a,b\in\nset k$,
\[
\rho_k(\pi\sigma)=\pi\circ\rho_k(\sigma),\qquad
\rho_k\bigl(\sigma\sw{\iota_k(a)}{\iota_k(b)}\bigr)=\rho_k(\sigma)\circ\sw ab,
\]
and by \cref{lem:projections}(c) $\rho_k$ is surjective with all fibres of size $c$, so
$\sum_\sigma h(\rho_k(\sigma))=c\sum_xh(x)$ for every $h\colon\Inj kn\to\R$. By \cref{lem:symmetry}(a)
and the identity in the proof of (c),
\[
\ip f{\Gen{\qI kw}f}=\frac12\sum_{i,j\in\nset n}w(i,j)\sum_{x}f(x)\bigl(f(x)-f(\sw ij\circ x)\bigr),\qquad
\ip f{Rf}=\frac12\sum_{a,b\in\nset k}\sum_xf(x)\bigl(f(x)-f(x\circ\sw ab)\bigr).
\]
Put $G=f\circ\rho_k$. By the two identities for $\rho_k$ and the fibre count, $\Le w(G)=2c\,\ip f{\Gen{\qI kw}f}$
and
\[
\Ri{C_{n,k}}(G)=\frac nk\sum_{a,b\in\nset k}\sum_{\sigma}G(\sigma)\Bigl(G(\sigma)-G\bigl(\sigma\sw{\iota_k(a)}{\iota_k(b)}\bigr)\Bigr)=\frac nk\,2c\,\ip f{Rf},
\]
because $C_{n,k}$ vanishes outside $J\times J$ and on the diagonal. By (e), (b) for $\alpha_{\mathrm R}$
and (c), $\Ri{C_{n,k}}(G)\le146\,\Ri{\Cn n}(G)$. Multiplying by $\gap w/n\ge0$ and using (d),
\[
\frac{\gap w}k\,2c\,\ip f{Rf}\le146\,\frac{\gap w}n\Ri{\Cn n}(G)\le146^2\cdot2c\,\ip f{\Gen{\qI kw}f},
\]
and dividing by $2c\cdot146^2>0$ gives the assertion.
\end{proof}

For $k\in\N$ the \emph{transposition rates} are the function on $\Perm k\times\Perm k$ with
\begin{equation}\label{eq:transposition-rates}
\tau_k(\sigma,\pi)=\sum_{a\in\nset k}\sum_{b\in\nset k}\ind{a<b,\ \pi=\sigma\sw ab},
\end{equation}
and for $u\in\R$ we write $\Ktr ku=\Ht{\Gen{\tau_k}}u$ for the heat kernel of their generator. As
for $R$, $(\Gen{\tau_k}h)(\sigma)=\sum_{a<b}(h(\sigma)-h(\sigma\sw ab))$. Both $\ell_{n,k}$ and
$\tau_k$ are symmetric and nonnegative, since $y=x\circ\sw ab$ if and only if $x=y\circ\sw ab$, and
$\pi=\sigma\sw ab$ if and only if $\sigma=\pi\sw ab$. We say that the \emph{trace estimate} holds if
for every $k\in\N$ and every real $u\ge0$
\begin{equation}\tag{T}\label{eq:trace}
\tr\Ktr ku\le\exp\bigl(k^2e^{-uk/2}\bigr).
\end{equation}
It is proved in \cref{thm:trace}.

The number $\binom nk$ of sets of occupied vertices does not enter the label term, for the following
reason. The density $f$ used in the proof of \cref{prop:cost} is nonnegative and has the mass $k!$
on every orbit $\{x\circ\pi:\pi\in\Perm k\}$. On each orbit the label kernel acts as the
random-transposition kernel (\cref{lem:density}(b)), whose diagonal entry $\Ktr ku(1,1)$ is the same
at every point and dominates every other entry (\cref{lem:density}(c)). Hence
$\ip f{\Ht Ruf}\le\Ktr ku(1,1)\,k!\sum_xf(x)=\tr\Ktr ku\sum_xf(x)$: the bound is the trace times the
total mass, with no factor counting the orbits.

\begin{lemma}[Densities]\label{lem:density}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $n,k\in\N$ and let $w$ be a real matrix on $\nset n$. Then
$\Gen{\qI kw}R=R\,\Gen{\qI kw}$.
\item Let $n,k\in\N$, $u\in\R$, $g\colon\Inj kn\to\R$ and $x\in\Inj kn$. Then
\[
\bigl(\Ht Rug\bigr)(x)=\sum_{\pi\in\Perm k}\Ktr ku(1,\pi)\,g(x\circ\pi).
\]
\item Let $k\in\N$ and $u\in\R$. For all $\sigma,\pi\in\Perm k$,
$\Ktr ku(\sigma,\sigma)=\Ktr ku(1,1)$ and $\Ktr ku(1,\pi)\le\Ktr ku(1,1)$, and
$\tr\Ktr ku=k!\,\Ktr ku(1,1)$.
\item Let $n,k\in\N$, $u\in\R$, and let $f\colon\Inj kn\to\R$ satisfy $f(x)\ge0$ for every $x$. Then
\[
\ip f{\Ht Ruf}\le\sum_{x\in\Inj kn}f(x)\,\Ktr ku(1,1)\sum_{\pi\in\Perm k}f(x\circ\pi).
\]
\item Let $S$ be a finite set, let $L,R'$ be symmetric real matrices on $S$ with $LR'=R'L$, and let
$a\in\R$ satisfy $a\ip g{R'g}\le\ip g{Lg}$ for every $g\colon S\to\R$. Then for every $t\ge0$ and
$f\colon S\to\R$,
\[
\ip f{\Ht L{2t}f}\le\ip f{\Ht{R'}{2ta}f}.
\]
\item Assume \eqref{eq:trace}. Let $n\ge2$, let $w$ be a matrix of edge rates on $\nset n$ with
connected support, let $1\le k\le n$, put $a=\gap w/(\Ccmp k)$, and let $t\ge0$. Let
$f\colon\Inj kn\to\R$ satisfy $f(x)\ge0$ and $\sum_{\pi\in\Perm k}f(x\circ\pi)=k!$ for every
$x\in\Inj kn$. Then
\[
\ip f{\Ht{\Gen{\qI kw}}{2t}f}\le\exp\bigl(k^2e^{-(2ta)k/2}\bigr)\sum_{x\in\Inj kn}f(x).
\]
\item Let $S$ be a finite set, let $q\colon S\times S\to\R$ be symmetric and nonnegative, let
$t\in\R$, and let $f\colon S\to\R$ satisfy $\sum_{x\in S}f(x)=\card S$. Then
\[
\tv{\mu\Ht{\Gen q}t}{\Unif S}\le\frac12\sqrt{\frac{\ip f{\Ht{\Gen q}{2t}f}}{\card S}-1},
\qquad \mu(x)=\frac{f(x)}{\card S},
\]
where the square root of a negative number is read as $0$ and a quotient by $0$ as $0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $L=\Gen{\qI kw}$, $x^{ij}=\sw ij\circ x$ and $x_{ab}=x\circ\sw ab$. By
\cref{lem:symmetry}(a) and the formula for $R$, $(LRg)(x)$ and $(RLg)(x)$ are the double sums over
$i<j$ in $\nset n$ and $a<b$ in $\nset k$ of
$w(i,j)\bigl(g(x)-g(x_{ab})-g(x^{ij})+g((x^{ij})_{ab})\bigr)$ and of the same expression with
$(x_{ab})^{ij}$ in place of $(x^{ij})_{ab}$. Both are $\sw ij\circ x\circ\sw ab$, so the two sums
agree for every $g$.

(b) Let $\psi(\pi)=x\circ\pi$ for $\pi\in\Perm k$. Then
$(\Gen{\tau_k}(g\circ\psi))(\pi)=\sum_{a<b}(g(x\circ\pi)-g(x\circ\pi\sw ab))=(Rg)(\psi(\pi))$, so
$\Gen{\tau_k}(g\circ\psi)=(Rg)\circ\psi$, and \cref{lem:projections}(a) gives
$\Ktr ku(g\circ\psi)=(\Ht Rug)\circ\psi$; evaluate at $\pi=1$.

(c) Left multiplication by $\sigma$ is a bijection of $\Perm k$ preserving $\tau_k$, so
$\Ktr ku(\sigma,\sigma)=\Ktr ku(1,1)$ by \cref{lem:symmetry}(b). Let $P=\Ktr k{u/2}$, symmetric by
\cref{lem:heat}(d), with $\Ktr ku=P^2$ by \cref{lem:heat}(a). Then
$\Ktr ku(\sigma,\sigma)=\sum_\nu P(\sigma,\nu)^2\ge0$, and by the Cauchy--Schwarz inequality
$\Ktr ku(1,\pi)^2\le\Ktr ku(1,1)\Ktr ku(\pi,\pi)=\Ktr ku(1,1)^2$. The trace is the sum of the $k!$
equal diagonal entries.

(d) By (b) and (c), $(\Ht Ruf)(x)\le\Ktr ku(1,1)\sum_\pi f(x\circ\pi)$, since $f\ge0$; multiply by
$f(x)\ge0$ and sum over $x$.

(e) Put $Q=L-aR'$, a symmetric matrix commuting with $R'$ whose form is nonnegative. Then
$\Ht L{2t}=\Ht{R'}{2ta}\Ht Q{2t}=EG^2E$ with the commuting symmetric matrices $E=\Ht{R'}{ta}$ and
$G=\Ht Qt$ (\cref{lem:heat}(a),(d)), so $\ip f{\Ht L{2t}f}=\nrm{GEf}_2^2$. For every $h$ the
function $s\mapsto\nrm{\Ht Qsh}_2^2$ has derivative $-2\ip{\Ht Qsh}{Q\Ht Qsh}\le0$, so the squared
norm does not increase under $\Ht Qs$, $s\ge0$. With $h=Ef$,
$\ip f{\Ht L{2t}f}\le\nrm{Ef}_2^2=\ip f{\Ht{R'}{2ta}f}$.

(f) Write $L=\Gen{\qI kw}$. The interchange generator is symmetric by \cref{lem:symmetry}(a) and
\cref{lem:heat}(d), and $R$ is symmetric by the symmetry of the label rates noted before this lemma.
They commute by (a), and $a\ip g{Rg}\le\ip g{Lg}$ for every $g$ by \cref{lem:comparison}(f). Hence
(e) gives $\ip f{\Ht L{2t}f}\le\ip f{\Ht R{2ta}f}$, and (d) with $u=2ta$, the orbit sums of $f$ and
(c) give
\[
\ip f{\Ht R{2ta}f}\le\sum_xf(x)\,\Ktr k{2ta}(1,1)\,k!=\tr\Ktr k{2ta}\sum_xf(x).
\]
Since $\gap w>0$ by \cref{lem:gap}(e), $u=2ta\ge0$, and \eqref{eq:trace} bounds the trace by
$\exp(k^2e^{-(2ta)k/2})$; this factor multiplies $\sum_xf(x)\ge0$.

(g) Put $N=\card S$, $P=\Ht{\Gen q}t$ and $D=\ip f{\Ht{\Gen q}{2t}f}$. If $N=0$, the left side is an
empty sum and the right side is nonnegative. Let $N>0$. By \cref{lem:heat}(d), $P$ is symmetric and its columns
sum to $1$, so $(\mu P)(y)=(Pf)(y)/N$, $\sum_y(Pf)(y)=N$ and, with $\Ht{\Gen q}{2t}=P^2$,
$\sum_y(Pf)(y)^2=D$. Therefore $\sum_y((Pf)(y)-1)^2=D-N$, so the radicand $D/N-1$ is nonnegative, and
by the Cauchy--Schwarz inequality
\[
\tv{\mu P}{\Unif S}=\frac1{2N}\sum_{y\in S}\abs{(Pf)(y)-1}\le\frac1{2N}\sqrt{N(D-N)}
=\frac12\sqrt{\frac DN-1}. \qedhere
\]
\end{proof}

\begin{proposition}[The cost of labels]\label{prop:cost}
Assume \eqref{eq:trace}.
\begin{enumerate}[label=(\alph*)]
\item Let $n\ge2$, let $w$ be a matrix of edge rates on $\nset n$ with connected support, let
$k\in\N$ with $1\le k\le n$, let $0<\varepsilon\le1/4$, and let $s\ge0$ satisfy
$\dE k(s)\le\varepsilon/2$. Then
\[
\dI k\Bigl(s+\frac{\Cexc}{\gap w}\log(k/\varepsilon)\Bigr)\le\varepsilon .
\]
\item For every $n\in\N$ and every real matrix $w$ on $\nset n$ such that $n\ge2$, $w$ is a matrix
of edge rates and $w$ has connected support, for every $k\in\N$ with $1\le k\le n$ and every real
$\varepsilon$ with $0<\varepsilon\le1/4$,
\[
\TI k(\varepsilon)\le\TE k(\varepsilon/2)+\frac{\Cexc}{\gap w}\log(k/\varepsilon).
\]
\item Let $n\ge2$, let $w$ be a matrix of edge rates on $\nset n$ with connected support, let
$k\in\N$ with $k\le n$, and let $\delta>0$. Then there is $t\ge0$ with $\dE k(t)\le\delta$.
\end{enumerate}
\end{proposition}

\begin{proof}
We first show that for all real $k\ge1$ and $0<\varepsilon\le1/4$,
\begin{equation*}
\exp\Bigl(k^2\exp\bigl(-\tfrac52\log(k/\varepsilon)\bigr)\Bigr)-1\le\varepsilon^2 .
\end{equation*}
Put $y=\log(k/\varepsilon)$; since $k/\varepsilon\ge4$, $e^y=k/\varepsilon$, $e^{-y}=\varepsilon/k$ and
$e^{y/2}\ge2$. The number $X=k^2e^{-5y/2}=k^2(e^{-y})^2e^{-y/2}=\varepsilon^2e^{-y/2}$ therefore
satisfies $0\le X\le\varepsilon^2/2\le1$, and $e^X-1\le2X\le\varepsilon^2$, since
$\abs{e^X-1}\le2\abs X$ for $\abs X\le1$.

(a) Put $t=(\Cexc/\gap w)\log(k/\varepsilon)$. By \cref{lem:gap}(e), $\gap w>0$, and
$k/\varepsilon\ge4$, so $t\ge0$. Write $L=\Gen{\qI kw}$, $N=\card{\Inj kn}$ and $M=\card{\Sub kn}$.
By \cref{lem:projections}(b), $N=k!\,M$, and $M>0$. By \cref{lem:projections}(e) and
\cref{lem:symmetry}(a) both rate functions are symmetric and nonnegative.

Fix $x_0\in\Inj kn$. Let $\mu$ be the row of $\Ht Ls$ at $x_0$ and $\nu$ the row of
$\Ht{\Gen{\qE kw}}s$ at $\im x_0$. Then $\mu\ge0$ by \cref{lem:heat}(e), and
$\sum_{z:\,\im z=A}\mu(z)=\nu(A)$ for every $A\in\Sub kn$ by \cref{lem:projections}(c), so also
$\nu\ge0$. Put $U=1/M$ and
\[
\mu'(z)=\begin{cases}U/k!&\text{if }\nu(\im z)=0,\\ U\mu(z)/\nu(\im z)&\text{if }\nu(\im z)\ne0,\end{cases}
\qquad f=N\mu'.
\]
Then $\mu'\ge0$. Every fibre $\{z:\im z=A\}$ has $k!$ elements (\cref{lem:projections}(b)), so the
mass of $\mu'$ on it is $k!\cdot U/k!=U$ if $\nu(A)=0$ and $U\nu(A)/\nu(A)=U$ otherwise. Summing
over the $M$ fibres, $\sum_z\mu'(z)=MU=1$, hence $f\ge0$ and $\sum_zf(z)=N$. For every
$x\in\Inj kn$, by \cref{lem:projections}(b),
$\sum_{\pi\in\Perm k}f(x\circ\pi)=N\sum_{z:\,\im z=\im x}\mu'(z)=NU=k!$.

We first compare $\mu$ with $\mu'$ fibre by fibre. If $\nu(A)=0$, then $\mu$
vanishes on the fibre of $A$, being nonnegative with sum $0$ there, and
$\sum_{z:\,\im z=A}\abs{\mu(z)-\mu'(z)}=k!\cdot U/k!=\abs{\nu(A)-U}$. If $\nu(A)\ne0$, then
$\nu(A)>0$ and $\abs{\mu(z)-U\mu(z)/\nu(A)}=\mu(z)\abs{\nu(A)-U}/\nu(A)$, whose sum over the fibre
is $\abs{\nu(A)-U}$. Summing over $A$,
\[
\tv\mu{\mu'}=\tv\nu{\Unif{\Sub kn}}\le\dE k(s)\le\varepsilon/2,
\]
by \cref{lem:mixing}(b) and the hypothesis on $s$.

Next we mix inside the fibres. Since $\mu'=f/N$, \cref{lem:density}(g) gives
\[
\tv{\mu'\Ht Lt}{\Unif{\Inj kn}}\le\frac12\sqrt{\frac{\ip f{\Ht L{2t}f}}N-1}.
\]
By \cref{lem:density}(f) at the time $t\ge0$ and $\sum_zf(z)=N$,
$\ip f{\Ht L{2t}f}/N\le\exp(k^2e^{-(2ta)k/2})$ with $a=\gap w/(\Ccmp k)$. Here
$(2ta)k/2=\Cexc\log(k/\varepsilon)/\Ccmp=\frac52\log(k/\varepsilon)$, because $\Ccmp=21316$ and
$\Cexc=\frac52\cdot21316$. By the inequality shown first, applied to the real number $k\ge1$, the
radicand is at most $\varepsilon^2$, so $\tv{\mu'\Ht Lt}{\Unif{\Inj kn}}\le\varepsilon/2$.

Finally, the matrix $\Ht Lt$ has nonnegative entries and rows summing to $1$
(\cref{lem:heat}(c),(e)), so by \cref{lem:mixing}(a), $\tv{\mu\Ht Lt}{\mu'\Ht Lt}\le\tv\mu{\mu'}\le\varepsilon/2$.
By \cref{lem:heat}(a) the row of $\Ht L{s+t}$ at $x_0$ is $\mu\Ht Lt$, and the triangle inequality
for $\tv\cdot\cdot$ gives
\[
\tv{\Ht L{s+t}(x_0,\cdot)}{\Unif{\Inj kn}}\le\tv{\mu\Ht Lt}{\mu'\Ht Lt}+\tv{\mu'\Ht Lt}{\Unif{\Inj kn}}\le\varepsilon .
\]
As $x_0$ was arbitrary and $\varepsilon\ge0$, \cref{lem:mixing}(b) gives $\dI k(s+t)\le\varepsilon$.

(c) Put $\varepsilon=\min(\delta,1/4)$. By \cref{lem:projections}(d), $\dE n(0)=0\le\varepsilon/2$,
and (a) with $n$ labels and $s=0$ gives $\dI n(t)\le\varepsilon$ for
$t=(\Cexc/\gap w)\log(n/\varepsilon)$, and $t\ge0$ since $\gap w>0$ and $n/\varepsilon\ge8$. By \cref{lem:projections}(c),
$\dE k(t)\le\dI k(t)\le\dI n(t)\le\varepsilon\le\delta$.

(b) By (c) with $\delta=\varepsilon/2$ there is $t\ge0$ with $\dE k(t)\le\varepsilon/2$. The
exclusion rates are symmetric and nonnegative by \cref{lem:projections}(e), so \cref{lem:mixing}(d)
gives $\dE k(s)\le\varepsilon/2$ for $s=\TE k(\varepsilon/2)$, and $s\ge0$ by \cref{lem:mixing}(c).
By (a), $\dI k(s+t')\le\varepsilon$ for $t'=(\Cexc/\gap w)\log(k/\varepsilon)\ge0$, and
\cref{lem:mixing}(c) gives $\TI k(\varepsilon)\le s+t'$.
\end{proof}

%% file: sections/trace.tex
This subsection proves the trace estimate \eqref{eq:trace}, which \cref{prop:cost} takes as a
hypothesis, states the distance inequality with a free split of the time (\cref{thm:time-split}),
and completes the proof of \cref{thm:exclusion}. The bound of \cref{thm:trace} does not depend on
the number of vertices $n$, and this is what keeps $n$ out of the label cost.

Standard tableaux of size $k\in\N$ are encoded as words $W\colon\nset k\to\N$, the letter $W(m)$
being the row, counted from $0$, into which the entry $m$ is placed. For $r,m\in\N$ let
$\pre rm=\card{\{l\in\nset k:l<m,\ W(l)=r\}}$. The word $W$ is a \emph{Yamanouchi word} if
$\pre{W(m)}m<\pre{W(m)-1}m$ for every $m\in\nset k$ with $W(m)>0$, and $\Tab k$ is the set of
Yamanouchi words $W\colon\nset k\to\N$ with $W(m)<k$ for every $m$. The \emph{shape} of $W$ is
$\shp W\colon\N\to\N$, $\shp W_r=\pre rk$, and the \emph{content} of $m\in\nset k$ is the integer
$c_m(W)=\pre{W(m)}m-W(m)$, the column of $m$ minus its row. We write $\SSh k$ for the set of pairs
$(U,V)\in\Tab k\times\Tab k$ with $\shp U=\shp V$, and
\[
\theta(W)=\card{\{(a,b)\in\nset k\times\nset k:a<b\}}-\sum_{m\in\nset k}c_m(W).
\]

The two counting inequalities of Step 3 in the proof of \cref{thm:trace} are those of
\cite[Lemma~2.2, p.~11]{ZhuIP}, where they are also obtained by removing the first row; the eigenvalue bound
$\theta(W)\ge k(k-\shp W_0)/2$ of Step 2 is the lower bound of \cite[Lemma~2.1, p.~6]{ZhuRW}; and the summation of Step 4 is that of
the proof of \cite[Corollary~1.4, p.~12]{ZhuRW}.

\begin{theorem}\label{thm:trace}
For every $k\in\N$ and every real $u\ge0$,
\[
\tr\Ktr ku\le\exp\bigl(k^2e^{-uk/2}\bigr).
\]
That is, the trace estimate \eqref{eq:trace} holds.
\end{theorem}

\begin{proof}
If $k=0$, all rates \eqref{eq:transposition-rates} vanish, the generator is the zero matrix on the
one-point set $\Perm0$, and $\tr\Ktr0u=1=\exp(0)$. Let $k\ge1$ and $u\ge0$.

Step 1: the trace. Young's seminormal form gives a representation $\rho$ of $\Perm k$ by
invertible matrices indexed by $\Tab k$ in which, for every $p\in\nset k$, the Jucys--Murphy
element $\sum_{l<p}\rho(\sw lp)$ is the diagonal matrix with entries $c_p(V)$, $V\in\Tab k$.
Summing over $p$, $\sum_{a<b}\rho(\sw ab)$ is diagonal with entries $\sum_pc_p(V)$. For
$(U,V)\in\SSh k$ put $m_{UV}(\sigma)=\rho(\sigma)(U,V)$. Since
$(\Gen{\tau_k}h)(\sigma)=\sum_{a<b}(h(\sigma)-h(\sigma\sw ab))$ and
$\rho(\sigma\sw ab)=\rho(\sigma)\rho(\sw ab)$, we get $\Gen{\tau_k}m_{UV}=\theta(V)\,m_{UV}$. The
same diagonal action of the Jucys--Murphy elements from the left and from the right, together with
the fact that the contents determine a Yamanouchi word, shows that $\sum_\sigma m_{UV}(\sigma)m_{U'V'}(\sigma)=0$
for $(U,V)\ne(U',V')$. Each $m_{UV}$ is nonzero. Indeed $m_{VV}(1)=1$. Let a Yamanouchi word $W'$
arise from a Yamanouchi word $W$ by exchanging the different letters at positions $p$ and $p+1$,
where $p+1<k$. In the row $W'$, the matrix $\rho(\sw p{p+1})$ has
nonzero entries only in the columns $W'$ and $W$, and its entry in column $W$ is nonzero. So
$m_{W'V}(\sw p{p+1}\sigma)=\rho(\sw p{p+1})(W',W')\,m_{W'V}(\sigma)+\rho(\sw p{p+1})(W',W)\,m_{WV}(\sigma)$,
and $m_{W'V}=0$ would force $m_{WV}=0$. Yamanouchi words of equal shape are joined by such
exchanges, so $m_{UV}\ne0$ for every $(U,V)\in\SSh k$. As $\card{\SSh k}=k!$, the family
$(m_{UV})_{(U,V)\in\SSh k}$ is a basis of the functions on $\Perm k$, consisting of eigenvectors of
$\Ktr ku$ with eigenvalues $e^{-\theta(V)u}$ (\cref{lem:heat}(b)). Hence
\[
\tr\Ktr ku=\sum_{(U,V)\in\SSh k}e^{-\theta(V)u}.
\]

Step 2: the eigenvalues. Let $W\in\Tab k$ and $j=k-\shp W_0$. The number of pairs $a<b$ in
$\nset k$ is $k(k-1)/2$. Every letter of $W$ is less than $k$, so $\sum_{r<k}\shp W_r=k$, and the
Yamanouchi condition gives $\shp W_r\le\shp W_0$ for every $r$. The entries in row $r$ have the
columns $0,1,\dots,\shp W_r-1$, so
\[
2\sum_{m\in\nset k}\pre{W(m)}m=\sum_{r<k}\shp W_r(\shp W_r-1)\le k(\shp W_0-1).
\]
Every entry outside row $0$ carries a letter at least $1$, so $\sum_mW(m)\ge j$. Therefore
\[
2\theta(W)=k(k-1)-2\sum_m\pre{W(m)}m+2\sum_mW(m)\ge k(k-1)-k(\shp W_0-1)+2j=(k+2)j\ge kj.
\]

Step 3: the count. For a word $W$ let $\operatorname{supp}W=\{m\in\nset k:W(m)\ne0\}$, so that
$\card{\operatorname{supp}W}=k-\shp W_0$. If $\card{\operatorname{supp}W}=j$, let
$e\colon\nset j\to\operatorname{supp}W$ be the increasing enumeration and define the reduced word
$\bar W\colon\nset j\to\N$ by $\bar W(i)=W(e(i))-1$; this removes the first row. Since $e$ is
increasing and its image is the set of entries outside row $0$, the prefix count of a letter $s$
in $\bar W$ before $i$ is that of $s+1$ in $W$ before $e(i)$, and $\shp{\bar W}_s=\shp W_{s+1}$;
hence $\bar W$ is a Yamanouchi word. Its letters are less than $j$, since a letter $r$ at a
position $i$ of a Yamanouchi word needs the letters $0,\dots,r-1$ before $i$, so $r\le i<j$. Thus
$\bar W\in\Tab j$, and $W$ is determined by
$\operatorname{supp}W$ and $\bar W$. Let $(U,V)\in\SSh k$ with $k-\shp V_0=j$. Then both supports
have $j$ elements and $(\bar U,\bar V)\in\SSh j$, so
$(U,V)\mapsto((\operatorname{supp}U,\operatorname{supp}V),(\bar U,\bar V))$ is an injective map
into the product of two copies of the $j$-element subsets of $\nset k$ with $\SSh j$. Since
$\card{\SSh j}=j!$, the number of such pairs is at most $\binom kj^2j!$. Moreover $\binom kj\,j!$
counts the injective maps $\nset j\to\nset k$, so it is at most $k^j$, and
$\binom kj^2j!\le(k^2)^j/j!$.

Step 4: the sum. Put $x=e^{-uk/2}\in(0,1]$. By Step 2 and $u\ge0$,
$e^{-\theta(V)u}\le x^{k-\shp V_0}$. Grouping the pairs by $j=k-\shp V_0\in\{0,\dots,k\}$, using
Step 3 and the nonnegativity of the terms of the exponential series of $k^2x\ge0$,
\[
\tr\Ktr ku\le\sum_{j=0}^k\#\{(U,V)\in\SSh k:k-\shp V_0=j\}\,x^j
\le\sum_{j=0}^k\frac{(k^2x)^j}{j!}\le e^{k^2x}. \qedhere
\]
\end{proof}

\begin{theorem}\label{thm:time-split}
Let $n\ge2$, let $w$ be a matrix of edge rates on $\nset n$ with connected support, and let
$k\in\N$ with $1\le k\le n$. For all real $s,t\ge0$,
\[
\dI k(s+t)\le\dE k(s)+\frac12\sqrt{\exp\bigl(k^2e^{-\gap w\,t/\Ccmp}\bigr)-1}.
\]
\end{theorem}

\begin{proof}
Follow the proof of \cref{prop:cost}(a), with the times $s$ and $t$ in place of $s$ and
$\Cexc\,\gap w^{-1}\log(k/\varepsilon)$. The comparison of $\mu$ with $\mu'$ gives
$\tv\mu{\mu'}\le\dE k(s)$. By \cref{thm:trace} the estimate \eqref{eq:trace} holds, so
\cref{lem:density}(f),(g) and the monotonicity of the square root give
$\tv{\mu'\Ht Lt}{\Unif{\Inj kn}}\le\frac12\sqrt{\exp(k^2e^{-(2ta)k/2})-1}$ with
$a=\gap w/(\Ccmp k)$ and $(2ta)k/2=\gap w\,t/\Ccmp$. The contraction by $\Ht Lt$ and the triangle
inequality bound the row at every start $x_0$. The right side is nonnegative, so
\cref{lem:mixing}(b) gives the assertion.
\end{proof}

\begin{proof}[Proof of \cref{thm:exclusion}]
By \cref{thm:trace} the hypothesis \eqref{eq:trace} of \cref{prop:cost} holds, and
\cref{prop:cost}(b) is the upper bound. For the lower bound, \cref{prop:cost}(c) gives $s\ge0$ with
$\dE k(s)\le\varepsilon/2$, and \cref{prop:cost}(a) gives $\dI k(t)\le\varepsilon$ at
$t=s+\Cexc\,\gap w^{-1}\log(k/\varepsilon)$; here $t\ge0$, since $\gap w>0$ by \cref{lem:gap}(e)
and $k/\varepsilon\ge4$. Since $\dE k\le\dI k$ at every time (\cref{lem:projections}(c)) and the
interchange rates are symmetric and nonnegative (\cref{lem:symmetry}(a)), \cref{lem:mixing}(e)
gives $\TE k(\varepsilon)\le\TI k(\varepsilon)$.
\end{proof}

%% file: sections/walks.tex
This subsection compares the interchange process with $k$ independent walks. In \cref{thm:exclusion}
the logarithmic term is controlled by the single walk through the spectral gap
(\cref{lem:walk-times}), and the single walk at error $\varepsilon/k$ by $k$ independent walks at
error $\varepsilon$ (\cref{prop:many-walks}); for the exclusion term we assume a comparison (E) of
exclusion with the single walk (\cref{thm:walks}).

For a finite set $S$, a real matrix $L$ on $S$ and $t\in\R$, the pair distance is
$D_L(t)=\sup_{(a,b)\in S\times S}\tv{\Ht Lt(a,\cdot)}{\Ht Lt(b,\cdot)}$, and we write $D(t)$ when
$L$ is fixed.

\begin{lemma}\label{lem:walk-times}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $S$ be a finite set and $q$ a symmetric matrix on $S$ with nonnegative entries, and let
$L=\Gen q$. For every $t\in\R$, $\wcd L(t)\le D_L(t)\le2\wcd L(t)$; for all $s,t\ge0$,
$D_L(s+t)\le D_L(s)\,D_L(t)$; and for all $s,t\in\R$, $\wcd L(s+t)\le\wcd L(s)\,D_L(t)$ and
$\wcd L(2t)\le2\wcd L(t)^2$.
\item Let $n\in\N$ and let $w$ be a real matrix on $\nset n$. For every $t\in\R$ and every
$\varepsilon\in\R$, $\dW1(t)=\done(t)$ and $\TW1(\varepsilon)=\Tone(\varepsilon)$.
\item Let $n\in\N$ and let $w$ be a matrix of edge rates on $\nset n$ with connected support. For
every $k\in\N$ and every $\varepsilon>0$ there is $t\ge0$ with $\dW k(t)\le\varepsilon$. For all
$0<\delta\le\delta'$, $\done(\Tone(\delta))\le\delta$ and $\Tone(\delta')\le\Tone(\delta)$; and if
$\delta\le1/4$, then $\Tone(\delta/2)\le2\Tone(\delta)$.
\item If in (c) moreover $n\ge2$, then $e^{-\gap wt}/2\le\done(t)$ for every $t\in\R$, and
$\log(1/\delta)\le2\gap w\,\Tone(\delta)$ for every $0<\delta\le1/4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $P=\Ht Lt$ and $N=\card S$. The bound $D_L\le2\wcd L$ is the triangle inequality through
$\Unif S$. For the other, let $S\ne\emptyset$; since $q$ is symmetric, $P$ has column sums one
(\cref{lem:heat}), so $\Unif S=\frac1N\sum_bP(b,\cdot)$ and
$\tv{P(a,\cdot)}{\Unif S}\le\frac1N\sum_b\tv{P(a,\cdot)}{P(b,\cdot)}\le D_L(t)$. For the product,
let $s,t\ge0$, $P=\Ht Ls$, $K=\Ht Lt$, and fix $a,b$ with $m=\tv{P(a,\cdot)}{P(b,\cdot)}>0$ (for
$m=0$ the rows of $\Ht L{s+t}=PK$ at $a$ and $b$ agree). The entries of $P$ and $K$ are
nonnegative with row sums one (\cref{lem:heat}), so $P(a,\cdot)-P(b,\cdot)=m(\nu^+-\nu^-)$ for
probability distributions $\nu^\pm$, the normalised positive and negative parts. Then
$\nu^+K-\nu^-K=\sum_{z,z'}\nu^+(z)\nu^-(z')(K(z,\cdot)-K(z',\cdot))$, and
$\tv{P(a,\cdot)K}{P(b,\cdot)K}\le m\,D_L(t)\le D_L(s)D_L(t)$. The same decomposition applies to
any two real vectors with equal sums and needs only that the rows of $K$ are at mutual distance at
most $D_L(t)$; since the columns of $K=\Ht Lt$ sum to one, $\Unif SK=\Unif S$, and applied to
$P(a,\cdot)$ and $\Unif S$ with $P=\Ht Ls$, $s,t\in\R$, it gives
$\tv{\Ht L{s+t}(a,\cdot)}{\Unif S}\le\wcd L(s)\,D_L(t)$. With $s=t$ and $D_L(t)\le2\wcd L(t)$
this gives $\wcd L(2t)\le2\wcd L(t)^2$.

(b) The rates of one walk are $\qW1w(x,y)=w(x(0),y(0))$, so the bijection $x\mapsto x(0)$ carries
$\qW1w$ to $w$, and \cref{lem:symmetry} gives the equalities.

(c) By \cref{lem:gap}, every entry of $\Ht{\Gen w}t$ tends to $1/n$. By the product form of the
entries of $k$ independent walks (\cref{lem:gap}) and
$\abs{\prod_\nu a_\nu-\prod_\nu b_\nu}\le\sum_\nu\abs{a_\nu-b_\nu}$ for numbers in $[0,1]$, every
entry of $\Ht{\Gen{\qW kw}}t$ tends to $n^{-k}$, which gives the first claim. With $k=1$ and (b),
for every $\delta>0$ there is a $t_\delta\ge0$ with $\done(t_\delta)\le\delta$. Since $w$ is
symmetric and nonnegative, \cref{lem:mixing} gives $\done(\Tone(\delta))\le\delta$, and
$\Tone(\delta')\le\Tone(\delta)$ because every $t\ge0$ with $\done(t)\le\delta$ also has
$\done(t)\le\delta'$. Let $\delta\le1/4$ and $T=\Tone(\delta)$. By (a),
$\done(2T)\le2\done(T)^2\le2\delta^2\le\delta/2$, so $\Tone(\delta/2)\le2T$.

(d) By \cref{lem:gap} there is $\varphi\ne0$ with $\Gen w\varphi=\gap w\varphi$ and $\gap w>0$;
$\sum_b\varphi(b)=0$, since $\Gen w$ is symmetric and annihilates constants. Choose $a_0$ with
$\abs{\varphi(a_0)}$ maximal and put $H=\varphi/\varphi(a_0)$, so $\abs H\le1$. By the test-function
bound $\tv\mu\nu\ge\frac12\sum_s(\mu(s)-\nu(s))H(s)$ and $\Ht{\Gen w}t\varphi=e^{-\gap wt}\varphi$
(\cref{lem:heat}),
\[
\done(t)\ge\frac12\sum_b\Bigl(\Ht{\Gen w}t(a_0,b)-\frac1n\Bigr)H(b)
=\frac{(\Ht{\Gen w}t\varphi)(a_0)}{2\varphi(a_0)}=\frac{e^{-\gap wt}}2.
\]
For $0<\delta\le1/4$ and $T=\Tone(\delta)$, (c) gives $e^{-\gap wT}/2\le\delta$, so
$\log(1/\delta)\le\gap wT+\log2\le\gap wT+\frac12\log(1/\delta)$, as $1/\delta\ge4$.
\end{proof}

\begin{proposition}\label{prop:many-walks}
Let $n\ge2$, let $w$ be a matrix of edge rates on $\nset n$, let $k\ge1$ be an integer and let
$0<\varepsilon\le1/4$.
\begin{enumerate}[label=(\alph*)]
\item If $T\ge0$ and $\dW k(T)\le\varepsilon$, then for every $a\in\nset n$ the row
$\mu=\Ht{\Gen w}T(a,\cdot)$ satisfies $\tv\mu{\Unif{\nset n}}\le\varepsilon$ and
$\tv\mu{\Unif{\nset n}}^2\le8\varepsilon/(3k)$.
\item If $w$ has connected support, then $\TW1(\varepsilon/k)\le5\,\TW k(\varepsilon)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Write $\pi=\Unif{\nset n}$. By the product form of \cref{lem:gap}, the row of
$\Ht{\Gen{\qW kw}}T$ at the constant start $(a,\dots,a)$ is $\mu^{\otimes k}$, and the uniform
distribution on $\Fun kn$ is $\pi^{\otimes k}$, so $\tv{\mu^{\otimes k}}{\pi^{\otimes k}}\le\varepsilon$.
Passing to the first coordinate does not increase the distance, which gives
$\tv\mu\pi\le\varepsilon$. For probability distributions $p,p'$ on a finite set let
$\aff p{p'}=\sum_s\sqrt{p(s)p'(s)}$; then $\aff p{p'}\le1$, $1-\aff p{p'}\le\tv p{p'}$ (from
$\min(p,p')\le\sqrt{pp'}$) and $\tv p{p'}^2\le1-\aff p{p'}^2$ (by the Cauchy--Schwarz inequality
for $\abs{p-p'}=\abs{\sqrt p-\sqrt{p'}}(\sqrt p+\sqrt{p'})$), and the affinity of product laws is
the product of the affinities. With $A=\aff\mu\pi$ this gives $1-A^k\le\varepsilon$. Put
$x=k(1-A)\ge0$; from $A^k\le e^{-x}$ and $e^x\ge1+x$ we get $(1-\varepsilon)(1+x)\le1$, so
$x\le\varepsilon/(1-\varepsilon)\le4\varepsilon/3$, and
$\tv\mu\pi^2\le(1-A)(1+A)\le2(1-A)\le8\varepsilon/(3k)$.

(b) Put $T=\TW k(\varepsilon)\ge0$. By \cref{lem:walk-times}(c), \cref{lem:symmetry}(a) and
\cref{lem:mixing}, $\dW k(T)\le\varepsilon$. By (a), $m_1=\done(T)$ satisfies $m_1\le\varepsilon$
and $m_1^2\le8\varepsilon/(3k)$, and by \cref{lem:walk-times}(a), $D(T)\le2m_1$, so
$D(4T)\le D(2T)^2\le(4m_1^2)^2$. Hence, by (a) of \cref{lem:walk-times},
\[
\done(5T)\le m_1D(4T)\le16m_1^2m_1^3\le16\cdot\frac{8\varepsilon}{3k}\cdot\varepsilon^3
\le\frac23\cdot\frac\varepsilon k\le\frac\varepsilon k,
\]
since $\varepsilon^3\le1/64$, so $\Tone(\varepsilon/k)\le5T$, and $\TW1=\Tone$ by
\cref{lem:walk-times}(b).
\end{proof}

Zhu \cite[Lemma~2.3, p.~6]{ZhuEX} proves $\done(mT)\le\delta(2\delta)^{m-1}$ for every integer
$m\ge1$ and $\gap w\,T\ge\log(1/(2\delta))$ at $T=\Tone(\delta)$, $0<\delta<1/2$, and
\cite[Proposition~2.4, (2.14), p.~6]{ZhuEX} $\TW k(\varepsilon)\le\Tone(\varepsilon/k)\le
4\,\TW k(\varepsilon)$ for $0<\varepsilon\le1/4$; Hermon and Pymar
\cite[(18), p.~9]{HPprofile} state $\frac12\Tone(4\varepsilon/k)\le\TW k(\varepsilon)\le
\Tone(\varepsilon/k)$ for $0<\varepsilon<1/4$.

\begin{theorem}\label{thm:walks}
Suppose that for every $n\ge2$, every matrix $w$ of edge rates on $\nset n$ with connected
support, every integer $k$ with $1\le k<n$ and every real $\eta$ with $0<\eta<1$,
\[
\TE k(\eta)\le34\,\TW1\bigl(\eta/\min(k,n-k)\bigr).\tag{E}
\]
Then for every $n\ge2$, every matrix $w$ of edge rates on $\nset n$ with connected support, every
integer $k$ with $1\le k\le n$ and every real $\varepsilon$ with $0<\varepsilon\le1/4$,
\[
\TI k(\varepsilon)\le106648\,\TW1(\varepsilon/k)\qquad\text{and}\qquad
\TI k(\varepsilon)\le533240\,\TW k(\varepsilon).
\]
\end{theorem}

\begin{proof}
Fix $n,w,k,\varepsilon$ as in the conclusion and put $\delta=\varepsilon/k\in(0,1/4]$; $\gap w>0$ by
\cref{lem:gap}(e). By \cref{thm:exclusion} and \cref{lem:walk-times}(d) at $\delta$,
\[
\TI k(\varepsilon)\le\TE k(\varepsilon/2)+\frac{\Cexc}{\gap w}\log(1/\delta)
\le\TE k(\varepsilon/2)+2\cdot\Cexc\,\Tone(\delta),
\]
and $2\cdot\Cexc\le106580$. If $k=n$, then $\TE n(\varepsilon/2)=0\le68\,\Tone(\delta)$ by
\cref{lem:projections}(d) and \cref{lem:mixing}(c).
If $k<n$, (E) with $\eta=\varepsilon/2$ and $r=\min(k,n-k)\in[1,k]$, together with
\cref{lem:walk-times}(b),(c) and $\varepsilon/(2r)\ge\delta/2$, gives
$\TE k(\varepsilon/2)\le34\,\Tone(\delta/2)\le68\,\Tone(\delta)$. Adding, and using
\cref{lem:walk-times}(b), $\TI k(\varepsilon)\le106648\,\TW1(\varepsilon/k)$; then
\cref{prop:many-walks}(b) and $5\cdot106648=533240$ give the second bound.
\end{proof}

Zhu \cite[Theorem~1.1, (1.1), p.~1]{ZhuEX} states, for symmetric nonnegative edge rates on
$n\ge2$ vertices whose positive edges form a connected graph and for $1\le k<n$, the inequality
(E) with the same constant $34$, the same $r=\min(k,n-k)$ and the same range $0<\eta<1$.

\begin{remark}\label{rem:local}
The same argument applies to given rates. Let $n\ge2$, let $w$ be a matrix of edge rates on
$\nset n$ with connected support, let $k\in\N$ with $1\le k\le n$, let $0<\varepsilon\le1/4$ and let
$B\ge0$. If $k=n$ or $\TE k(\varepsilon/2)\le B\,\TW1(\varepsilon/(2k))$, then
\[
\TI k(\varepsilon)\le(106580+2B)\,\TW1(\varepsilon/k)\le5\,(106580+2B)\,\TW k(\varepsilon):
\]
in the proof of \cref{thm:walks}, the hypothesis and \cref{lem:walk-times}(b),(c) give
$\TE k(\varepsilon/2)\le B\,\Tone(\delta/2)\le2B\,\Tone(\delta)$ (for $k=n$ the left side is $0$) in
place of the use of (E), and \cref{prop:many-walks}(b) is multiplied by $106580+2B\ge0$.
\end{remark}

The last lemma identifies interchange with two labels on two vertices, and exclusion with one
vacancy, with the single walk.

\begin{lemma}\label{lem:boundary}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every matrix $w$ of edge rates on $\nset2$ and every $\varepsilon\in\R$,
$\TI2(\varepsilon)=\TW1(\varepsilon)$.
\item For every $n\ge1$, every matrix $w$ of edge rates on $\nset n$ and every
$\varepsilon\in\R$, $\TE{n-1}(\varepsilon)=\TW1(\varepsilon)$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first label $x\mapsto x(0)$ on $\Inj22$ and the vacancy, the element of $\nset n\setminus A$, on
$\Sub{n-1}n$ are bijections onto the states of one walk that carry the generators to $\Gen{\qW1w}$,
and \cref{lem:projections}(a), applied to each bijection and to its inverse, with fibres of one
element, gives equal distances at every time, hence equal mixing times.
\end{proof}

%% file: sections/chains.tex

The distances on the four-cycle and on the prism are computed from rows of heat kernels written in
eigenfunctions.

\begin{lemma}[Spectral expansion and product formula]\label{lem:expansion}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $S$ be a finite set, let $q\colon S\times S\to\R$ be symmetric and nonnegative, let $\varphi_j\colon S\to\R$ and
$\lambda_j\in\R$ satisfy $\Gen q\varphi_j=\lambda_j\varphi_j$ for $j$ in a finite set $J$, and let
$N\ne0$ and $x\in S$ with $\sum_j\varphi_j=N\ind{\cdot=x}$. Then
$\Ht{\Gen q}t(x,y)=\frac1N\sum_{j\in J}e^{-\lambda_jt}\varphi_j(y)$ for all $t\in\R$ and $y\in S$.
\item Let $w$ be a real matrix on $\nset n$, $k\in\N$, and let $\varphi_\nu\colon\nset n\to\R$ and
$\lambda_\nu\in\R$ satisfy $\Gen w\varphi_\nu=\lambda_\nu\varphi_\nu$ for $\nu\in\nset k$. Then
$\Gen{\qW kw}$ maps $y\mapsto\prod_\nu\varphi_\nu(y(\nu))$ to $\sum_\nu\lambda_\nu$ times itself.
\item Let $w$ be a real matrix on $\nset n$, $k\in\N$, $J$ a finite set, and let
$\varphi_{\nu,j}\colon\nset n\to\R$ and $\lambda_j\in\R$ satisfy
$\Gen w\varphi_{\nu,j}=\lambda_j\varphi_{\nu,j}$ for all $\nu\in\nset k$ and $j\in J$. Then for
every $t\in\R$ the heat kernel $\Ht{\Gen{\qW kw}}t$ maps
$y\mapsto\prod_\nu\sum_j\varphi_{\nu,j}(y(\nu))$ to
$y\mapsto\prod_\nu\sum_je^{-\lambda_jt}\varphi_{\nu,j}(y(\nu))$.
\item Let $w$ be a symmetric nonnegative real matrix on $\nset n$, $k\in\N$, $J$ a finite set,
$\lambda_j\in\R$ for $j\in J$ and $N\ne0$, and let the functions $\varphi_{a,j}\colon\nset n\to\R$,
$a\in\nset n$, $j\in J$, satisfy $\Gen w\varphi_{a,j}=\lambda_j\varphi_{a,j}$
and $\sum_j\varphi_{a,j}(b)=N\ind{b=a}$ for all $a,b$. Then
$\Ht{\Gen{\qW kw}}t(x,y)=\prod_{\nu\in\nset k}\bigl(\frac1N\sum_{j\in J}e^{-\lambda_jt}\varphi_{x(\nu),j}(y(\nu))\bigr)$
for $t\in\R$ and $x,y\in\Fun kn$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply $\Ht{\Gen q}t$ to $\sum_j\varphi_j=N\ind{\cdot=x}$ (\cref{lem:heat}(b)) and use the
symmetry of the kernel (\cref{lem:heat}(d)). (b) Put $f(y)=\prod_\mu\varphi_\mu(y(\mu))$. Then
$f(x)-f(x[\nu\mapsto z])=(\varphi_\nu(x(\nu))-\varphi_\nu(z))\prod_{\mu\ne\nu}\varphi_\mu(x(\mu))$,
and the claim follows from \cref{lem:symmetry}(a). (c) Expand the product of sums into products and
apply (b) and \cref{lem:heat}(b). (d) Apply (c) with $\varphi_{\nu,j}=\varphi_{x(\nu),j}$ to
$\prod_\nu\sum_j\varphi_{x(\nu),j}(y(\nu))=N^k\ind{y=x}$, and use the symmetry of the walk rates
(\cref{lem:symmetry}(a)) and of the kernel (\cref{lem:heat}(d)).
\end{proof}

The identities of \cref{lem:expansion} hold at every real time, and they reduce the distances below to finite sums of
exponentials. For a general chain the coefficient of the slowest exponential is given by a
projection of the initial density.

\begin{proposition}\label{prop:projection}
Let $S$ be a nonempty finite set and $q\colon S\times S\to\R$ symmetric and nonnegative, and
assume that every $f\colon S\to\R$ with $\Gen qf=0$ is constant. Let $(v_j)_{j\in S}$ be the basis of
$\R^S$, orthonormal for $\ip\cdot\cdot$, with $\Gen qv_j=\lambda_jv_j$, that the spectral theorem of
Mathlib gives for the symmetric matrix $\Gen q$ (\texttt{Matrix.IsHermitian.eigenvectorBasis}), and
let $\kappa>0$ be such that
$\lambda_j=0$ or $\lambda_j\ge\kappa$ for every $j$, and put
$\Pi f=\sum_{j:\lambda_j=\kappa}\ip f{v_j}v_j$ and $g_x=\card S\,\ind{\cdot=x}-1$ for $x\in S$. Then,
as $t\to\infty$, for every $x\in S$
\[
e^{\kappa t}\,\tv{\Ht{\Gen q}t(x,\cdot)}{\Unif S}\to\frac1{2\card S}\sum_{y\in S}\abs{(\Pi g_x)(y)},
\]
and $e^{\kappa t}\wcd{\Gen q}(t)$ tends to the maximum over $x\in S$ of these limits.
\end{proposition}

\begin{proof}
By \cref{lem:expansion}(a) with the functions $\varphi_j=\card S\,v_j(x)v_j$, the terms
with $\lambda_j=0$ give the uniform law, those with $\lambda_j=\kappa$ give
$e^{-\kappa t}\card S^{-1}\Pi g_x$ and the others are $o(e^{-\kappa t})$; the total variation is a
finite sum of absolute values, and the worst case is a maximum over the finitely many rows.
\end{proof}

On both graphs the two distances decay at the rate $2$, the spectral gap of the single walk, and
the comparison is decided by the coefficients of $e^{-2t}$.

\begin{corollary}\label{cor:spectral-gap}
$\gap{\unit{\Cyc}}=2$ and $\gap{\unit{\Prism}}=2$.
\end{corollary}

\begin{proof}
The functions $(1,0,-1,0)$ on $\Cyc$ and $(-1)^v$ on $\Prism$ are eigenfunctions with eigenvalue
$2$. If $\Gen wg=\mu g$ with $\mu>0$ and $g\ne0$, then $\sum_ag(a)=0$, and on $\Cyc$
$(\mu-2)\nrm g_2^2=\frac12(g(0)-g(1)+g(2)-g(3))^2\ge0$, while on $\Prism$ $(\mu-2)\nrm g_2^2$ is
$\frac12\sum_c(g(2c)+g(2c+1))^2$ plus $\frac16\sum_c(2h_c-h_{c+1}-h_{c+2})^2$ with
$h_c=g(2c)-g(2c+1)$ and $c$ modulo $3$; hence $\mu\ge2$.
\end{proof}

\begin{theorem}\label{thm:tails}
As $t\to\infty$ the following limits hold.
\begin{enumerate}[label=(\alph*)]
\item For $w=\unit{\Cyc}$: $e^{2t}\dI4(t)\to7/6$, $e^{2t}\dW4(t)\to35/32$, $e^{2t}\dI3(t)\to7/6$,
$e^{2t}\dW3(t)\to15/16$, $\dI4(t)/\dW4(t)\to16/15$ and $\dI3(t)/\dW3(t)\to56/45$.
\item For $w=\unit{\Prism}$ and $k\in\{5,6\}$: $e^{2t}\dI k(t)\to1$, $e^{2t}\dW k(t)\to15/16$ and
$\dI k(t)/\dW k(t)\to16/15$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) By \cref{thm:cycle}(a)(1),(4), for $t\ge(\log3)/2$ the products $e^{2t}\dI4(t)$, $e^{2t}\dW4(t)$
and $e^{2t}\dW3(t)$ are $\Pc(u)/u$, $\Qc4(u)/u$ and $\Qc3(u)/u$, polynomials in $u=e^{-2t}\to0$ with
constant terms $7/6$, $280/256=35/32$ and $60/64=15/16$, and $\dI3=\dI4$ there. The ratios are
quotients of these limits, $(7/6)/(35/32)=16/15$ and $(7/6)/(15/16)=56/45$, since the factors
$e^{2t}$ cancel. (b) Multiply \cref{thm:prism}(3) by $e^{2t}$: for $t\ge0$,
$1-\frac12e^{-(5-\sqrt{13})t}\le e^{2t}\dI6(t)\le1+14e^{-t/2}$ and
$\abs{e^{2t}\dW6(t)-15/16}\le108e^{-t}$, and $5-\sqrt{13}>0$. For five labels use
\cref{thm:prism}(4). The ratio is $1/(15/16)=16/15$.
\end{proof}

%% file: sections/cycle.tex

This section proves \cref{thm:cycle}. On the four-cycle with unit rates both distances are computed
exactly from finitely many eigenfunctions (\cref{prop:cycle}), which gives the first assertion of
\cref{thm:cycle} and its consequences for common starts and for the error $1/4$. On connected
simple graphs of order two and three the comparison goes the other way at every time $t\ge0$
(\cref{lem:minimal}).

\subsection{The four-cycle}\label{sec:cycle-four}

In this subsection $w=\unit{\Cyc}$ for the four-cycle $\Cyc$ of \cref{sec:intro-examples}, whose
edges are $\{0,1\}$, $\{1,2\}$, $\{2,3\}$, $\{0,3\}$, and $u=e^{-2t}$ for $t\in\R$. An injection
$x\in\Inj44$ is written as the string $x(0)x(1)x(2)x(3)$, and $\mathrm{id}=0123$. Let
$c=(c_1,c_2,c_3,c_4)\colon\Inj44\to\Z^4$ be given by the table
\[
\begin{array}{llr}
\toprule
\text{injections }x & c(x) & \text{number}\\
\midrule
0123 & (8,6,8,1) & 1\\
1023,\ 0213,\ 0132,\ 3120 & (4,0,-4,-1) & 4\\
1032,\ 3210 & (2,-6,2,1) & 2\\
2301 & (-4,6,-4,1) & 1\\
1203,\ 2013,\ 1320,\ 3021,\ 2130,\ 3102,\ 0231,\ 0312 & (-1,0,-1,1) & 8\\
0321,\ 1230,\ 1302,\ 2031,\ 2103,\ 2310,\ 3012,\ 3201 & (-2,0,2,-1) & 8\\
\bottomrule
\end{array}
\]
and let $\alpha,\beta\colon\nset4\to\N$ be $(\alpha(i))_i=(2,1,0,1)$ and $(\beta(i))_i=(0,1,2,1)$, with
$\alpha(y)=\sum_\nu\alpha(y(\nu))$ and $\beta(y)=\sum_\nu\beta(y(\nu))$ for $y\in\Fun k4$.

\begin{proposition}\label{prop:cycle}
Let $w=\unit{\Cyc}$ and $u=e^{-2t}$.
\begin{enumerate}[label=(\alph*)]
\item For every $t\in\R$ and $k\in\N$,
\[
\dI4(t)=\frac1{48}\sum_{y\in\Inj44}\Bigl|\sum_{j=1}^4c_j(y)\,u^j\Bigr|,\qquad
\dW k(t)=\frac1{2\cdot4^k}\sum_{y\in\Fun k4}\bigl|(1+u)^{\alpha(y)}(1-u)^{\beta(y)}-1\bigr|.
\]
\item For every $t\ge(\log3)/2$, $\dI4(t)=\Pc(u)$ and $\dW4(t)=\Qc4(u)$.
\item For every $t\ge(\log10)/2$, $\dW4(t)<\dI4(t)$.
\item For every $\varepsilon$ with $0<\varepsilon<27359/240000$, $\TW4(\varepsilon)<\TI4(\varepsilon)$.
\item For every $t\ge(\log3)/2$, $\dI3(t)=\dI4(t)$, $\dW3(t)=\Qc3(u)$ and $\dW3(t)<\dI3(t)$.
\item For every $\varepsilon$ with $0<\varepsilon<689/1944$, $\TW3(\varepsilon)<\TI3(\varepsilon)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Step 1: the interchange row.} By \cref{lem:symmetry}(a),
$(\Gen{\qI4w}f)(x)=\sum_{\{a,b\}}(f(x)-f(\sw ab\circ x))$, the sum running over the four edges of
$\Cyc$. A finite check on the table shows that at each of the $24$ injections $x$ the four
neighbours $\sw ab\circ x$ satisfy $\sum_{\{a,b\}}c(\sw ab\circ x)=(2c_1(x),0,-2c_3(x),-4c_4(x))$,
that is, $\Gen{\qI4w}c_j=2j\,c_j$ for $j=1,\dots,4$, and that $1+\sum_jc_j(x)=24\ind{x=\mathrm{id}}$.
The rates are symmetric and nonnegative (\cref{lem:symmetry}(a)) and $\Gen{\qI4w}\mathbf 1=0$
(\cref{lem:heat}(c)), so \cref{lem:expansion}(a) with the
eigenfunctions $\mathbf 1,c_1,\dots,c_4$, the eigenvalues $0,2,4,6,8$ and $N=24$ gives
$\Ht{\Gen{\qI4w}}t(\mathrm{id},y)=\frac1{24}\bigl(1+\sum_jc_j(y)u^j\bigr)$. By \cref{lem:symmetry}(c)
the distance is that of this row, which is the first formula of (a).

\emph{Step 2: the walk row.} The functions $\varphi_0=(1,1,1,1)$, $\varphi_1=(2,0,-2,0)$ and
$\varphi_2=(1,-1,1,-1)$ satisfy $\sum_{r\sim i}(\varphi_j(i)-\varphi_j(r))=2j\varphi_j(i)$, the
neighbours of $i$ being $i\pm1$ modulo $4$, so $\Gen w\varphi_j=2j\varphi_j$ by \cref{lem:heat}(c);
and $\varphi_0+\varphi_1+\varphi_2=4\ind{\cdot=0}$. Since $\varphi_0+u\varphi_1+u^2\varphi_2$ takes
the values $(1+u)^2$, $1-u^2$, $(1-u)^2$, $1-u^2$ at $i=0,1,2,3$, \cref{lem:expansion}(c) with
$\varphi_{\nu,j}=\varphi_j$, applied to
$\prod_\nu(\varphi_0+\varphi_1+\varphi_2)(y(\nu))=4^k\ind{y=0}$, together with the symmetry of the
kernel (\cref{lem:heat}(d), \cref{lem:symmetry}(a)), gives
$\Ht{\Gen{\qW kw}}t(0,y)=4^{-k}(1+u)^{\alpha(y)}(1-u)^{\beta(y)}$. Translation modulo $4$ preserves the
adjacency of $\Cyc$, so by \cref{lem:symmetry}(f) the distance is that of the row at $0$, which is the
second formula of (a), as $\card{\Fun k4}=4^k$.

\emph{Step 3: signs for $0<u\le1/3$.} Write $D(c)=\sum_jc_ju^j$. Since $6u\le2$ and $u^3\le u^2$,
\[
D(8,6,8,1),\ \ D(4,0,-4,-1)=u(4-4u^2-u^3),\ \ D(2,-6,2,1)=u\bigl((2-6u)+2u^2+u^3\bigr)
\]
are positive and
\[
D(-4,6,-4,1)=-u\bigl((4-6u)+u^2(4-u)\bigr),\ \ D(-1,0,-1,1)=-u\bigl(1+u^2(1-u)\bigr),\ \
D(-2,0,2,-1)=-u(2-2u^2+u^3)
\]
are negative. Summing the six polynomials with these signs and the multiplicities of the table gives
$\sum_y\abs{D(c(y))}=56u-12u^2-8u^3-2u^4=48\Pc(u)$. For the walks, $\alpha+\beta=2$ on $\nset4$ and
$\prod_\nu\sum_iz^{\alpha(i)}=(1+z)^{2k}$, so $(\alpha(y),\beta(y))=(j,2k-j)$ for exactly $\binom{2k}j$
maps $y$. Put $\pi(j,l)=(1+u)^j(1-u)^l$. If $j\le l$, then $\pi(j,l)=(1-u^2)^j(1-u)^{l-j}\le1$;
moreover $\pi(j+1,l)-\pi(j,l+1)=2u\,\pi(j,l)\ge0$, and
\[
\pi(5,3)-1=u\bigl((2-2u-6u^2)+u^4(6+2u-2u^2-u^3)\bigr)>0,\qquad
\pi(4,2)-1=u\bigl((2-u-4u^2-u^3)+u^4(2+u)\bigr)>0.
\]
Hence, for $k\in\{3,4\}$, $\pi(j,2k-j)\le1$ for $j\le k$ and $\pi(j,2k-j)>1$ for $j>k$, and
\[
\sum_{y\in\Fun k4}\abs{\pi(\alpha(y),\beta(y))-1}=2\sum_{j=k+1}^{2k}\binom{2k}j\bigl(\pi(j,2k-j)-1\bigr),
\]
by the binomial identity $\sum_j\binom{2k}j\pi(j,2k-j)=2^{2k}=\sum_j\binom{2k}j$. Expanding and
dividing by $2\cdot4^k$ gives $\Qc4(u)$ for $k=4$ and $\Qc3(u)$ for $k=3$. If $t\ge(\log3)/2$, then
$0<u\le1/3$, which proves (b) and the formula for $\dW3$ in (e).

\emph{Step 4: three inequalities.} (i) $768(\Pc(u)-\Qc4(u))=u\,b(u)$ with
$b(u)=56-612u+712u^2+598u^3-504u^4-420u^5+120u^6+105u^7$, and for $0<u\le1/10$
\[
b(u)=712\bigl(\tfrac1{10}-u\bigr)\bigl(\tfrac34-u\bigr)+\tfrac{13}5-\tfrac{34}5u+598u^3-504u^4-420u^5+120u^6+105u^7
\ge\tfrac{48}{25}-\tfrac{273}{5000}>0,
\]
by $u^4\le10^{-4}$ and $u^5\le10^{-5}$; so $\Qc4(u)<\Pc(u)$. (ii) $\Pc(u)-\Qc3(u)=u\,b_3(u)$ with
$b_3(u)=\frac{11}{48}-\frac{23}{32}u+\frac{11}{24}u^2+\frac{41}{96}u^3-\frac3{16}u^4-\frac5{32}u^5$, and
for $0<u\le1/3$
\[
b_3(u)=\tfrac{11}{24}\bigl(\tfrac13-u\bigr)\bigl(\tfrac{163}{132}-u\bigr)+\tfrac{35}{864}+\tfrac{41}{96}u^3-\tfrac3{16}u^4-\tfrac5{32}u^5
\ge\tfrac{35}{864}-\tfrac{23}{7776}>0,
\]
by $u^4\le3^{-4}$ and $u^5\le3^{-5}$; so $\Qc3(u)<\Pc(u)$. (iii) $\Pc(u)\le\frac76u$ for $u\ge0$.

\emph{Step 5: the clauses.} For $c>0$ and $t\ge(\log c)/2$ we have $e^{-2t}\le1/c$, with equality at
$t=(\log c)/2$. Since $(\log3)/2\le(\log10)/2$, (b) and (i) give (c), and (b) gives
$\dI4((\log10)/2)=\Pc(1/10)=27359/240000$ and $\dI4((\log3)/2)=\Pc(1/3)=689/1944$. Admissible
times exist at every error $\varepsilon>0$: for $v=\min(1/3,6\varepsilon/7)$ and
$t_\varepsilon=-(\log v)/2\ge(\log3)/2\ge0$, (b) and (iii) give
$\dI4(t_\varepsilon)=\Pc(v)\le\frac76v\le\varepsilon$. Now (d) follows from \cref{lem:mixing}(f)
with $q=\qI4w$ (symmetric and nonnegative by \cref{lem:symmetry}(a)), $r=\qW4w$ and
$T_0=(\log10)/2$. In (e), $\dI3=\dI4$ at every time by \cref{lem:symmetry}(d) with $m=3$, the formula
for $\dW3$ is Step 3, and the inequality follows from (b) and (ii). Finally (f) follows from
\cref{lem:mixing}(f) with $q=\qI3w$, $r=\qW3w$ and $T_0=(\log3)/2$: by (e), $\dW3<\dI3$ for
$t\ge T_0$, $\dI3(T_0)=\dI4(T_0)=689/1944>\varepsilon$, and $\dI3(t_\varepsilon)=\dI4(t_\varepsilon)\le\varepsilon$.
\end{proof}

The same computation holds on a longer range of times and includes the error endpoints of
\cref{thm:cycle}(a)(3),(5).

\begin{corollary}\label{cor:cycle-ranges}
Let $w=\unit{\Cyc}$ and $u=e^{-2t}$.
\begin{enumerate}[label=(\alph*)]
\item For every $t\in\R$ with $u\le79/200$, $\dI4(t)=\Pc(u)$, $\dW4(t)=\Qc4(u)$ and $\dW3(t)=\Qc3(u)$.
\item For every $t\in\R$ with $u\le21/200$, $\dW4(t)<\dI4(t)$.
\item For every $\varepsilon$ with $0<\varepsilon\le239/2000$, $\TW4(\varepsilon)<\TI4(\varepsilon)$;
in particular this holds for $0<\varepsilon\le27359/240000$.
\item For every $\varepsilon$ with $0<\varepsilon\le41/100$, $\TW3(\varepsilon)<\TI3(\varepsilon)$; in
particular this holds for $0<\varepsilon\le689/1944$.
\end{enumerate}
\end{corollary}

\begin{proof}
For $0<u\le79/200$ the factorisations of Step 3 of the proof of \cref{prop:cycle} keep their
signs, since $2-6u+2u^2+u^3$, $2-2u-6u^2$ and $2-u-4u^2-u^3$ are positive there; with
\cref{prop:cycle}(a) this gives (a). For $0<u\le21/200$ a polynomial minorisation gives $b(u)>0$,
and for $0<u\le79/200$ one gives $b_3(u)>0$, with $b$, $b_3$ as in Step 4; this gives (b) and
$\dW3(t)<\dI3(t)$ for $u\le79/200$. Since $\Pc(21/200)=1530185573/12800000000>239/2000$ and
$\Pc(79/200)=15764778719/38400000000>41/100$, \cref{lem:mixing}(f) gives (c) and (d) as in Step
5, and $27359/240000<239/2000$, $689/1944<41/100$.
\end{proof}

The reversal extends to every common injective start and to the clocks $1/d$ of
\cite{HPprofile}.

\begin{corollary}\label{cor:common-start}
Every vertex of $\Cyc$ has degree $2$. Let $w=\unit{\Cyc}$. For every $x\in\Inj44$ and every
$t\ge(\log10)/2$, $\dW4(t,x)<\dI4(t,x)$, and for every $x\in\Inj34$ and every $t\ge(\log3)/2$,
$\dW3(t,x)<\dI3(t,x)$. For the rates $\frac12w$ the same two strict inequalities hold for every
$t\ge\log10$ and every $t\ge\log3$, respectively.
\end{corollary}

\begin{proof}
By \cref{lem:symmetry}(c), $\dI4(t,x)=\dI4(t)$ for every $x\in\Inj44$. Restriction to the labels
$\nset3$ is a bijection from $\Inj44$ onto $\Inj34$ that carries $\qI4w$ to $\qI3w$ (proof of
\cref{lem:symmetry}(d)), so by \cref{lem:symmetry}(b),(d) also $\dI3(t,x)=\dI4(t)=\dI3(t)$ for every
$x\in\Inj34$. Since $\dW k(t,x)\le\dW k(t)$ (\cref{lem:mixing}(b)), the strict inequalities for $w$
follow from \cref{prop:cycle}(c),(e). For $c\in\R$ the definitions give $\qI k{cw}=c\,\qI kw$ and
$\qW k{cw}=c\,\qW kw$, hence $\Ht{\Gen{\qI k{cw}}}t=\Ht{\Gen{\qI kw}}{ct}$ and likewise for the walks,
so the row distances for $\frac12w$ at time $t$ are those for $w$ at time $t/2$. The degrees are
read off the edges.
\end{proof}

Thus the relation (15) of \cite{HPprofile}, for the clocks $1/d$ used there, fails for three labels
on the four-cycle at every injective start and every $t\ge\log3$, and for five labels on the prism
at every injective start and every $t\ge21/2$ (\cref{cor:common-start-prism}); in both cases fewer
labels than vertices are used, as in the setting of \cite[p.~4]{HPprofile}.

At the usual error $1/4$ the four-cycle separates the two cases of \cref{thm:cycle}(a): the
comparison with three labels is reversed, and the comparison with all four labels goes the way
Oliveira asks.

\begin{corollary}\label{cor:quarter}
Let $w=\unit{\Cyc}$ and $t_0=\log(9/2)/2$. Then $\dI4(t_0)=4822/19683$,
$\dW4(t_0)=11040409/43046721$, and
\[
\TW3(1/4)<\TI3(1/4)=\TI4(1/4)<\TW4(1/4).
\]
\end{corollary}

\begin{proof}
At $t_0\ge(\log3)/2$ we have $u=2/9$, and \cref{prop:cycle}(b) gives
$\dI4(t_0)=\Pc(2/9)=4822/19683<1/4$ and $\dW4(t_0)=\Qc4(2/9)=11040409/43046721>1/4$. The first
inequality of the display is \cref{prop:cycle}(f) at $1/4<689/1944$, and the equality is
\cref{lem:symmetry}(d). By \cref{lem:mixing}(c), $\TI4(1/4)\le t_0$. At $t=(\log10)/2$,
\cref{prop:cycle}(b) gives $\dW4(t)=\Qc4(1/10)\le1/4$, so $\dW4(\TW4(1/4))\le1/4$ by
\cref{lem:mixing}(d), whose hypotheses hold by \cref{lem:symmetry}(a). If $\TW4(1/4)\le t_0$, the
monotonicity in \cref{lem:mixing}(d) would give $\dW4(t_0)\le1/4$. Hence $t_0<\TW4(1/4)$.
\end{proof}

With two labels the comparison at the error $1/4$ is reversed as well.

\begin{corollary}\label{cor:quarter-two}
Let $w=\unit{\Cyc}$, $t_0=\log(7/2)/2$ and let $x\in\Inj24$ be given by $x(0)=0$, $x(1)=1$. Then
$\dI2(t_0,x)=286/1029$, $\dW2(t_0)=571/2401$, and $\TW2(1/4)\le t_0<\TI2(1/4)$.
\end{corollary}

\begin{proof}
At $t_0$ we have $u=2/7$. Restriction to the labels $\nset2$ intertwines $\Gen{\qI4w}$ with
$\Gen{\qI2w}$ and maps $\mathrm{id}$ to $x$, so by \cref{lem:projections}(a) the entry of the row of
$\qI2w$ at $x$ at $y\in\Inj24$ is the sum of $\frac1{24}\bigl(1+\sum_jc_j(z)u^j\bigr)$ over the two
$z\in\Inj44$ that extend $y$ (Step 1 of the proof of \cref{prop:cycle}); summing over the twelve $y$
in rational arithmetic gives $286/1029$. The value $\dW2(t_0)=571/2401\le1/4$ is
\cref{prop:cycle}(a) with $k=2$, and \cref{lem:mixing}(c) gives $\TW2(1/4)\le t_0$. By
\cref{lem:projections}(c) and \cref{thm:cycle}(a)(1), $\dI2((\log10)/2)\le\dI4((\log10)/2)\le1/4$.
If $\TI2(1/4)\le t_0$, then \cref{lem:mixing}(d) would give
$\dI2(t_0,x)\le\dI2(t_0)\le\dI2(\TI2(1/4))\le1/4$, against $286/1029>1/4$; so $t_0<\TI2(1/4)$.
\end{proof}

\subsection{Graphs of order two and three}\label{sec:cycle-small}

For $m\in\N$ the \emph{complete graph} $\Kc m$ is the simple graph on $\nset m$ in which $a$ and $b$
are adjacent if and only if $a\ne b$, and the \emph{path} $\Pth$ is the simple graph on $\nset3$ with
edges $\{0,1\}$ and $\{1,2\}$. For a permutation $x$ of $\nset3$, $\sgn x$ is its sign and
$\operatorname{fix}x$ its number of fixed points.

\begin{lemma}\label{lem:minimal}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $w=\unit{\Kc2}$. For every $t\in\R$, $\dI2(t)=e^{-2t}/2$. For every $t\ge0$,
$\dW2(t)=e^{-2t}/2+(e^{-2t})^2/4$, $\dI2(t)<\dW2(t)$ and $\dW2(t)\le e^{-2t}$.
\item Let $w=\unit{\Kc3}$, let $t\ge0$ and $v=e^{-3t}$. Then $\dI3(t)=\frac23v+\frac{v^2}6$,
$\dW3(t)=\bigl(30v+24v^2-8v^3+6\abs{3v-4v^3}\bigr)/54$, and $\dI3(t)<\dW3(t)\le2v$.
\item Let $w=\unit{\Pth}$, let $t\ge0$ and $a=e^{-t}$. Then
$\dI3(t)=\bigl(6a+2a^3+2\abs{a-a^3-a^4}\bigr)/12$ and $\dI3(t)<\dW3(t)\le62a$.
\item For every $n\in\N$ with $2\le n\le3$ and every connected simple graph $G$ on $\nset n$, with
$w=\unit G$, $\dI n(t)<\dW n(t)$ for every $t\ge0$ and $\TI n(\varepsilon)\le\TW n(\varepsilon)$ for
every $\varepsilon$ with $0<\varepsilon<1$.
\item Let $G$ be a simple graph on $\nset1$ and $w=\unit G$. Then $\dI1(t)=\dW1(t)=0$ for every
$t\in\R$, and $\TI1(\varepsilon)=\TW1(\varepsilon)=0$ for every $\varepsilon\ge0$.
\item The number $4$ is the least positive integer $n$ for which there are a connected simple graph
$G$ on $\nset n$ and a real $t\ge0$ with $\dW n(t)<\dI n(t)$ for $w=\unit G$. It is also the least
positive integer $n$ for which there are a connected simple graph $G$ on $\nset n$ and a real
$\varepsilon$ with $0<\varepsilon<1$ and $\TW n(\varepsilon)<\TI n(\varepsilon)$ for $w=\unit G$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Complete graphs.} For $m\in\{2,3\}$ and $a\in\nset m$ let $T_{a,0}=\mathbf 1$ and
$T_{a,1}(b)=m-1$ if $b=a$ and $-1$ otherwise. By \cref{lem:heat}(c),
$(\Gen{\unit{\Kc m}}f)(i)=mf(i)-\sum_rf(r)$, so $\Gen{\unit{\Kc m}}T_{a,1}=m\,T_{a,1}$, and
$T_{a,0}+T_{a,1}=m\ind{\cdot=a}$. \Cref{lem:expansion}(d) gives, for $y\in\Fun km$
and with $z(y)$ the number of $\nu$ with $y(\nu)=0$,
$\Ht{\Gen{\qW k{\unit{\Kc m}}}}t(0,y)=m^{-k}\bigl(1+(m-1)e^{-mt}\bigr)^{z(y)}\bigl(1-e^{-mt}\bigr)^{k-z(y)}$.
The unit rates of $\Kc m$ are invariant under translation modulo $m$, so by \cref{lem:symmetry}(f)
\[
\dW m(t)=\frac1{2m^m}\sum_{y\in\Fun mm}\Bigl|\bigl(1+(m-1)e^{-mt}\bigr)^{z(y)}\bigl(1-e^{-mt}\bigr)^{m-z(y)}-1\Bigr|.
\]

(a) The injections of $\nset2$ into $\nset2$ are $\mathrm{id}=01$ and $10$. Let $s(x)=1$ if $x(0)=0$
and $s(x)=-1$ otherwise. The only edge swap changes the sign of $s$, so $\Gen{\qI2w}s=2s$ by
\cref{lem:symmetry}(a), and $\mathbf 1+s=2\ind{\cdot=\mathrm{id}}$. \Cref{lem:expansion}(a)
gives $\Ht{\Gen{\qI2w}}t(\mathrm{id},y)=\frac12(1+e^{-2t}s(y))$, and by \cref{lem:symmetry}(c),
$\dI2(t)=e^{-2t}/2$. For the walks let $t\ge0$ and $u=e^{-2t}\in(0,1]$. The numbers $z(y)=0,1,2$ occur $1,2,1$
times, with $\abs{(1-u)^2-1}=2u-u^2$, $\abs{(1+u)(1-u)-1}=u^2$ and $\abs{(1+u)^2-1}=2u+u^2$; so
$8\dW2(t)=4u+2u^2$, $\dW2(t)-\dI2(t)=u^2/4>0$ and $\dW2(t)\le u$.

(b) The functions $\mathbf 1$, $F(x)=2\operatorname{fix}x-2$ and $\sgn x$ on the permutations of
$\nset3$ are eigenfunctions of $\Gen{\qI3w}$ with the eigenvalues $0$, $3$ and $6$, by
\cref{lem:symmetry}(a) and a finite check, and $\mathbf 1+F+\sgn=6\ind{\cdot=\mathrm{id}}$. \Cref{lem:expansion}(a)
gives $\Ht{\Gen{\qI3w}}t(\mathrm{id},y)=\frac16\bigl(1+vF(y)+v^2\sgn y\bigr)$. The pair
$(F(y),\sgn y)$ is $(4,1)$ at the identity, $(0,-1)$ at the three transpositions and $(-2,1)$ at the
two cyclic permutations; since $0<v\le1$, \cref{lem:symmetry}(c) gives
$\dI3(t)=\frac1{12}\bigl((4v+v^2)+3v^2+2(2v-v^2)\bigr)=\frac23v+\frac{v^2}6$. For the walks the
numbers $z(y)=0,1,2,3$ occur $8,12,6,1$ times, and
$\abs{(1-v)^3-1}=3v-3v^2+v^3$, $\abs{(1+2v)(1-v)^2-1}=3v^2-2v^3$, $(1+2v)^2(1-v)-1=3v-4v^3$,
$(1+2v)^3-1=6v+12v^2+8v^3$; weighting gives the formula for $\dW3$. If $3v-4v^3\ge0$, then
$54(\dW3(t)-\dI3(t))=v(12+15v-32v^2)$, which is positive: for $v\le4/5$ since
$32v^2\le\frac{128}5v$ and $12-\frac{53}5v>0$, and for $v>4/5$ since $4v^2\le3$ gives $32v^2\le24<12+15v$. If $3v-4v^3<0$,
then $4v^2>3$, so $v>4/5$, and $54(\dW3(t)-\dI3(t))=v(-24+15v+16v^2)>0$. Finally
$\abs{3v-4v^3}\le7v$, $v^2\le v$ and $v^3>0$ give $54\dW3(t)<108v$.

(c) Since $t\ge0$, $0<a\le1$. Let $f=(1,0,-1)$ and $g=(1,-2,1)$ on $\nset3$. On the permutations
$x$ of $\nset3$ the functions $E(x)=f(x(0))-f(x(2))$, $C(x)=\frac13\sum_ig(i)g(x(i))$ and $\sgn x$
take integer values, and with the edge swaps $\sw01$, $\sw12$ they are eigenfunctions of
$\Gen{\qI3w}$ with the eigenvalues $1$, $3$ and $4$ (\cref{lem:symmetry}(a) and a finite check), with
$1+E+C+\sgn=6\ind{\cdot=\mathrm{id}}$. \Cref{lem:expansion}(a) gives
$\Ht{\Gen{\qI3w}}t(\mathrm{id},y)=\frac16\bigl(1+aE(y)+a^3C(y)+a^4\sgn y\bigr)$. The triple
$(E,C,\sgn)$ is $(2,2,1)$ at $012$, $(1,-1,-1)$ at $021$ and $102$, $(-2,2,-1)$ at $210$ and
$(-1,-1,1)$ at $120$ and $201$. Since $a^3,a^4\le a$, all absolute values except that of
$a-a^3-a^4$ are resolved, and \cref{lem:symmetry}(c) gives the formula for $\dI3$. Put
$D_+=(8a-2a^4)/12$ and $D_-=(4a+4a^3+2a^4)/12$; then $\dI3(t)=D_+$ if $a-a^3-a^4\ge0$ and
$\dI3(t)=D_-$ otherwise.

For the walks let $T_{b,0}=2$, $T_{b,1}(c)=3f(b)f(c)$ and $T_{b,2}(c)=g(b)g(c)$, eigenfunctions of
$\Gen w$ with the eigenvalues $0$, $1$ and $3$, with $\sum_jT_{b,j}(c)=6\ind{c=b}$. \Cref{lem:expansion}(d)
gives, for all $x,y\in\Fun33$,
\[
\Ht{\Gen{\qW3w}}t(x,y)=\prod_{\nu\in\nset3}p(x(\nu),y(\nu)),\qquad
p(b,c)=\frac{2+3af(b)f(c)+a^3g(b)g(c)}6.
\]
For the lower bound start at $0=(0,0,0)$, and for $j=1,2$ let $H_j(y)=1$ if $\sum_\nu f(y(\nu))\ge j$
and $H_j(y)=-1$ otherwise. Since $\abs{H_j}\le1$, the test-function bound
$\frac12\sum_s(\mu(s)-\nu(s))H(s)\le\tv\mu\nu$ for $\abs H\le1$ and \cref{lem:mixing}(b) give
$F_j(a)\le\dW3(t)$, where $F_j(a)$ is the excess mass of the event $\sum_\nu f(y(\nu))\ge j$, that
is, the sum of the coefficients of $z^r$, $r\ge j$, in
$\bigl(p(0,0)z+p(0,1)+p(0,2)z^{-1}\bigr)^3-\bigl((z+1+z^{-1})/3\bigr)^3$. Expanding,
\begin{align*}
27F_1(a)&=\tfrac{45}2a+\tfrac{27}4a^2-\tfrac{21}4a^3-\tfrac92a^4-\tfrac{27}4a^5+\tfrac34a^6+\tfrac94a^7+\tfrac54a^9,\\
27F_2(a)&=\tfrac{27}2a+\tfrac{27}2a^2+\tfrac{39}8a^3-\tfrac{27}8a^5-\tfrac32a^6-\tfrac{27}8a^7-\tfrac58a^9.
\end{align*}
The polynomial $27(F_1(a)-D_+)/a-\frac72$ of degree $8$ has nonnegative rational coefficients in the
basis $a^i(1-a)^{8-i}$, $0\le i\le8$, so $F_1(a)-D_+\ge\frac7{54}a>0$ for $0<a\le1$; this settles
the case $a-a^3-a^4\ge0$. If $a-a^3-a^4<0$, then $a^2+a^3>1$, which forces $a\ge3/4$, since $a<3/4$
would give $a^2+a^3<\frac9{16}+\frac{27}{64}<1$. With $s=4a-3\in[0,1]$, the polynomial
$27(F_2(a)-D_-)-\frac12$ has nonnegative rational coefficients in the basis $s^i(1-s)^{9-i}$,
$0\le i\le9$, where $1-s=4-4a$, so $F_2(a)-D_-\ge\frac1{54}>0$. In both cases $\dI3(t)<\dW3(t)$.

For the upper bound, $\abs{f(b)f(c)}\le1$ and $\abs{g(b)g(c)}\le4$ give
$\abs{3p(b,c)-1}\le\frac{3a+4a^3}2\le4a$. For every start $x$ and every $y$,
$27\,\Ht{\Gen{\qW3w}}t(x,y)=\prod_\nu\bigl(1+(3p(x(\nu),y(\nu))-1)\bigr)$, and the product
perturbation bound $\abs{\prod_i(1+\delta_i)-1}\le\prod_i(1+\abs{\delta_i})-1$ gives
$\abs{27\Ht{\Gen{\qW3w}}t(x,y)-1}\le(1+4a)^3-1$. Summing over the $27$ states $y$ and dividing by
$2\cdot27$, the row distance is at most $\frac12((1+4a)^3-1)=6a+24a^2+32a^3\le62a$, and
\cref{lem:mixing}(b) gives $\dW3(t)\le62a$.

(d) First, let $G$ be a simple graph on $\nset n$, $w=\unit G$, and $C,c>0$ with
$\dI n(t)<\dW n(t)$ and $\dW n(t)\le Ce^{-ct}$ for every $t\ge0$. For $0<\varepsilon<1$ and
$T=\abs{\log(\varepsilon/C)}/c\ge0$ we have $e^{-cT}\le\varepsilon/C$, so $\dW n(T)\le\varepsilon$;
the rates $\qW n{\unit G}$ are symmetric and nonnegative (\cref{lem:symmetry}(a)), and
\cref{lem:mixing}(e) with $q=\qW n{\unit G}$ and $r=\qI n{\unit G}$ gives
$\TI n(\varepsilon)\le\TW n(\varepsilon)$. Second, the connected simple graphs on $\nset n$, $2\le n\le3$,
are as follows. A vertex without neighbour reaches only itself, so a connected graph on $\nset2$ is
$\Kc2$. On $\nset3$, if at most one of the pairs $\{0,1\}$, $\{0,2\}$, $\{1,2\}$ is adjacent, some
vertex has no neighbour; if all three are, $G=\Kc3$; if exactly two are, their common vertex $m$ is
the middle of a path, and $\sigma=\sw01$, $\mathrm{id}$ or $\sw12$ for $m=0,1,2$ satisfies: $\sigma(i)$
and $\sigma(j)$ are adjacent in $G$ if and only if $i$ and $j$ are adjacent in $\Pth$. Now the first
step applies to $\Kc2$ with $C=1$, $c=2$ by (a), to $\Kc3$ with $C=2$, $c=3$ by (b), and to $\Pth$
with $C=62$, $c=1$ by (c). In the remaining case apply \cref{lem:symmetry}(e) with the source graph
$\Pth$, target graph $G$, and the permutation $\sigma$ just found: the distances and mixing times of
both processes for $G$ equal those for $\Pth$.

(e) Both state spaces $\Inj11$ and $\Fun11$ have one element. On a one-element set every row of a
heat kernel is the point mass $1$ by \cref{lem:heat}(c), which is the uniform distribution, so both
distances vanish at every time, and \cref{lem:mixing}(c) with $T=0$ gives both mixing times $0$ at
every $\varepsilon\ge0$.

(f) For $n=4$ take $G=\Cyc$, which is connected, and $t=(\log10)/2$ or
$\varepsilon=1/10<27359/240000$ in \cref{prop:cycle}(c),(d). For $n=1$ no strict inequality holds
by (e), and for $n\in\{2,3\}$ none holds by (d).
\end{proof}

\begin{proof}[Proof of \cref{thm:cycle}]
Assertion (a) consists of \cref{prop:cycle}(b)--(f), and assertion (b) is \cref{lem:minimal}(d).
\end{proof}

%% file: sections/prism.tex
This section proves \cref{thm:prism}. Throughout it $w=\unit{\Prism}$ denotes the unit rates of the
triangular prism of \cref{sec:intro-examples}, and $L=\Gen{\qI6w}$ is the generator of the
interchange process with six labels on it (\cref{sec:defs}). For a vertex $v\in\nset6$ we write
$\kappa(v)=\lfloor v/2\rfloor$ for its column and $\sigma(v)=1$ if $v$ is even, $\sigma(v)=-1$ if
$v$ is odd, for the sign of its layer. Every vertex has two neighbours in its own layer, one in each
other column, and one neighbour in the other layer, in its own column.

\Cref{sec:prism-layers} bounds the interchange distance from below by one test function of the
positions of the labels $0,2,4$ (\cref{lem:prism-lower}) and determines the walk distances up to a
remainder of order $e^{-3t}$ (\cref{lem:prism-walks}). \Cref{sec:prism-form} bounds the interchange
distance from above: the identity row is split into an explicit eigenfunction and a residual whose
norm decays at rate $5/2$, by a finite quadratic form on $84$ classes of permutations
(\cref{prop:certificate,prop:prism-upper}). \Cref{sec:prism-proof} combines the estimates and
extends the reversal to every injective start (\cref{cor:common-start-prism}).

\subsection{The prism as seen from its two layers}\label{sec:prism-layers}

For integers $f_1,f_2,f_3$ and vertices $p,q,r\in\nset6$ let $\eta$ be the number of even vertices
among $p,q,r$, put $f_*=f_2$ if $\kappa(p),\kappa(q),\kappa(r)$ are pairwise distinct and
$f_*=f_3$ otherwise, and define
\[
V_{f_1,f_2,f_3}(p,q,r)=\begin{cases}f_1,&\eta=3,\\ f_*,&\eta=2,\\ -f_*,&\eta=1,\\ -f_1,&\eta=0.\end{cases}
\]
For an injection $x\in\Inj66$ we put $F_{f_1,f_2,f_3}(x)=V_{f_1,f_2,f_3}(x(0),x(2),x(4))$, a function of
the positions of the labels $0$, $2$ and $4$, and we write
\[
H=F_{1,1,1},\qquad G_1=F_{3,1,1},\qquad G_2=F_{-1,1,0},\qquad G_3=F_{-2,0,1}.
\]
Thus $G_1(x)=\sigma(x(0))+\sigma(x(2))+\sigma(x(4))$ and $H(x)=\pm1$ for every $x$.

\begin{lemma}\label{lem:prism-lower}
For every real $t\ge0$,
\[
\dI6(t)\ge e^{-2t}-\tfrac12e^{-(7-\sqrt{13})t}.
\]
\end{lemma}

\begin{proof}
Step 1: the generator on functions of three labels. By \cref{lem:symmetry}(a), with unit
rates, $(Lf)(x)=\sum_{\{a,b\}}(f(x)-f(\sw ab\circ x))$ for every $f\colon\Inj66\to\R$, the sum over
the nine edges of the prism. Since $(\sw ab\circ x)(i)=\sw ab(x(i))$, we obtain
$(LF_{f_1,f_2,f_3})(x)=\Lambda_{f_1,f_2,f_3}(x(0),x(2),x(4))$ with
\[
\Lambda_{f_1,f_2,f_3}(p,q,r)=\sum_{\{a,b\}}\Bigl(V_{f_1,f_2,f_3}(p,q,r)-V_{f_1,f_2,f_3}\bigl(\sw ab(p),\sw ab(q),\sw ab(r)\bigr)\Bigr).
\]

Step 2: finite identities. For all pairwise distinct $p,q,r\in\nset6$,
\[
\Lambda_{3,1,1}=2V_{3,1,1},\qquad \Lambda_{-1,1,0}=10V_{-1,1,0}-2V_{-2,0,1},\qquad
\Lambda_{-2,0,1}=-2V_{-1,1,0}+4V_{-2,0,1},\tag{P1}
\]
all evaluated at $(p,q,r)$, and for all $p,q,r\in\nset6$
\[
3V_{1,1,1}=2V_{3,1,1}+V_{-1,1,0}+V_{-2,0,1},\qquad V_{1,1,1}(\tau p,\tau q,\tau r)=-V_{1,1,1}(p,q,r),
\qquad\abs{V_{1,1,1}(p,q,r)}\le1,\tag{P2}
\]
where $\tau=\sw01\sw23\sw45$ exchanges the two layers in every column. These are identities between
integers at finitely many triples, checked at each of them. They can also be seen as follows. (P2)
is read off from the definition: for $\eta=3$ both sides of its first identity equal $3=6-1-2$, for
$\eta=2$ both equal $3$, because the values of $f_*$ for $V_{-1,1,0}$ and $V_{-2,0,1}$ add up to $1$,
the cases $\eta\le1$ follow by a change of sign, and $\tau$ preserves columns and replaces $\eta$ by
$3-\eta$. The
first identity of (P1) holds because $V_{3,1,1}(p,q,r)=\sigma(p)+\sigma(q)+\sigma(r)$ and
$\sigma(z)-\sigma(\sw ab(z))$ equals $2\sigma(z)$ if $\{a,b\}$ is the edge between the layers at $z$
and $0$ otherwise. For the other two, if a permutation $\pi$ of $\nset6$ maps edges to edges and
$V_f\circ\pi=\epsilon V_f$ coordinatewise with $\epsilon=\pm1$, then $\Lambda_f\circ\pi=\epsilon\Lambda_f$,
because $\sw ab\circ\pi=\pi\circ\sw{\pi^{-1}a}{\pi^{-1}b}$. This applies to $\tau$ with $\epsilon=-1$
and to the permutations of the three columns with $\epsilon=1$, and $V_f$, $\Lambda_f$ are
symmetric in $(p,q,r)$. These operations carry every triple of distinct vertices to one of
$(0,2,4)$, $(0,2,5)$, $(0,1,2)$, at which
\[
\begin{array}{c|cc|cc}
(p,q,r)&V_{-1,1,0}&V_{-2,0,1}&\Lambda_{-1,1,0}&\Lambda_{-2,0,1}\\\hline
(0,2,4)&-1&-2&-6&-6\\
(0,2,5)&1&0&10&-2\\
(0,1,2)&0&1&-2&4
\end{array}
\]
in agreement with (P1).

Step 3: eigenfunctions. By Steps 1 and 2, since $x(0),x(2),x(4)$ are pairwise distinct for every
$x\in\Inj66$,
\[
LG_1=2G_1,\qquad LG_2=10G_2-2G_3,\qquad LG_3=-2G_2+4G_3.
\]
If $\mu\in\R$ satisfies $\mu^2=3\mu+1$, then
$L(G_2+\mu G_3)=(10-2\mu)G_2+(4\mu-2)G_3=(10-2\mu)(G_2+\mu G_3)$, because
$(10-2\mu)\mu=10\mu-2\mu^2=4\mu-2$. Let $s=\sqrt{13}$, so $s^2=13$ and $3<s<4$, and let
$\mu_\pm=(3\pm s)/2$; both satisfy $\mu^2=3\mu+1$, and $10-2\mu_\pm=7\mp s$. Put
$\alpha=(s-1)/(2s)$ and $\beta=(s+1)/(2s)$. Then $\alpha+\beta=1$ and $\alpha\mu_++\beta\mu_-=1$,
since $(s-1)(3+s)+(s+1)(3-s)=4s$. With the first identity of (P2),
\[
3H=2G_1+\alpha(G_2+\mu_+G_3)+\beta(G_2+\mu_-G_3).
\]
By \cref{lem:heat}(b), an eigenvector $f$ of $L$ with eigenvalue $\lambda$ satisfies
$\Ht Ltf=e^{-\lambda t}f$. Hence
\[
3\,\Ht LtH=2e^{-2t}G_1+\alpha e^{-(7-s)t}(G_2+\mu_+G_3)+\beta e^{-(7+s)t}(G_2+\mu_-G_3).
\]

Step 4: the value at the identity. At the identity injection $\mathrm{id}$ all of $0,2,4$ lie
in the even layer in distinct columns, so $G_1(\mathrm{id})=3$, $G_2(\mathrm{id})=-1$, $G_3(\mathrm{id})=-2$,
and $(G_2+\mu_\pm G_3)(\mathrm{id})=-1-2\mu_\pm=-4\mp s$. Now $\alpha(-4-s)+\beta(s-4)=-3$, and
$\beta(s-4)\le0$. For $t\ge0$ we have $e^{-(7+s)t}\le e^{-(7-s)t}$, hence
$\beta(s-4)e^{-(7+s)t}\ge\beta(s-4)e^{-(7-s)t}$ and
\[
3(\Ht LtH)(\mathrm{id})\ge6e^{-2t}+\bigl(\alpha(-4-s)+\beta(s-4)\bigr)e^{-(7-s)t}
=6e^{-2t}-3e^{-(7-s)t}.
\]

Step 5: passage to the distance. By the second identity of (P2) and
the bijection $x\mapsto\tau\circ x$ of $\Inj66$, $\sum_xH(x)=-\sum_xH(x)$, so $\sum_xH(x)=0$. By
\cref{lem:symmetry}(c), $\dI6(t)=\tv{\Ht Lt(\mathrm{id},\cdot)}{\Unif{\Inj66}}$. Since $\abs H\le1$,
the test-function bound $\tv\mu\nu\ge\frac12\sum_y(\mu(y)-\nu(y))H(y)$ gives
\[
\dI6(t)\ge\frac12\sum_y\Bigl(\Ht Lt(\mathrm{id},y)-\frac1{720}\Bigr)H(y)=\frac12(\Ht LtH)(\mathrm{id})
\ge e^{-2t}-\tfrac12e^{-(7-s)t}.\qedhere
\]
\end{proof}

For the walks we write, for $a,b\in\nset6$, $\chi(a,b)=2$ if $\kappa(a)=\kappa(b)$ and
$\chi(a,b)=-1$ otherwise, and for $u,v\in\R$
\[
\phi_{u,v}(a,b)=\bigl(1+u\,\sigma(a)\sigma(b)\bigr)\bigl(1+v\,\chi(a,b)\bigr),\qquad
R_k(u)=\bigl(1+u^2+2u^3+2u^5\bigr)^k-1-ku^2\quad(k\in\N).
\]

\begin{lemma}\label{lem:prism-walks}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $k\in\N$, every real $t$ and all $x,y\in\Fun k6$,
\[
\Ht{\Gen{\qW kw}}t(x,y)=\prod_{\nu\in\nset k}\frac{\phi_{e^{-2t},e^{-3t}}(x(\nu),y(\nu))}6.
\]
\item For $k\in\{5,6\}$ and every real $t$,
\[
\Bigl\lvert\dW k(t)-\tfrac{15}{16}e^{-2t}\Bigr\rvert\le\tfrac12\sqrt{R_k(e^{-2t})}.
\]
\item For $k\in\{5,6\}$ and every real $t\ge0$,
$\bigl\lvert\dW k(t)-\frac{15}{16}e^{-2t}\bigr\rvert\le108e^{-3t}$.
\item For $k\in\{5,6\}$ and every real $t$ with $e^{-2t}\le913/10^6$,
$\dW k(t)\le\bigl(\frac{15}{16}+\frac{524}{10000}\bigr)e^{-2t}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix a start $a\in\nset6$ and consider the four functions $b\mapsto1$, $\sigma(a)\sigma(b)$,
$\chi(a,b)$ and $\sigma(a)\sigma(b)\chi(a,b)$ of $b\in\nset6$. With unit rates,
$(\Gen wg)(i)=\sum_{r\sim i}(g(i)-g(r))$ by \cref{lem:heat}(c). The function $\sigma$ changes sign
only along the edges between the layers, so $\Gen w\sigma=2\sigma$; the function $\chi(a,\cdot)$ is
constant along those edges and equals $3\ind{\kappa(b)=\kappa(a)}-1$, which on each layer is the
centred indicator of a vertex of a triangle, so $\Gen w\chi(a,\cdot)=3\chi(a,\cdot)$. Along a
horizontal edge the layer factor is constant, and along a vertical edge the column factor is
constant. The horizontal and vertical contributions to the product eigenfunction are therefore $3$
and $2$ times that eigenfunction, so its eigenvalue is $5$. The four functions thus have the
eigenvalues $0,2,3,5$, and they add up to $6\cdot\ind{b=a}$: for $b=a$ the sum is $1+1+2+2$, for
$b\ne a$ in the column of $a$ it is $1-1+2-2$, and otherwise it is
$1+\sigma(a)\sigma(b)-1-\sigma(a)\sigma(b)$. Both facts are identities between integers over
$a,b,i\in\nset6$, checked at each instance. By \cref{lem:expansion}(a) at $a$ and
\cref{lem:expansion}(d), the heat kernel of $k$ independent walks is the product over
the coordinates of
$\frac16\bigl(1+e^{-2t}\sigma(a)\sigma(b)+e^{-3t}\chi(a,b)+e^{-5t}\sigma(a)\sigma(b)\chi(a,b)\bigr)$
with $a=x(\nu)$, $b=y(\nu)$, and $e^{-5t}=e^{-2t}e^{-3t}$ turns each factor into
$\phi_{e^{-2t},e^{-3t}}(a,b)/6$.

(b) Let $u=e^{-2t}$, $v=e^{-3t}$, so $v^2=u^3$, and fix a start $x\in\Fun k6$. For
$\nu\in\nset k$ and $b\in\nset6$ put $\varphi_\nu(b)=\phi_{u,v}(x(\nu),b)$ and
$s_\nu(b)=\sigma(x(\nu))\sigma(b)$. For fixed $a$ write $\alpha_b=\sigma(a)\sigma(b)$ and
$\beta_b=\chi(a,b)$. Then $\alpha_b^2=1$, and, summing over $b\in\nset6$,
\[
\sum_b\alpha_b=\sum_b\beta_b=\sum_b\alpha_b\beta_b=\sum_b\alpha_b\beta_b^2=\sum_b\alpha_b^2\beta_b=0,\qquad
\sum_b\alpha_b^2=6,\qquad\sum_b\beta_b^2=\sum_b\alpha_b^2\beta_b^2=12;
\]
indeed $\beta_b^2=4$ at the two vertices of the column of $a$, where $\alpha_b$ takes the values
$1$ and $-1$, and $\beta_b^2=1$ at the other four, where $\alpha_b$ takes each value twice. Writing
$\varphi_\nu(b)=1+u\alpha_b+v\beta_b+uv\alpha_b\beta_b$ with $a=x(\nu)$ and expanding gives
\[
\sum_b\varphi_\nu(b)=6,\quad \sum_b\varphi_\nu(b)^2=6(1+A),\quad
\sum_b\varphi_\nu(b)s_\nu(b)=6u,\quad \sum_bs_\nu(b)=0,\quad s_\nu(b)^2=1,
\]
with $A=u^2+2v^2+2u^2v^2=u^2+2u^3+2u^5$. For $y\in\Fun k6$ let
$F(y)=\prod_\nu\varphi_\nu(y(\nu))$ and $S(y)=\sum_\nu s_\nu(y(\nu))$. Sums over $\Fun k6$ of
products of functions of distinct coordinates factor, so $\sum_yF=6^k$,
$\sum_yF^2=6^k(1+A)^k$, $\sum_yS=0$, $\sum_y1=6^k$,
\[
\sum_yFS=\sum_\nu\Bigl(\sum_b\varphi_\nu(b)s_\nu(b)\Bigr)\prod_{\mu\ne\nu}\sum_b\varphi_\mu(b)=ku\,6^k,
\]
and in the expansion of $S^2$ the off-diagonal terms vanish by centring, so $\sum_yS^2=k\,6^k$.
Expanding $(F-1-uS)^2=F^2-2F+1-2uFS+2uS+u^2S^2$ gives
\[
\sum_y\bigl(F(y)-1-uS(y)\bigr)^2=6^k\bigl((1+A)^k-1-ku^2\bigr)=6^kR_k(u),
\]
and in particular $R_k(u)\ge0$. By (a), $\Ht{\Gen{\qW kw}}t(x,y)=F(y)/6^k$, and
$\card{\Fun k6}=6^k$, so
$\tv{\Ht{\Gen{\qW kw}}t(x,\cdot)}{\Unif{\Fun k6}}=\sum_y\abs{F(y)-1}/(2\cdot6^k)$. By the reverse
triangle inequality and the Cauchy--Schwarz inequality,
\[
\Bigl\lvert\sum_y\abs{F(y)-1}-\sum_y\abs{uS(y)}\Bigr\rvert\le\sum_y\abs{F(y)-1-uS(y)}
\le\Bigl(6^k\sum_y\bigl(F(y)-1-uS(y)\bigr)^2\Bigr)^{1/2}=6^k\sqrt{R_k(u)}.
\]
Next, $S(y)=\sum_\nu\epsilon_\nu\sigma(y(\nu))$ with $\epsilon_\nu=\sigma(x(\nu))\in\{\pm1\}$, and in
each coordinate three vertices have $\epsilon_\nu\sigma=1$ and three have $\epsilon_\nu\sigma=-1$.
Hence, for $0\le j\le k$, exactly $3^k\binom kj$ maps $y$ have $\epsilon_\nu\sigma(y(\nu))=1$ in
exactly $j$ coordinates, and for these $S(y)=2j-k$. Thus
$\sum_y\abs{S(y)}=3^k\sum_{j=0}^k\binom kj\abs{2j-k}$, independently of the signs $\epsilon_\nu$,
which equals $14580$ for $k=5$ and $87480$ for $k=6$. Since $u>0$, $\sum_y\abs{uS(y)}=u\sum_y\abs{S(y)}$,
and $14580/(2\cdot6^5)=87480/(2\cdot6^6)=15/16$. Dividing by $2\cdot6^k$, every start $x$ satisfies
\[
\Bigl\lvert\tv{\Ht{\Gen{\qW kw}}t(x,\cdot)}{\Unif{\Fun k6}}-\tfrac{15}{16}u\Bigr\rvert
\le\tfrac12\sqrt{R_k(u)}.
\]
By \cref{lem:mixing}(b), applied to one row for the lower bound and to all rows with
$\varepsilon=\frac{15}{16}u+\frac12\sqrt{R_k(u)}\ge0$ for the upper bound, the same estimate holds
for $\dW k(t)$.

For (c) and (d) put $A=u^2+2u^3+2u^5$ for $u\ge0$. By the binomial theorem,
\[
R_5(u)=5(A-u^2)+A^2(10+10A+5A^2+A^3),\qquad R_6(u)=6(A-u^2)+A^2(15+20A+15A^2+6A^3+A^4).
\]

(c) Let $u=e^{-2t}$, so $0<u\le1$ for $t\ge0$. Then $u^5\le u^4\le u^3\le u^2\le1$, hence
$A\le5u^2$, $A\le5$, $A-u^2=2u^3+2u^5\le4u^3$ and $A^2\le25u^4\le25u^3$. The two polynomials in
$A$ are nonnegative and at most $10+50+125+125=310$ and $15+100+375+750+625=1865$. Hence
$R_5(u)\le(20+25\cdot310)u^3$ and $R_6(u)\le(24+25\cdot1865)u^3=46649u^3$, so in both cases
$R_k(u)\le46656u^3=(216e^{-3t})^2$, using $u^3=e^{-6t}$. By (b),
$\abs{\dW k(t)-\frac{15}{16}u}\le\frac12\cdot216e^{-3t}=108e^{-3t}$.

(d) Let $u=e^{-2t}$, so $0<u\le913/10^6$. Then $u^3\le10^{-3}u^2$, $u^4\le(913/10^6)u^3$ and
$u^5\le(913/10^6)u^4\le(913/10^6)^2u^3\le10^{-6}u^3$, hence $A\le\frac{1003}{1000}u^2$, $A\le10^{-3}$ and
$A^2\le\frac{101}{100}u^4$, while $A-u^2=2u^3+2u^5$. The two polynomials in $A$ are at most $11$ and $16$. Therefore
\[
R_5(u)\le\Bigl(10+10\cdot10^{-6}+11\cdot\tfrac{101}{100}\cdot\tfrac{913}{10^6}\Bigr)u^3,\qquad
R_6(u)\le\Bigl(12+12\cdot10^{-6}+16\cdot\tfrac{101}{100}\cdot\tfrac{913}{10^6}\Bigr)u^3,
\]
and both brackets are at most $12.02$. Since $12.02\cdot913/10^6\le(0.1048)^2$, we get
$R_k(u)\le12.02\,u^3\le(0.1048\,u)^2$ and $\sqrt{R_k(u)}\le0.1048\,u$. By (b),
$\dW k(t)\le\frac{15}{16}u+0.0524\,u$.
\end{proof}

\subsection{A finite quadratic form on the prism}\label{sec:prism-form}

The upper bound for $\dI6$ rests on a partition of $\Inj66$ into $84$ classes, given as data in the
file \texttt{B0155/Prism/OrbitData.lean}. For $x\in\Inj66$ and $1\le a\le4$ let
$\omega_a(x)=x(a)-\#\{b<a:x(b)<x(a)\}$, and let $\operatorname{cl}(x)$ be the entry of the array
\path{prismClassTable} with the successive indices $x(0),\omega_1(x),\dots,\omega_4(x)$ (counted from
$0$; an index outside a list gives the empty list, and finally $0$). For $i\in\nset{84}$ let $N_i$ be
the list number $i$ of \path{prismNeighbourClasses}, $N_i(j)$ the number of occurrences of $j$ in
it, and $m_i$, $\ell_i$ the entries number $i$ of \path{prismClassSize} and \path{prismClassLayer}.
A finite check over the $720$ injections shows that $\operatorname{cl}(x)<84$ for every $x$, that the identity is
a class of its own ($\operatorname{cl}(x)=0$ if and only if $x=\mathrm{id}$), that $G_1$ is constant on classes
($G_1(x)=\ell_{\operatorname{cl}(x)}$), and that the nine classes $\operatorname{cl}(\sw ab\circ x)$, $\{a,b\}$ running over
the edges of the prism, are the entries of $N_{\operatorname{cl}(x)}$ with their multiplicities; every entry of
every $N_i$ is smaller than $84$. For $c\colon\nset{84}\to\R$ let $f_c(x)=c_{\operatorname{cl}(x)}$; we call the
functions $f_c$ class functions.

\begin{proposition}\label{prop:certificate}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item For every $c\colon\nset{84}\to\R$ and every $x\in\Inj66$,
\[
(Lf_c)(x)=9c_{\operatorname{cl}(x)}-\sum_{j\in\nset{84}}N_{\operatorname{cl}(x)}(j)\,c_j.
\]
\item For every $i\in\nset{84}$, $\#\{x\in\Inj66:\operatorname{cl}(x)=i\}=m_i$, and for every
$\Psi\colon\nset{84}\to\R$,
\[
\sum_{x\in\Inj66}\Psi(\operatorname{cl}(x))=\sum_{i\in\nset{84}}m_i\Psi(i).
\]
\item For every $c\colon\nset{84}\to\R$ with $\sum_xf_c(x)=0$ and $\sum_xf_c(x)G_1(x)=0$, the sums
running over $\Inj66$,
\[
\tfrac52\sum_xf_c(x)^2\le\sum_xf_c(x)(Lf_c)(x).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By Step 1 of the proof of \cref{lem:prism-lower},
$(Lf_c)(x)=\sum_{\{a,b\}}(c_{\operatorname{cl}(x)}-c_{\operatorname{cl}(\sw ab\circ x)})$, the sum over the nine edges, and by
the finite check the second terms add up to $\sum_jN_{\operatorname{cl}(x)}(j)c_j$.

(b) Let $n_i=\#\{x:\operatorname{cl}(x)=i\}$. For $i,j\in\nset{84}$, the number $n_iN_i(j)$ counts the pairs
$(\{a,b\},x)$ of an edge and an injection with $\operatorname{cl}(x)=i$ and $\operatorname{cl}(\sw ab\circ x)=j$. The map
$x\mapsto\sw ab\circ x$ is an involution of $\Inj66$, so the same pairs are counted by $n_jN_j(i)$,
and $n_iN_i(j)=n_jN_j(i)$. The identity is a class of its own, so $n_0=1=m_0$. For $1\le i<84$ let
$p_i$ be the entry number $i$ of \path{prismClassParent}; a finite check shows $p_i<i$, $N_i(p_i)>0$
and $m_iN_i(p_i)=m_{p_i}N_{p_i}(i)$. By induction on $i$,
$n_iN_i(p_i)=n_{p_i}N_{p_i}(i)=m_{p_i}N_{p_i}(i)=m_iN_i(p_i)$, and $N_i(p_i)>0$ gives $n_i=m_i$.
The sum formula follows by grouping the injections according to $\operatorname{cl}(x)$.

(c) For $i,j\in\nset{84}$ let $\delta_{ij}=\ind{i=j}$ and
\[
M_{ij}=2000\,m_i\bigl(9\delta_{ij}-N_i(j)\bigr)-5000\,m_i\delta_{ij}+20\,m_im_j
+2\,(m_i\ell_i)(m_j\ell_j).
\]
Let $\rho_i(\lambda)$, $\lambda\in\nset{84}$, be the entry number $\lambda$ of the list number $i$ of
\path{prismCholeskyColumns}, and $0$ if that list is shorter (a finite check shows that each list of
\path{prismCholeskyColumns} has at most $84$ entries), and let
$E_{ij}=1024\,M_{ij}-\sum_\lambda\rho_i(\lambda)\rho_j(\lambda)$. A finite computation in integers
verifies that $M$ is symmetric and that $\sum_j\abs{E_{ij}}\le2E_{ii}$ for each of the $84$ rows; then
$E$ is symmetric as well. Such a matrix has a nonnegative form: each $E_{ii}\ge0$, since
$\abs{E_{ii}}\le\sum_j\abs{E_{ij}}\le2E_{ii}$, and
$E_{ij}c_ic_j\ge-\frac12\abs{E_{ij}}(c_i^2+c_j^2)$ for $i\ne j$, so that, using
$\abs{E_{ij}}=\abs{E_{ji}}$,
\[
\sum_{i,j}E_{ij}c_ic_j\ge\sum_ic_i^2\Bigl(2E_{ii}-\sum_j\abs{E_{ij}}\Bigr)\ge0.
\]
Adding $\sum_\lambda(\sum_i\rho_i(\lambda)c_i)^2\ge0$ gives $1024\sum_{i,j}M_{ij}c_ic_j\ge0$.
Expanding the four terms of $M$,
\[
\sum_{i,j}M_{ij}c_ic_j=2000\sum_im_ic_i\Bigl(9c_i-\sum_jN_i(j)c_j\Bigr)-5000\sum_im_ic_i^2
+20\Bigl(\sum_im_ic_i\Bigr)^2+2\Bigl(\sum_im_i\ell_ic_i\Bigr)^2.
\]
By (a) and (b), applied to $\Psi(i)=c_i(9c_i-\sum_jN_i(j)c_j)$, $c_i^2$, $c_i$ and $c_i\ell_i$,
together with $G_1(x)=\ell_{\operatorname{cl}(x)}$, the four sums are $\sum_xf_c(Lf_c)$, $\sum_xf_c^2$,
$\sum_xf_c$ and $\sum_xf_cG_1$. The last two vanish by assumption, so
$0\le2000\sum_xf_c(Lf_c)-5000\sum_xf_c^2$.
\end{proof}

The classes are the orbits of the automorphisms of the prism, the permutations $g$ of $\nset6$ such
that $g(u)$ and $g(v)$ are adjacent if and only if $u$ and $v$ are.

\begin{corollary}\label{cor:prism-orbits}
The prism has exactly $12$ automorphisms. For $x,y\in\Inj66$, $\operatorname{cl}(x)=\operatorname{cl}(y)$ if and only if
$y=g\circ x\circ g^{-1}$ for an automorphism $g$ of the prism. Among the numbers
$\#\{x\in\Inj66:\operatorname{cl}(x)=i\}$, $i\in\nset{84}$, the values $1,2,3,4,6,12$ occur $2,4,6,2,26,44$
times.
\end{corollary}

\begin{proof}
A finite check over the $720$ maps $\nset6\to\nset6$ without repetition shows that twelve listed
permutations, which are pairwise distinct, preserve adjacency and are the only ones that do, that
$\operatorname{cl}$ is invariant under conjugation by each of them, and that every $x\in\Inj66$ is a conjugate
of a fixed representative of the class $\operatorname{cl}(x)$. The counts are those of the $m_i$ by
\cref{prop:certificate}(b).
\end{proof}

\begin{proposition}\label{prop:prism-upper}
For every real $t\ge0$, $\dI6(t)\le e^{-2t}+14e^{-5t/2}$.
\end{proposition}

\begin{proof}
Step 1: the residual. Let
$r(x)=720\,\ind{x=\mathrm{id}}-1-\frac53G_1(x)$ for $x\in\Inj66$. Then $r=f_c$ with
$c_i=720\,\delta_{i0}-1-\frac53\ell_i$, so $r$ is a class function. By \cref{prop:certificate}(b)
with $\Psi=1$, $\sum_im_i=\card{\Inj66}=720$, and a finite computation with the table gives
$\sum_im_i\ell_i=0$, $\sum_im_i\ell_i^2=1296$ and $\sum_im_i\abs{\ell_i}=864$, so by
\cref{prop:certificate}(b) $\sum_xG_1(x)=0$, $\sum_xG_1(x)^2=1296$ and $\sum_x\abs{G_1(x)}=864$.
With $G_1(\mathrm{id})=3$,
\[
\sum_xr(x)=720-720-0=0,\qquad
\sum_xr(x)G_1(x)=720\cdot3-0-\tfrac53\cdot1296=0,
\]
\[
\sum_xr(x)^2=\bigl(720^2-2\cdot720-2\cdot720\cdot\tfrac53\cdot3\bigr)+720+\tfrac{10}3\cdot0
+\tfrac{25}9\cdot1296=514080.
\]

Step 2: invariance of the class functions. By \cref{prop:certificate}(a), $Lf$ is a class
function whenever $f$ is, hence so is $L^mf$ for every $m\in\N$, and so is
$\Ht Lsf=\sum_m\frac{(-s)^m}{m!}L^mf$ for every real $s$, since the series converges at every point
(\cref{lem:heat}(a)) and equality of values at two injections of the same class is preserved under
pointwise limits.

Step 3: decay of the residual. The rates $\qI6w$ are symmetric and nonnegative, so $L$ and
$\Ht Ls$ are symmetric matrices (\cref{lem:heat}(d)), and $\Ht Ls\mathbf1=\mathbf1$. Hence, for every
real $s$,
\[
\sum_x(\Ht Lsr)(x)=\sum_xr(x)(\Ht Ls\mathbf1)(x)=0,\qquad
\sum_x(\Ht Lsr)(x)G_1(x)=\sum_xr(x)(\Ht LsG_1)(x)=e^{-2s}\sum_xr(x)G_1(x)=0,
\]
using $LG_1=2G_1$ from the proof of \cref{lem:prism-lower} and \cref{lem:heat}(b). By Step 2,
$\Ht Lsr=f_{c'}$ for some $c'$, and \cref{prop:certificate}(c) gives
$\frac52\varphi(s)\le\sum_x(\Ht Lsr)(x)(L\Ht Lsr)(x)$ for $\varphi(s)=\sum_x(\Ht Lsr)(x)^2$. Since
$\Ht Lsr$ has derivative $-L\Ht Lsr$ in $s$, this says $\varphi'(s)\le-5\varphi(s)$, so
$e^{5s}\varphi(s)$ is nonincreasing, and $\sum_x(\Ht Ltr)(x)^2\le514080\,e^{-5t}$ for $t\ge0$.

Step 4: the identity row. Apply $\Ht Lt$ to
$720\,\ind{\cdot=\mathrm{id}}=r+\mathbf1+\frac53G_1$ and evaluate at $y$. By symmetry,
$(\Ht Lt\,720\,\ind{\cdot=\mathrm{id}})(y)=720\,\Ht Lt(y,\mathrm{id})=720\,\Ht Lt(\mathrm{id},y)$,
so
\[
720\,\Ht Lt(\mathrm{id},y)-1=\tfrac53e^{-2t}G_1(y)+(\Ht Ltr)(y).
\]

Step 5: the distance. By \cref{lem:symmetry}(c), $\dI6(t)=\frac12\sum_y\abs{\Ht Lt(\mathrm{id},y)-1/720}$.
By Step 4 and $\sum_y\abs{G_1(y)}=864$,
\[
\dI6(t)\le\frac1{1440}\Bigl(\tfrac53e^{-2t}\cdot864+\sum_y\abs{(\Ht Ltr)(y)}\Bigr).
\]
By the Cauchy--Schwarz inequality and Step 3,
$\bigl(\sum_y\abs{(\Ht Ltr)(y)}\bigr)^2\le720\cdot514080\,e^{-5t}=370137600\,e^{-5t}
\le(20160\,e^{-5t/2})^2$, so $\sum_y\abs{(\Ht Ltr)(y)}\le20160\,e^{-5t/2}$. Since
$\frac53\cdot864=1440$ and $20160=14\cdot1440$, $\dI6(t)\le e^{-2t}+14e^{-5t/2}$.
\end{proof}

Without the roundings of the last steps the two proofs give the following bounds.

\begin{corollary}\label{cor:prism-bounds}
Let $s=\sqrt{13}$, $A=(s-1)(4+s)/(12s)$ and $B=(s+1)(4-s)/(12s)$. For every real $t\ge0$,
\[
e^{-2t}-Ae^{-(7-s)t}-Be^{-(7+s)t}\le\dI6(t)\le e^{-2t}+\frac{\sqrt{714}}2e^{-5t/2}.
\]
\end{corollary}

\begin{proof}
By Step 3 of the proof of \cref{lem:prism-lower}, $\frac12(\Ht LtH)(\mathrm{id})$ equals
$e^{-2t}+\frac16\alpha(-4-s)e^{-(7-s)t}+\frac16\beta(s-4)e^{-(7+s)t}$, and $\frac16\alpha(4+s)=A$,
$\frac16\beta(4-s)=B$; Step 5 there gives the lower bound. In Step 5 of the proof of
\cref{prop:prism-upper}, $\sqrt{370137600}/1440=\sqrt{714}/2$.
\end{proof}

\subsection{Proof of the prism theorem}\label{sec:prism-proof}

\begin{proof}[Proof of \cref{thm:prism}]
Numerical facts. Since $361^2=130321>130000$, $\sqrt{13}<361/100$. Since
$e>2.7182818283$, we have $e^n>2.7182818283^n$ for $n=4,7$, and evaluating these powers gives
$e^{-4}<1/54$ and $e^{-7}<913/10^6$.

Step 1: the interchange process for $t\ge7/2$. For $t\ge7/2$,
$(5-\sqrt{13})t\ge\frac{139}{100}\cdot\frac72>4$, so $e^{-(5-\sqrt{13})t}\le e^{-4}<1/54$. Since
$e^{-(7-\sqrt{13})t}=e^{-2t}e^{-(5-\sqrt{13})t}$, \cref{lem:prism-lower} gives
\[
\dI6(t)\ge e^{-2t}\bigl(1-\tfrac12e^{-(5-\sqrt{13})t}\bigr)\ge\bigl(1-\tfrac1{108}\bigr)e^{-2t}.
\]

Step 2: the walks for $t\ge7/2$. For $t\ge7/2$ and $k\in\{5,6\}$,
$e^{-2t}\le e^{-7}<913/10^6$, and \cref{lem:prism-walks}(d) gives
$\dW k(t)\le(\frac{15}{16}+\frac{524}{10000})e^{-2t}$. As
$\frac{15}{16}+\frac{524}{10000}=0.9899<1-\frac1{108}$ and $e^{-2t}>0$, Step 1 gives
$\dW k(t)<\dI6(t)$. For $k=6$ this is (1).

Step 3: the bounds for all $t\ge0$. In (3) the estimate of $\dW6$ is
\cref{lem:prism-walks}(c) with $k=6$, the lower bound of $\dI6$ is \cref{lem:prism-lower}, and the
upper bound is \cref{prop:prism-upper}.

Step 4: five labels. By \cref{lem:symmetry}(d), $\dI5(t)=\dI6(t)$ for every real $t$ and
$\TI5(\varepsilon)=\TI6(\varepsilon)$ for every real $\varepsilon$. The estimate of $\dW5$ in (4) is
\cref{lem:prism-walks}(c) with $k=5$, and for $t\ge7/2$ Step 2 with $k=5$ gives
$\dW5(t)<\dI6(t)=\dI5(t)$, which is (5).

Step 5: mixing times. Let $k\in\{5,6\}$ and $0<\varepsilon\le\frac{99}{100}e^{-7}$. We apply
\cref{lem:mixing}(f) to the rates $\qI6w$, which are symmetric and nonnegative by
\cref{lem:symmetry}(a), the rates $\qW kw$ and $T_0=7/2$. By Step 2,
$\dW k(t)<\dI6(t)$ for all $t\ge7/2$. By Step 1 at $t=7/2$,
$\dI6(7/2)\ge\frac{107}{108}e^{-7}>\frac{99}{100}e^{-7}\ge\varepsilon$. Finally there is a time
$t\ge0$ with $\dI6(t)\le\varepsilon$: by \cref{prop:prism-upper} and $e^{-5t/2}\le e^{-2t}$,
$\dI6(t)\le15e^{-2t}$ for $t\ge0$, and $15e^{-2t}\le\varepsilon$ for
$t=\abs{\log(\varepsilon/15)}/2$. Hence $\TW k(\varepsilon)<\TI6(\varepsilon)$, which is (2) for
$k=6$, and for $k=5$ Step 4 turns this into $\TW5(\varepsilon)<\TI5(\varepsilon)$, which is (6).
\end{proof}

The reversal holds at every injective start, also for the clock $1/3$ of the degree. Here
$\dW k(t,x)$ and $\dI k(t,x)$ are the row distances of \cref{sec:defs}; an injection $x\in\Inj k6$
is also a start of the $k$ walks.

\begin{corollary}\label{cor:common-start-prism}
Every vertex of $\Prism$ has degree $3$. Let $w=\unit{\Prism}$. For $k\in\{5,6\}$, every
$x\in\Inj k6$ and every $t\ge7/2$, $\dW k(t,x)<\dI k(t,x)$. For the rates $\frac13w$ the same
strict inequality holds for $k\in\{5,6\}$, every $x\in\Inj k6$ and every $t\ge21/2$.
\end{corollary}

\begin{proof}
Let $x\in\Inj66$. By \cref{lem:symmetry}(b),(c) every row of the interchange process with six labels
has the distance $\dI6(t)$, so $\dI6(t,x)=\dI6(t)$. Restriction of an injection to $\nset5$ is a
bijection from $\Inj66$ onto $\Inj56$ that carries $\qI6w$ to $\qI5w$; by \cref{lem:symmetry}(b) the
row of $\qI5w$ at the restriction of $x$ has the distance of the row of $\qI6w$ at $x$, and by
\cref{lem:symmetry}(d) this is $\dI5(t)$. Hence $\dI k(t,x)=\dI k(t)$ for $k\in\{5,6\}$ and every
$x\in\Inj k6$, while $\dW k(t,x)\le\dW k(t)$ by \cref{lem:mixing}(b). The strict inequalities for
unit rates therefore follow from \cref{thm:prism}(1),(5). For $c\in\R$ the definitions give
$\qI k{cw}=c\,\qI kw$ and $\qW k{cw}=c\,\qW kw$, hence $\Ht{\Gen{\qI k{cw}}}t=\Ht{\Gen{\qI kw}}{ct}$,
and the same for the walks; so the row distances for the rates $\frac13w$ at time $t$ are those for
$w$ at time $t/3$, and $t\ge21/2$ gives $t/3\ge7/2$. The degrees are read off the adjacency of the
prism (\cref{sec:intro-examples}).
\end{proof}

%% file: leanmap.tex
\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:exclusion}] \path{InterchangeVersusExclusion}, \path{IsEdgeRates}, \path{IsConnectedEdgeRates}, \path{exclusionRates}, \path{spectralGap}, \path{SimpleGraph.fromRel}, \path{SimpleGraph.Connected}, \path{SimpleGraph.Preconnected}, \path{SimpleGraph.Reachable}, \path{R0379}, \path{thm_exclusion}, \path{cor_two_sided}, in \path{B0155/Statements/Main.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Basic.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Connectivity/Connected.lean}, \path{B0155/Verify.lean}, \path{P0049/Theorems.lean}, \path{P0049/Labels.lean}
\item[\cref{cor:one-label}] \path{cor_one_label}, \path{occupiedSet_bijective_one}, \path{worstCaseDistance_eq_of_bijective}, \path{mixingTime_eq_of_bijective}, \path{generator_interchange_comp_occupiedSet}, \path{exists_occupiedSet_eq}, \path{card_occupiedSet_fibre}, \path{exists_exclusion_le}, \path{isReversibleRates_exclusionRates}, \path{randomTranspositionTraceBound}, \path{worstCaseDistance_mixingTime_le}, \path{mixingTime_le}, \path{mixingTime_nonneg}, in \path{P0049/Labels.lean}, \path{B0155/Labelled/Walks.lean}, \path{B0155/Labelled/Exclusion.lean}, \path{B0155/Labelled/Cost.lean}, \path{B0155/Labelled/TraceBound.lean}, \path{B0155/Chain/Distance.lean}
\item[\cref{thm:cycle}] \path{CycleFourCounterexample}, \path{unitRates}, \path{R0377}, \path{cycleFourRates}, \path{cycleFourInterchangeValue}, \path{cycleFourThreeWalkValue}, \path{cycleFourWalkValue}, \path{SimpleGraph.cycleGraph}, \path{thm_cycle}, \path{thm_cycle_closed}, \path{thm_cycle_tail}, \path{thm_cycle_mixing}, \path{thm_cycle_three}, \path{thm_cycle_three_mixing}, \path{thm_small}, in \path{B0155/Statements/Main.lean}, \path{B0155/Verify.lean}, \path{B0155/Small/CycleFour.lean}, \path{B0155/Small/CycleFourComparison.lean}, \path{Mathlib/Combinatorics/SimpleGraph/CycleGraph.lean}, \path{P0049/Theorems.lean}
\item[\cref{thm:prism}] \path{PrismCounterexample}, \path{triangularPrism}, \path{unitRates}, \path{R0378}, \path{prismRates}, \path{SimpleGraph.boxProd}, \path{SimpleGraph.comap}, \path{finProdFinEquiv}, \path{thm_prism}, \path{thm_prism_tail}, \path{thm_prism_mixing}, \path{thm_prism_bounds}, \path{thm_prism_five}, \path{thm_prism_five_tail}, \path{thm_prism_five_mixing}, in \path{B0155/Statements/Main.lean}, \path{B0155/Verify.lean}, \path{B0155/Prism/Graph.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Prod.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Maps.lean}, \path{Mathlib/Logic/Equiv/Fin/Basic.lean}, \path{P0049/Theorems.lean}
\item[\cref{lem:heat}] \path{generator}, \path{transitionMatrix}, \path{exp_hasSum_apply}, \path{exp_mulVec_of_mulVec_eq}, \path{vecMul_exp_of_vecMul_eq}, \path{transitionMatrix_zero}, \path{transitionMatrix_add}, \path{transitionMatrix_add_apply}, \path{transitionMatrix_mulVec}, \path{vecMul_transitionMatrix}, \path{generator_mulVec_apply}, \path{generator_mulVec_one}, \path{transitionMatrix_mulVec_one}, \path{sum_transitionMatrix_row}, \path{generator_isSymm}, \path{transitionMatrix_isSymm}, \path{sum_transitionMatrix_column}, \path{const_vecMul_transitionMatrix}, \path{exp_nonneg_apply}, \path{exp_smul_one}, \path{transitionMatrix_nonneg}, \path{continuous_transitionMatrix_apply}, in \path{B0155/Statements/Main.lean}, \path{B0155/Chain/Basic.lean}
\item[\cref{lem:mixing}] \path{totalVariation}, \path{worstCaseDistance}, \path{mixingTime}, \path{totalVariation_nonneg}, \path{totalVariation_vecMul_le}, \path{IsReversibleRates}, \path{continuous_totalVariation_transitionMatrix}, \path{totalVariation_le_worstCaseDistance}, \path{worstCaseDistance_nonneg}, \path{worstCaseDistance_le}, \path{worstCaseDistance_eq_of_forall}, \path{worstCaseDistance_antitone}, \path{mixingTime_nonneg}, \path{mixingTime_le}, \path{worstCaseDistance_mixingTime_le}, \path{mixingTime_lt_mixingTime}, \path{mixingTime_le_mixingTime}, \path{rowDistance}, in \path{B0155/Statements/Main.lean}, \path{B0155/Chain/Distance.lean}, \path{B0155/Chain/Eigenfunction.lean}, \path{P0049/Clock.lean}
\item[\cref{lem:symmetry}] \path{interchangeRates}, \path{independentWalksRates}, \path{unitRates}, \path{coe_trans_swap}, \path{interchangeRates_symm}, \path{interchangeRates_nonneg}, \path{isReversibleRates_interchangeRates}, \path{generator_interchangeRates_mulVec}, \path{independentWalksRates_symm}, \path{independentWalksRates_nonneg}, \path{isReversibleRates_independentWalksRates}, \path{generator_independentWalksRates_mulVec}, \path{pow_apply_equiv}, \path{exp_apply_equiv}, \path{generator_apply_equiv}, \path{transitionMatrix_apply_equiv}, \path{totalVariation_row_equiv}, \path{worstCaseDistance_equiv}, \path{mixingTime_equiv}, \path{worstCaseDistance_eq_of_transitive}, \path{unitRates_apply}, \path{unitRates_nonneg}, \path{unitRates_isSymm}, \path{isReversibleRates_interchange_unitRates}, \path{isReversibleRates_independentWalks_unitRates}, \path{rightTranslation}, \path{coe_rightTranslation}, \path{interchangeRates_rightTranslation}, \path{interchange_transitive}, \path{worstCaseDistance_interchange}, \path{restrictLast}, \path{restrictLast_injective}, \path{restrictLast_bijective}, \path{interchangeRates_restrictLast}, \path{worstCaseDistance_interchange_restrictLast}, \path{mixingTime_interchange_restrictLast}, \path{two_mul_interchangeRates}, \path{relabelEmbedding}, \path{swap_apply_relabel}, \path{interchangeRates_relabel}, \path{relabelFunction}, \path{independentWalksRates_relabel}, \path{unitRates_relabel}, \path{worstCaseDistance_interchange_relabel}, \path{worstCaseDistance_independentWalks_relabel}, \path{mixingTime_interchange_relabel}, \path{mixingTime_independentWalks_relabel}, \path{independentWalksRates_unitRates_add}, \path{worstCaseDistance_independentWalks_unitRates}, \path{rowDistance_interchange_full}, in \path{B0155/Statements/Main.lean}, \path{B0155/Chain/Rates.lean}, \path{B0155/Chain/Symmetry.lean}, \path{B0155/Chain/Interchange.lean}, \path{B0155/Chain/GraphIsomorphism.lean}, \path{B0155/Chain/Eigenfunction.lean}, \path{P0049/Clock.lean}
\item[\cref{lem:gap}] \path{walkEigenvector}, \path{walkEigenvalue}, \path{walkEigenvector_eigen}, \path{sum_walkEigenvector_mul}, \path{sum_sq_walkEigenvector}, \path{abs_walkEigenvector_le}, \path{sum_mul_generator_mulVec}, \path{walkEigenvalue_eq}, \path{walkEigenvalue_nonneg}, \path{transitionMatrix_walk_apply}, \path{transitionMatrix_independentWalks_apply}, \path{abs_transitionMatrix_walk_sub_le}, \path{sum_walkEigenvector_mul_walkEigenvector}, \path{spectralGap_le_walkEigenvalue}, \path{spectralGap_mem}, \path{spectralGap_pos}, \path{spectralGap_mul_le}, \path{transitionMatrix_apply_of_sum_eigen}, \path{transitionMatrix_independentWalksRates_apply_of_sum_eigen}, \path{transitionMatrix_independentWalksRates_mulVec_prod_sum_family}, \path{generator_independentWalksRates_mulVec_prod}, in \path{B0155/Chain/Spectral.lean}, \path{B0155/Chain/SpectralGap.lean}, \path{B0155/Chain/Eigenfunction.lean}, \path{B0155/Chain/Product.lean}
\item[\cref{lem:projections}] \path{transitionMatrix_mulVec_comp}, \path{sum_filter_transitionMatrix}, \path{totalVariation_pushforward_le}, \path{worstCaseDistance_le_of_intertwining}, \path{exists_occupiedSet_eq}, \path{filter_occupiedSet_eq_map}, \path{card_occupiedSet_fibre}, \path{card_embedding_eq_mul}, \path{sum_rightOrbit}, \path{generator_interchange_comp_occupiedSet}, \path{worstCaseDistance_exclusion_le}, \path{generator_interchange_comp_restrictEmbedding}, \path{card_restrictEmbedding_fibre}, \path{worstCaseDistance_interchange_le}, \path{worstCaseDistance_exclusion_full}, \path{mixingTime_exclusion_full}, \path{exists_restriction_eq}, \path{card_restriction_fibre}, \path{exclusionRates_symm}, \path{isReversibleRates_exclusionRates}, in \path{B0155/Labelled/Intertwining.lean}, \path{B0155/Labelled/Exclusion.lean}, \path{B0155/Labelled/Restriction.lean}, \path{B0155/Labelled/Cost.lean}
\item[\cref{lem:comparison}] \path{interchange_comparison}, \path{Statements.InterchangeComparison}, \path{IsWeight}, \path{laplacian}, \path{interchangeOperator}, \path{pairEnergy}, \path{leftMultiplication}, \path{rightMultiplication}, \path{leftEnergy}, \path{rightEnergy}, \path{completeRates}, \path{permutationMatrix_mulVec}, \path{permutationMatrix_mul}, \path{permutationMatrix_mem_unitaryGroup}, \path{permutationRepresentation}, \path{quadraticForm_permutationRepresentation}, \path{pairEnergy_le}, \path{sum_lt_eq_half}, \path{pairEnergy_leftMultiplication}, \path{pairEnergy_rightMultiplication}, \path{laplacian_eq_generator}, \path{posSemidef_laplacian_sub}, \path{isEdgeRates_completeRates}, \path{isEdgeRates_smul}, \path{sum_swap_mul_eq}, \path{leftEnergy_completeRates}, \path{spectralGap_mul_rightEnergy_le}, \path{labelRates}, \path{generator_labelRates_mulVec}, \path{restrictedRates}, \path{restriction}, \path{isEdgeRates_restrictedRates}, \path{sum_mul_generator_completeRates}, \path{sum_mul_generator_restrictedRates}, \path{sq_add_le_of_sq_le}, \path{restrictedRates_quadratic_le}, \path{labelEnergy_le}, \path{restriction_mul}, \path{restriction_mul_swap}, \path{sum_restriction}, \path{card_restriction_fibre_pos}, \path{sum_mul_generator_interchangeRates_eq}, \path{sum_mul_generator_labelRates_eq}, \path{labelRates_le_interchangeRates}, in \path{B0118/Comparison/InterchangeComparison.lean}, \path{B0118/Statements/Main.lean}, \path{B0155/Labelled/PermutationRepresentation.lean}, \path{B0155/Labelled/LabelSide.lean}, \path{B0155/Labelled/Restriction.lean}
\item[\cref{lem:density}] \path{transpositionRates}, \path{labelRates}, \path{generator_labelRates_mulVec}, \path{generator_transpositionRates_mulVec}, \path{transpositionRates_symm}, \path{transpositionRates_mul_left}, \path{isReversibleRates_transpositionRates}, \path{labelRates_symm}, \path{isReversibleRates_labelRates}, \path{generator_transpositionRates_mulVec_comp}, \path{transitionMatrix_labelRates_mulVec}, \path{transitionMatrix_transpositionRates_diag}, \path{transitionMatrix_transpositionRates_le}, \path{trace_transitionMatrix_transpositionRates}, \path{sum_mul_transitionMatrix_labelRates_le}, \path{generator_interchange_labelRates_commute}, \path{commute_exp}, \path{transitionMatrix_add_of_commute}, \path{commute_transitionMatrix}, \path{transitionMatrix_smul}, \path{sum_mul_transitionMatrix_le_of_commute}, \path{totalVariation_le_sqrt_of_density}, \path{sum_sq_transitionMatrix_mulVec_le}, \path{RandomTranspositionTraceBound}, \path{sum_mul_transitionMatrix_interchange_le}, in \path{B0155/Labelled/LabelSide.lean}, \path{B0155/Labelled/Semigroup.lean}, \path{B0155/Chain/Decay.lean}, \path{B0155/Labelled/Cost.lean}
\item[\cref{prop:cost}] \path{exp_sub_one_le_sq}, \path{worstCaseDistance_interchange_le_of_exclusion}, \path{exists_exclusion_le}, \path{labelled_cost}, in \path{B0155/Labelled/Cost.lean}
\item[\cref{thm:trace}] \path{randomTranspositionTraceBound}, \path{generator_transpositionRates_zero}, \path{RandomTranspositionTraceBound}, \path{prefixCount}, \path{IsYamanouchi}, \path{latticeWords}, \path{StandardTableau}, \path{shape}, \path{content}, \path{content_injective}, \path{column}, \path{IsAdmissibleSwap}, \path{le_of_isYamanouchi}, \path{eqvGen_of_shape_eq}, \path{AdjacentSwapStep}, \path{eigenvalue_ge}, \path{transpositionEigenvalue}, \path{two_mul_pairs}, \path{two_mul_sum_prefixCount}, \path{sum_shape}, \path{two_mul_sum_column_le}, \path{sum_letters_ge}, \path{sameShapePairs}, \path{card_sameShapePairs}, \path{card_sameShapePairs_filter_le}, \path{supportSet}, \path{reduceWord}, \path{sum_orderEmbOfFin}, \path{sum_supportSet}, \path{prefixCount_reduceWord}, \path{shape_reduceWord}, \path{isYamanouchi_reduceWord}, \path{eq_of_reduceWord_eq}, \path{card_supportSet}, \path{choose_sq_mul_factorial_le}, \path{sum_exp_sameShapePairs_le}, \path{card_sameShape}, \path{exists_seminormalRepresentation}, \path{jucysMurphy}, \path{jucysMurphy_eq}, \path{sum_transpositions_eq}, \path{matrixCoefficient}, \path{SameShape}, \path{coefficientFamily}, \path{generator_mulVec_matrixCoefficient}, \path{sum_matrixCoefficient_mul_eq_zero}, \path{linearIndependent_coefficientFamily}, \path{card_sameShape_eq_finrank}, \path{coefficientBasis}, \path{trace_transitionMatrix_eq_sum}, \path{sum_sameShape_eq}, \path{exists_matrixCoefficient_ne_zero}, \path{sum_right_matrixCoefficient}, \path{sum_left_matrixCoefficient}, \path{sum_mul_right_eq}, \path{sum_mul_left_eq}, \path{eq_zero_of_mul_eq_mul}, \path{swapTableau_ne}, \path{seminormalMatrix_mul_apply_swapTableau}, \path{exists_matrixCoefficient_ne_zero_swap}, \path{matrixCoefficient_iff_of_eqvGen}, \path{generator_transpositionRates_mulVec}, \path{transitionMatrix_mulVec}, in \path{B0155/Labelled/TraceBound.lean}, \path{B0155/Labelled/Cost.lean}, \path{B0155/Tableau/Basic.lean}, \path{B0155/Tableau/Connected.lean}, \path{B0155/Tableau/ContentBound.lean}, \path{B0155/Tableau/PairBound.lean}, \path{B0155/Tableau/Count.lean}, \path{B0155/Representation/JucysMurphy.lean}, \path{B0155/Representation/RegularTrace.lean}, \path{B0155/Labelled/LabelSide.lean}, \path{B0155/Chain/Basic.lean}
\item[\cref{thm:time-split}] \path{cor_time_split}, in \path{P0049/Labels.lean}
\item[\cref{lem:walk-times}] \path{pairDistance}, \path{worstCaseDistance_le_pairDistance}, \path{pairDistance_le_two_mul}, \path{pairDistance_add}, \path{le_pairDistance}, \path{pairDistance_le}, \path{pairDistance_nonneg}, \path{totalVariation_triangle}, \path{totalVariation_comm}, \path{abs_prod_sub_prod_le}, \path{transitionMatrix_walk_mem}, \path{exists_independentWalks_le}, \path{independentWalksRates_one}, \path{worstCaseDistance_one_walker}, \path{mixingTime_one_walker}, \path{eventually_transitionMatrix_walk_close}, \path{totalVariation_ge_of_abs_le_one}, \path{exists_walk_le}, \path{worstCaseDistance_walk_mixingTime_le}, \path{mixingTime_walk_antitone}, \path{half_exp_le_worstCaseDistance}, \path{log_le_spectralGap_mul_mixingTime}, \path{mixingTime_le_mixingTime_of_le}, \path{cor_walk_submultiplicative}, \path{totalVariation_vecMul_le_mul}, \path{worstCaseDistance_add_le}, \path{worstCaseDistance_two_mul_le}, \path{mixingTime_walk_half_le_two}, in \path{B0155/Chain/WalkComparison.lean}, \path{B0155/Chain/IndependentWalks.lean}, \path{B0155/Chain/Spectral.lean}, \path{B0155/Chain/Interchange.lean}, \path{B0155/Labelled/Walks.lean}, \path{B0155/Labelled/Intertwining.lean}, \path{P0049/Walks.lean}
\item[\cref{prop:many-walks}] \path{single_walk_bounds}, \path{one_walker_versus_many}, \path{mixingTime_one_walker}, \path{hellingerAffinity}, \path{one_sub_hellingerAffinity_le}, \path{totalVariation_le_sqrt_hellingerAffinity}, \path{hellingerAffinity_le_one}, \path{sqrt_prod_of_nonneg}, \path{hellingerAffinity_prod}, \path{sum_prod_apply_fun}, \path{totalVariation_marginal_le}, \path{exists_independentWalks_le}, \path{pairDistance_le_two_mul}, \path{pairDistance_add}, \path{worstCaseDistance_le_pairDistance}, \path{one_walker_versus_many_five}, \path{worstCaseDistance_add_le}, in \path{B0155/Chain/IndependentWalks.lean}, \path{B0155/Chain/WalkComparison.lean}, \path{P0049/Walks.lean}
\item[\cref{thm:walks}] \path{cor_walks_of_exclusion_two}, \path{cor_local_conditional_two}, \path{mixingTime_walk_half_le_two}, \path{one_walker_versus_many_five}, \path{thm_exclusion}, \path{log_term_le}, \path{mixingTime_walk_antitone}, \path{mixingTime_one_walker}, \path{mixingTime_exclusion_full}, in \path{P0049/Walks.lean}, \path{P0049/Theorems.lean}, \path{B0155/Labelled/Walks.lean}, \path{B0155/Chain/IndependentWalks.lean}, \path{B0155/Labelled/Exclusion.lean}
\item[\cref{lem:boundary}] \path{mixingTime_interchange_two}, \path{mixingTime_exclusion_vacancy}, \path{worstCaseDistance_eq_of_bijective}, \path{mixingTime_eq_of_bijective}, \path{sum_lt_swap_eq}, \path{firstLabel}, \path{generator_interchange_comp_firstLabel}, \path{bijective_firstLabel_two}, \path{card_compl_eq_one}, \path{vacancy}, \path{compl_eq_vacancy}, \path{eq_erase_vacancy}, \path{vacancy_eq}, \path{bijective_vacancy}, \path{generator_exclusion_comp_vacancy}, \path{generator_interchangeRates_mulVec}, \path{generator_independentWalksRates_mulVec}, \path{generator_exclusionRates_mulVec}, \path{sum_lt_eq_half}, in \path{B0155/Labelled/Walks.lean}, \path{B0155/Chain/Rates.lean}, \path{B0155/Labelled/Exclusion.lean}, \path{B0155/Labelled/PermutationRepresentation.lean}
\item[\cref{lem:expansion}] \path{transitionMatrix_apply_of_sum_eigen}, \path{transitionMatrix_independentWalksRates_mulVec_prod_sum_family}, \path{transitionMatrix_independentWalksRates_apply_of_sum_eigen}, \path{generator_independentWalksRates_mulVec_prod}, in \path{B0155/Chain/Eigenfunction.lean}, \path{B0155/Chain/Product.lean}
\item[\cref{prop:projection}] \path{cor_spectral_projection}, \path{chainEigenvector}, \path{chainEigenvalue}, \path{chainProjection}, \path{startDensity}, \path{generator_isHermitian_of}, \path{chainEigenvector_eigen}, \path{sum_chainEigenvector_mul}, \path{sum_chainEigenvector_eq_zero}, \path{transitionMatrix_chain_apply}, \path{sum_zero_chainEigenvector_mul}, \path{transitionMatrix_chain_sub}, \path{tendsto_exp_mul_transitionMatrix_sub}, \path{chainProjection_startDensity}, \path{Matrix.IsHermitian.eigenvectorBasis}, in \path{P0049/Projection.lean}, \path{Mathlib/Analysis/Matrix/Spectrum.lean}
\item[\cref{cor:spectral-gap}] \path{cor_spectral_gap}, \path{cycleFour_spectralGap}, \path{prism_spectralGap}, \path{spectralGap_eq_of_eigen}, \path{unitRates_eq_table}, \path{generator_unitRates_eigen_apply}, \path{sum_sq_pos_of_ne_zero}, \path{cycleFourTable}, \path{cycleFourTable_adj}, \path{cycleFourGapVector}, \path{cycleFourGapVector_eigen}, \path{prismTable}, \path{prismTable_adj}, \path{prismGapVector}, \path{prismGapVector_eigen}, in \path{P0049/SpectralGap.lean}
\item[\cref{thm:tails}] \path{cor_cycle_tail}, \path{cor_prism_tail}, \path{cycleInterchangeCoefficient}, \path{cycleWalkCoefficient}, \path{cycleThreeWalkCoefficient}, \path{tendsto_exp_neg_mul}, \path{tendsto_exp_two_mul_of_eq}, \path{tendsto_of_abs_sub_le}, \path{tendsto_ratio}, \path{exp_two_mul_mul_exp_neg_two_mul}, \path{abs_exp_two_mul_sub_le}, \path{tendsto_hundred_eight}, \path{abs_exp_two_mul_interchange_sub_le}, in \path{P0049/Tail.lean}
\item[\cref{prop:cycle}] \path{cycle_four_counterexample}, \path{CycleFourComparison}, \path{exp_neg_two_mul_le_inv}, \path{exp_neg_two_mul_half_log}, \path{half_log_le_neg_half_log}, \path{cycleFourInterchangeValue}, \path{cycleFourWalkValue}, \path{cycleFourThreeWalkValue}, \path{cycleFour_interchange_closed}, \path{cycleFour_walk_closed}, \path{cycleFour_three_walk_closed}, \path{cycleFour_three_interchange}, \path{cycleFourWalkValue_lt}, \path{cycleFourThreeWalkValue_lt}, \path{cycleFourInterchangeValue_le}, \path{cycleFour_interchange_small}, \path{exp_neg_two_mul_half_log_eq}, \path{half_log_three_le_half_log_ten}, \path{cycleFour_interchange_at_log_ten}, \path{cycleFour_interchange_at_log_three}, \path{cycleFour_walk_lt}, \path{cycleFour_three_walk_lt}, \path{half_log_nonneg}, \path{cycleFour_mixingTime_lt}, \path{cycleFour_three_mixingTime_lt}, \path{sum_embedding_eq_sum_filter_injective}, \path{cycleFourComponents}, \path{cycleFourEigenvalue}, \path{cycleFourComponent}, \path{cycleFourComponent_eigen_fun}, \path{cycleFourComponent_sum_fun}, \path{cycleFourComponent_sum}, \path{cycleFourComponents_multiset}, \path{cycleFourRates}, \path{cycleFour_interchange_eigen}, \path{exp_neg_four_mul}, \path{exp_neg_six_mul}, \path{exp_neg_eight_mul}, \path{transitionMatrix_symm_apply}, \path{cycleFour_interchange_row}, \path{card_embedding_fin_four}, \path{cycleFourDensityTerm}, \path{cycleFour_interchange_distance}, \path{cycleFour_interchange_formula}, \path{cycleFourWalkFunction}, \path{cycleFourWalkEigenvalue}, \path{cycleFourAgreement}, \path{cycleFourDisagreement}, \path{cycleFourWalkFunction_eigen_int}, \path{cycleFourWalkFunction_sum}, \path{cycleFour_walk_eigen}, \path{cycleFour_walk_row}, \path{independentWalksRates_cycleFour_add}, \path{cycleFour_walk_distance}, \path{walkTerm}, \path{cycleFour_walk_multiset_four}, \path{cycleFour_walk_multiset_three}, \path{walkTerm_of_le}, \path{walkTerm_of_one_lt}, \path{walk_step}, \path{walk_five_three}, \path{walk_four_two}, \path{cycleFour_walk_formula_four}, \path{cycleFour_walk_formula_three}, \path{transitionMatrix_apply_of_sum_eigen}, \path{generator_unitRates_mulVec_int}, \path{generator_interchange_unitRates_mulVec_int}, \path{prod_update_apply}, \path{generator_independentWalksRates_mulVec_prod}, \path{transitionMatrix_independentWalksRates_mulVec_prod_sum}, in \path{B0155/Small/CycleFourComparison.lean}, \path{B0155/Small/CycleFour.lean}, \path{B0155/Chain/Eigenfunction.lean}, \path{B0155/Chain/Interchange.lean}, \path{B0155/Chain/Product.lean}
\item[\cref{cor:cycle-ranges}] \path{cor_cycle_ranges}, \path{cycleFour_interchange_formula_ext}, \path{walk_five_three_ext}, \path{walk_four_two_ext}, \path{cycleFour_walk_formula_four_ext}, \path{cycleFour_walk_formula_three_ext}, \path{exp_neg_two_mul_le_of_half_log}, \path{cycleFour_closed_ext}, \path{cycleFourWalkValue_lt_ext}, \path{cycleFourThreeWalkValue_lt_ext}, \path{half_log_le_half_log}, \path{cycleFour_walk_lt_ext}, \path{cycleFour_three_walk_lt_ext}, \path{cycleFour_mixingTime_lt_ext}, \path{cycleFour_three_mixingTime_lt_ext}, in \path{P0049/CycleRange.lean}
\item[\cref{cor:common-start}] \path{cor_cycle_common_start}, \path{rowDistance}, \path{rowDistance_interchange_full}, \path{rowDistance_interchange_restrictLast}, \path{rowDistance_lt_of_full}, \path{rowDistance_lt_of_restrictLast}, \path{rowDistance_interchange_smul}, \path{rowDistance_independentWalks_smul}, \path{transitionMatrix_interchange_smul}, \path{transitionMatrix_independentWalks_smul}, \path{interchangeRates_smul}, \path{independentWalksRates_smul}, \path{generator_mul}, \path{cycle_degree}, in \path{P0049/Clock.lean}
\item[\cref{cor:quarter}] \path{cor_quarter_values}, \path{cor_quarter_cycle}, \path{half_log_three_le_half_log_nine_halves}, in \path{P0049/Quarter.lean}
\item[\cref{cor:quarter-two}] \path{cor_two_label_quarter}, \path{cycleFourRowQ}, \path{twoLabelRowQ}, \path{twoLabelRowQ_value}, \path{walkTwoQ_value}, \path{cycleFourEigenvalue_eq}, \path{card_embedding_two_four}, \path{restrictEmbedding_eq_iff}, \path{cycleFour_two_walk_value}, \path{cycleFour_row_at_half_log}, \path{cycleFour_two_label_row_apply}, \path{cycleFour_two_label_row}, \path{rowDistance}, \path{thm_cycle_closed}, \path{sum_filter_transitionMatrix}, \path{generator_interchange_comp_restrictEmbedding}, \path{worstCaseDistance_interchange_le}, \path{sum_embedding_eq_sum_filter_injective}, \path{worstCaseDistance_antitone}, \path{worstCaseDistance_mixingTime_le}, \path{totalVariation_le_worstCaseDistance}, \path{mixingTime_le}, in \path{P0049/Quarter.lean}, \path{P0049/Clock.lean}, \path{P0049/Theorems.lean}, \path{B0155/Labelled/Intertwining.lean}, \path{B0155/Labelled/Exclusion.lean}, \path{B0155/Small/CycleFour.lean}, \path{B0155/Chain/Distance.lean}
\item[\cref{lem:minimal}] \path{indicatorZero}, \path{indicatorNonzero}, \path{powerTerm}, \path{completeTwoSign}, \path{completeTwoInterchangeFunction}, \path{completeTwoInterchangeEigenvalue}, \path{completeTwoInterchangeFunction_eigen}, \path{completeTwoInterchangeFunction_sum}, \path{completeTwoRates}, \path{completeThreeRates}, \path{completeTwo_interchange_row}, \path{completeTwo_interchange_distance}, \path{completeWalkTable}, \path{completeTwoWalkTable_eigen}, \path{completeTwoWalkTable_sum}, \path{completeTwo_walk_row}, \path{completeTwo_walk_multiset}, \path{completeTwo_walk_distance}, \path{completeTwo_lt}, \path{completeTwo_walk_le}, \path{permutationSign}, \path{fixedPointCount}, \path{completeThreeFixedFunction}, \path{completeThreeInterchangeFunction}, \path{completeThreeInterchangeEigenvalue}, \path{completeThreeInterchangeFunction_eigen}, \path{completeThreeInterchangeFunction_sum}, \path{exp_neg_six_mul_eq_sq}, \path{completeThree_interchange_row}, \path{completeThree_interchange_multiset}, \path{completeThreeDensityTerm}, \path{completeThree_interchange_distance}, \path{completeThreeWalkEigenvalue}, \path{completeThreeWalkTable_eigen}, \path{completeThreeWalkTable_sum}, \path{completeThree_walk_row}, \path{completeThree_walk_multiset}, \path{completeThree_walk_distance}, \path{completeThree_lt}, \path{completeThree_walk_le}, \path{pathThreeRates}, \path{pathFirstEigenvector}, \path{pathSecondEigenvector}, \path{pathEndpointFunction}, \path{pathCorrelationFunction}, \path{pathInterchangeFunction}, \path{pathInterchangeEigenvalue}, \path{pathInterchangeFunction_eigen}, \path{pathInterchangeFunction_sum}, \path{exp_neg_three_mul_eq_pow}, \path{exp_neg_four_mul_eq_pow}, \path{pathThree_interchange_row}, \path{pathThree_interchange_multiset}, \path{pathDensityTerm}, \path{pathThree_interchange_distance}, \path{pathWalkTable}, \path{pathWalkEigenvalue}, \path{pathWalkTable_eigen}, \path{pathWalkTable_sum}, \path{pathWalkDensity}, \path{pathThree_walk_row}, \path{pathFirstTest}, \path{pathSecondTest}, \path{pathFirstValue}, \path{pathSecondValue}, \path{pathFirstTest_sum}, \path{pathSecondTest_sum}, \path{pathThree_walk_ge}, \path{pathFirstTest_abs}, \path{pathSecondTest_abs}, \path{pathFirstValue_gt}, \path{pathSecondValue_gt}, \path{pathThree_lt}, \path{abs_pathWalkDensity_sub_le}, \path{pathThree_walk_le}, \path{unit_comparison_of_bounds}, \path{no_smaller_unit_counterexample}, \path{eq_of_reachable_of_forall_not_adj}, \path{eq_top_of_connected_fin_two}, \path{connected_fin_three}, \path{exists_exp_neg_mul_le}, \path{sum_fun_fin_three}, \path{abs_prod_one_add_sub_one_le}, \path{totalVariation_le_of_abs_sub_le}, \path{totalVariation_of_agreement}, \path{transitionMatrix_independentWalks_unitRates_apply}, \path{transitionMatrix_interchange_unitRates_apply}, \path{transitionMatrix_independentWalksRates_apply_of_sum_eigen}, \path{transitionMatrix_independentWalksRates_mulVec_prod_sum_family}, \path{totalVariation_ge_of_abs_le_one}, \path{sum_embedding_eq_sum_filter_injective}, \path{walkTerm}, \path{walkTerm_of_le}, \path{walkTerm_of_one_lt}, \path{cor_singleton}, \path{cor_minimal_order}, \path{worstCaseDistance_eq_zero_of_card_one}, \path{mixingTime_eq_zero_of_card_one}, \path{card_embedding_fin_one}, \path{card_fun_fin_one}, \path{thm_small}, \path{thm_cycle_tail}, \path{thm_cycle_mixing}, \path{SimpleGraph.pathGraph}, \path{SimpleGraph.cycleGraph}, \path{connected_cycleGraph_add_one}, in \path{B0155/Small/Complete.lean}, \path{B0155/Small/Path.lean}, \path{B0155/Small/AtMostThree.lean}, \path{B0155/Chain/GraphIsomorphism.lean}, \path{B0155/Chain/Eigenfunction.lean}, \path{B0155/Chain/Interchange.lean}, \path{B0155/Small/CycleFour.lean}, \path{P0049/Singleton.lean}, \path{P0049/Theorems.lean}, \path{Mathlib/Combinatorics/SimpleGraph/Hasse.lean}, \path{Mathlib/Combinatorics/SimpleGraph/CycleGraph.lean}
\item[\cref{lem:prism-lower}] \path{prism_interchange_ge}, \path{prism_interchange_test_ge}, \path{prismLayerFirst_eigen}, \path{prismLayerSecond_mulVec}, \path{prismLayerThird_mulVec}, \path{prismLayerPlane_eigen}, \path{prismLayerTest_decomposition}, \path{prismLayer_refl}, \path{prismLayerTest_sum}, \path{abs_prismLayerTest_le}, \path{layerFunction_mulVec}, \path{generator_interchange_unitRates_mulVec_int_eq}, \path{layerGeneratorValue_first}, \path{layerGeneratorValue_second}, \path{layerGeneratorValue_third}, \path{layerClassValue_test}, \path{layerClassValue_layerSwap}, \path{layerClassValue}, \path{layerFunction}, \path{layerSwap}, \path{generator_interchangeRates_mulVec}, \path{transitionMatrix_mulVec}, \path{worstCaseDistance_interchange}, \path{totalVariation_ge_of_abs_le_one}, in \path{B0155/Prism/Lower.lean}, \path{B0155/Chain/Rates.lean}, \path{B0155/Chain/Basic.lean}, \path{B0155/Chain/Interchange.lean}
\item[\cref{lem:prism-walks}] \path{prism_walk_row}, \path{prismWalkTable}, \path{prismWalkEigenvalue}, \path{prismWalkTable_eigen}, \path{prismWalkTable_sum}, \path{prismWalkDensity}, \path{prismLayerSign}, \path{prismColumnCorrelation}, \path{exp_neg_five_mul_eq}, \path{transitionMatrix_independentWalks_unitRates_apply}, \path{transitionMatrix_independentWalksRates_apply_of_sum_eigen}, \path{transitionMatrix_independentWalksRates_mulVec_prod_sum_family}, \path{generator_unitRates_mulVec_int}, \path{prism_walks_distance}, \path{prism_walks_totalVariation}, \path{sum_sq_prod_sub}, \path{totalVariation_prod_sub_le}, \path{prismMoment_values}, \path{prismSingleDensity_sums}, \path{prismLayerSign_sq}, \path{signSumWeight}, \path{sum_signSum}, \path{sum_sign_fin_six}, \path{signSumWeight_abs_five}, \path{signSumWeight_abs_six}, \path{signSumWeight_prism}, \path{sum_abs_prismSign}, \path{prismRemainder}, \path{exp_neg_three_sq}, \path{abs_worstCaseDistance_sub_le}, \path{prism_walks_distance_le}, \path{prism_walks_distance_le_small}, \path{prismRemainder_le}, \path{prismRemainder_le_small}, in \path{B0155/Prism/Graph.lean}, \path{B0155/Chain/Eigenfunction.lean}, \path{B0155/Chain/Interchange.lean}, \path{B0155/Prism/Walks.lean}
\item[\cref{prop:certificate}] \path{prismClassTable}, \path{prismNeighbourClasses}, \path{prismClassSize}, \path{prismClassLayer}, \path{prismClassParent}, \path{prismCholeskyColumns}, \path{prismCholeskyScale}, \path{lehmerRank}, \path{prismClassIndex}, \path{prismEdgeList}, \path{prismNeighbourIndices}, \path{insertionSortNat}, \path{perm_insertionSortNat}, \path{prismStateCheck}, \path{prismStateCheckAll_eq}, \path{prismStateCheck_embedding}, \path{prismClass}, \path{prismClass_val}, \path{prismClass_eq_zero_iff}, \path{layerFunction_eq_classLayer}, \path{neighbourClasses}, \path{classSize}, \path{classLayer}, \path{liftClass}, \path{sum_edges_prismClass}, \path{generator_mulVec_classFunction}, \path{classCount}, \path{classCount_balance}, \path{classSize_spec}, \path{classCount_zero}, \path{classCount_eq_classSize}, \path{sum_classFunction}, \path{certificateMatrix}, \path{choleskyColumn}, \path{certificateError}, \path{certificateMatrix_symm}, \path{choleskyColumn_length}, \path{certificateError_dominant}, \path{quadratic_nonneg_of_dominant}, \path{dotList}, \path{dotList_comm}, \path{dotList_eq_sum}, \path{cast_dotList}, \path{certificate_nonneg}, \path{certificate_identity}, \path{sum_map_liftClass}, \path{neighbourClasses_lt}, \path{prism_quadratic_ge}, \path{sum_classFunction_generator}, \path{prismLayerFirst_class}, in \path{B0155/Prism/OrbitData.lean}, \path{B0155/Prism/Lumping.lean}, \path{B0155/Prism/Certificate.lean}, \path{B0155/Prism/Upper.lean}
\item[\cref{cor:prism-orbits}] \path{cor_prism_orbits}, \path{prismAut}, \path{prismAutInv}, \path{prismRepList}, \path{prismRep}, \path{prismConj}, \path{prismOrbitCheck}, \path{prismAutCheck}, \path{prismOrbitCheckAll}, \path{prismOrbitCheckAll_eq}, \path{prismOrbitCheck_all}, \path{prismOrbitCheck_of_injective}, \path{prismOrbitCheck_spec}, \path{prismAutCheck_spec}, \path{prismAut_inv}, \path{prismAut_adj}, \path{prismAut_injective}, \path{prismAutPerm}, \path{exists_prismAut_eq}, \path{prismClass_eq_iff}, \path{card_prism_automorphisms}, \path{prism_class_sizes}, \path{prismClass}, \path{classCount}, \path{classCount_eq_classSize}, in \path{P0049/PrismOrbits.lean}, \path{B0155/Prism/Lumping.lean}
\item[\cref{prop:prism-upper}] \path{sum_sq_transitionMatrix_mulVec_le}, \path{hasDerivAt_transitionMatrix_mulVec_apply}, \path{sum_mulVec_mul_of_isSymm}, \path{prism_interchange_le}, \path{prism_residual_decay}, \path{prismResidual}, \path{isClassFunction_prismResidual}, \path{sum_prismResidual}, \path{sum_prismResidual_mul_layer}, \path{sum_sq_prismResidual}, \path{IsClassFunction}, \path{isClassFunction_iff}, \path{isClassFunction_generator}, \path{isClassFunction_exp}, \path{isClassFunction_transitionMatrix}, \path{prismLayerFirst_class}, \path{classSize_sums}, \path{sum_prismLayerFirst}, \path{sum_sq_prismLayerFirst}, \path{sum_abs_prismLayerFirst}, \path{prismLayerFirst_refl}, \path{card_embedding_six}, \path{prism_quadratic_ge}, \path{prismLayerFirst_eigen}, \path{generator_isSymm}, \path{transitionMatrix_isSymm}, \path{transitionMatrix_mulVec}, \path{transitionMatrix_mulVec_one}, \path{isReversibleRates_interchange_unitRates}, \path{worstCaseDistance_interchange}, in \path{B0155/Chain/Decay.lean}, \path{B0155/Prism/Upper.lean}, \path{B0155/Prism/Lower.lean}, \path{B0155/Chain/Basic.lean}, \path{B0155/Chain/Interchange.lean}
\item[\cref{cor:prism-bounds}] \path{cor_prism_interchange_bounds}, \path{prism_interchange_test_eq}, \path{prismLayerTest}, \path{prismLayerFirst}, \path{prismLayerSecond}, \path{prismLayerThird}, \path{prismLayerFirst_eigen}, \path{prismLayerPlane_eigen}, \path{prismLayerTest_decomposition}, \path{prismLayer_refl}, \path{prismLayerTest_sum}, \path{abs_prismLayerTest_le}, \path{prismResidual}, \path{prism_residual_decay}, \path{sum_sq_prismResidual}, \path{sum_abs_prismLayerFirst}, \path{worstCaseDistance_interchange}, \path{totalVariation_ge_of_abs_le_one}, in \path{P0049/PrismBounds.lean}, \path{B0155/Prism/Lower.lean}, \path{B0155/Prism/Upper.lean}, \path{B0155/Chain/Interchange.lean}
\item[\cref{cor:common-start-prism}] \path{cor_prism_common_start}, \path{rowDistance}, \path{rowDistance_interchange_full}, \path{rowDistance_interchange_restrictLast}, \path{rowDistance_lt_of_full}, \path{rowDistance_lt_of_restrictLast}, \path{rowDistance_interchange_smul}, \path{rowDistance_independentWalks_smul}, \path{transitionMatrix_interchange_smul}, \path{transitionMatrix_independentWalks_smul}, \path{interchangeRates_smul}, \path{independentWalksRates_smul}, \path{generator_mul}, \path{prism_degree}, in \path{P0049/Clock.lean}
\end{itemize}
\end{small}